\pdfoutput=1
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.4cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{tabularx}
\usepackage{array}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\hypersetup{
  pdftitle={Early Constraints on Late Excursions in Everpresent Lambda},
  pdfauthor={Shiling Yan},
  pdfkeywords={Everpresent Lambda, causal set cosmology, past light cone, Ornstein-Uhlenbeck process, first passage, outer probability}
}

\usepackage{caption}
\usepackage{placeins}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Om}{\Omega}
\newcommand{\VF}{V_F}
\newcommand{\Vref}{V_{\mathrm{ref}}}
\newcommand{\clockD}{\mathsf{D}}
\newcommand{\clockstep}{\Delta}
\newcommand{\joint}{\mathcal{J}}
\newcommand{\rate}{\rho_H}
\newcommand{\generator}{\mathcal{L}}

\title{\textbf{Early Constraints on Late Excursions in Everpresent $\Lambda$}}

\author{Shiling Yan\\[4pt]
\small Independent Researcher, Bengbu, Anhui, China\\[2pt]
\small E-mail: zitongsu73@gmail.com\\[2pt]
\small ORCID: 0009-0000-4928-6685}

\date{}

\begin{document}
\maketitle

\begin{abstract}
Can Everpresent $\Lambda$ remain small in the early Universe and later supply half of $H^2$? We study stationary Ornstein--Uhlenbeck noise in the logarithm of past light-cone four-volume. As a theoretical benchmark, we cap the absolute fractional contribution at $4.5\%$ throughout $10^3\le z\le10^9$ and the prescribed earlier history. In a flat matter--radiation universe this confines the noise to a band. Reaching half of $H^2$ later requires a noise magnitude exceeding nine times the band radius. The joint event, including expansion through today, has outer probability at most $1.25\times10^{-7}$ even if amplitude and memory time are chosen after inspecting one standardized path.
\end{abstract}



\section{Introduction}

A fluctuating cosmological term can be comparable to the cosmic density today if its typical magnitude tracks that density. The same mechanism then acts during radiation and matter domination. How often can a single expanding history keep this contribution small for an extended early epoch and still produce a large late excursion?

In Everpresent $\Lambda$, fluctuations in the number of causal-set elements and the proposed conjugacy of four-volume and cosmological constant motivate a fluctuation scale proportional to $V^{-1/2}$~\cite{Sorkin1997,Ahmed2004,Das2023I}. Here $V$ is the four-volume of the observer's past light cone. A faster expansion leaves less time and a smaller conformal radius at a given scale factor. It therefore changes both the size of the next fluctuation and the rate at which the noise is sampled. We retain this feedback in the flat Friedmann constraint. Our main model has no additional constant term.

Ahmed and Sorkin~\cite{Ahmed2013} studied the sensitivity of the model to the choice of dynamics. Zwane, Afshordi and Sorkin~\cite{Zwane2018} explored cosmological fits across stochastic realizations. Das, Nasiri and Yazdi~\cite{Das2024} examined how supernova and cosmic microwave background fits depend on the noise realization. We ask how often a single continuous history satisfies two requirements at widely separated epochs.

Our early requirement is a theoretical benchmark. We impose an absolute fractional contribution to $H^2$ of at most $4.5\%$ at every redshift $10^3\le z\le10^9$ and on the prescribed earlier history. This pointwise cap is a modeling choice. Observational constraints on early dark energy depend on the model and data used in the fit~\cite{Hill2020}. Requiring confinement between epochs also rules out temporary excursions that a test at isolated epochs would miss. The contribution must later reach half of $H^2$ or more, and expansion must persist through today. The excursion can be brief and need not occur today.

Our main result, Theorem~\ref{thm:simultaneous}, bounds the outer probability of this event by $1.25\times10^{-7}$ even when the model parameters are selected after inspecting a common standardized noise path. For a fixed background the early constraint confines the noise on a deterministic interval of log volume. Across the full scan the interval can change. What survives is a common upper bound on the ratio of the time allowed for escape to the time spent in confinement. Increasing the amplitude narrows the permitted band in noise units. A longer correlation time helps the noise stay inside the band but leaves less time for the subsequent excursion. The bound quantifies this competition without a prior on the amplitude or memory time.

The geometric comparison in Proposition~\ref{prop:C_monotone} turns the early cap into a deterministic restriction on the noise. Sections~\ref{sec:prelim} and~\ref{sec:frozen} develop this comparison and construct expanding branches for frozen forcing, including the singular past endpoint. For nonnegative forcing we obtain the exact existence threshold. For negative forcing, comparison in conformal time determines the radiation limit without imposing it as initial data. Section~\ref{sec:fixed} splits the path at a deterministic time for fixed parameters. Section~\ref{sec:adaptive} replaces a path-dependent split by a first exit from a wider band for the joint scan. Separately, Theorem~\ref{thm:clock_sde} proves well-posedness up to the first stop and rules out simultaneous first contact with both stopping boundaries. Section~\ref{sec:diagnostics} examines the distance calculations. Appendix~\ref{app:feedback} quantifies the negative drift introduced by a particular scheme that reuses an innovation to choose the clock increment. This calculation concerns the specified update rule and makes no assumption about the implementations in earlier work.

\section{Past light cones and the reference expansion}
\label{sec:prelim}

In units with the speed of light set to one, consider a spatially flat Friedmann--Lema\^itre--Robertson--Walker (FLRW) spacetime with line element $\dd s^2 = -\dd t^2 + a(t)^2(\dd r^2 + r^2\dd\Omega_2^2)$, Hubble rate $H(a) = \dot{a}/a > 0$, and conformal time $\eta(a) = \int_0^a \dd u/(u^2 H(u))$. We take the past integrals to be finite wherever they occur. The comoving past light cone radius at scale factor $b\in(0,a]$ is $\eta(a)-\eta(b)$, so the invariant past four-volume is
\begin{equation}
\label{eq:V_def}
V(a) = \frac{4\pi}{3}\int_0^a \frac{b^2\,\dd b}{H(b)}\left(\int_b^a \frac{\dd u}{u^2 H(u)}\right)^3.
\end{equation}
Expanding $(\eta(a)-\eta(b))^3$ by the binomial theorem yields the exact four-moment identity
\begin{equation}
\label{eq:four_moment}
V(a) = \eta(a)^3 M_0(a) - 3\eta(a)^2 M_1(a) + 3\eta(a) M_2(a) - M_3(a),
\qquad
M_k(a) \coloneqq \frac{4\pi}{3}\int_0^a \frac{b^2\,\eta(b)^k}{H(b)}\,\dd b,
\end{equation}
which reduces numerical evaluation along a forward grid to $O(1)$ work per step.

We study the coupled background Friedmann constraint
\begin{equation}
\label{eq:friedmann}
H^2(a) = F(a) + \frac{c(a)}{\sqrt{V(a)}},
\qquad
\Om(a) \coloneqq \frac{c(a)}{\sqrt{V(a)}\,H^2(a)} = 1 - \frac{F(a)}{H^2(a)},
\end{equation}
where $F(a) > 0$ is a $C^1$ reference contribution to $H^2$. In the usual Friedmann convention $F=8\pi G_{\rm N}\rho_{\rm bg}/3$ and $\Lambda_{\rm eff}=3c(a)/\sqrt V$. Thus $c(a)$ denotes a forcing coefficient. We impose the Friedmann constraint as a phenomenological equation for background expansion. A separately conserved vacuum stress tensor $T^\mu{}_\nu=-\rho_\Lambda\delta^\mu{}_\nu$ would obey $\nabla_\mu T^\mu{}_\nu=-\partial_\nu\rho_\Lambda=0$, which forces a constant density. This remains true for the scalar derivative in the distributional sense. A covariant completion with a varying term would have to specify how total stress-energy conservation is maintained.

 Our primary physical family is $F(a) = R a^{-4} + M a^{-3}$ with $R > 0$ and $M \ge 0$, which belongs to the broader admissible class defined by
\begin{equation}
\label{eq:admissible_F}
q_F(a) \coloneqq -\frac{a F'(a)}{F(a)} \in [3,4] \quad (0 < a \le 1),
\qquad
q_F \text{ non-increasing on } (0,1].
\end{equation}
Indeed, for $F(a)=Ra^{-4}+Ma^{-3}$ one has $q_F(a) = 4 - Ma/(R+Ma)$ and $q_F'(a) = -MR/(R+Ma)^2 \le 0$. We denote by $H_F(a) \coloneqq \sqrt{F(a)}$ and $\VF(a)$ the reference Hubble rate and reference past four-volume obtained by substituting $H_F$ into~\eqref{eq:V_def}.

\begin{proposition}[Exact power-law causal-volume invariants]
\label{prop:powerlaw}
If $a(t) \propto t^p$ with $0 < p < 1$, then $V(t)H(t)^4$ is a dimensionless constant independent of $t$ and of the normalization of $a$:
\begin{equation}
\label{eq:powerlaw_general}
V(t)H(t)^4 = \frac{4\pi}{3}\frac{p^4}{(1-p)^3}\,I(p),
\qquad
I(p) \coloneqq \frac{1}{3p+1} - \frac{3}{2p+2} + \frac{3}{p+3} - \frac{1}{4}.
\end{equation}
In particular, for pure radiation ($p=1/2$) and pure matter ($p=2/3$),
\begin{equation}
\label{eq:Br_Bm}
B_r \coloneqq \sqrt{V_{\mathrm{rad}}}\,H^2 = \sqrt{\frac{\pi}{210}} \approx 0.1223109358,
\qquad
B_m \coloneqq \sqrt{V_{\mathrm{mat}}}\,H^2 = \sqrt{\frac{16\pi}{1485}} \approx 0.1839804602,
\end{equation}
with exact squared ratio $B_m^2/B_r^2 = 3360/1485 = 224/99$.
\end{proposition}

\begin{proof}
For $a(t) = A t^p$ ($0<p<1$), we have $H(t) = p/t$ and $\eta(t) = \int_0^t A^{-1} s^{-p}\,\dd s = t/[(1-p)a(t)]$. Substituting $u = t'/t \in [0,1]$ into $V(t) = \frac{4\pi}{3}\int_0^t a(t')^3[\eta(t)-\eta(t')]^3\,\dd t'$ yields
\[
V(t) = \frac{4\pi}{3}\frac{t^4}{(1-p)^3}\int_0^1 u^{3p}\bigl(1 - u^{1-p}\bigr)^3\,\dd u.
\]
Expanding $(1 - u^{1-p})^3 = 1 - 3u^{1-p} + 3u^{2-2p} - u^{3-3p}$ and integrating term by term gives $I(p)$ in~\eqref{eq:powerlaw_general}; multiplying by $H(t)^4 = p^4/t^4$ cancels $t$ and $A$. At $p=1/2$, $I(1/2) = \frac{2}{5} - 1 + \frac{6}{7} - \frac{1}{4} = \frac{1}{140}$ and $p^4/(1-p)^3 = 1/2$, so $V_{\mathrm{rad}}H^4 = \frac{4\pi}{3}\cdot\frac{1}{2}\cdot\frac{1}{140} = \frac{\pi}{210}$. At $p=2/3$, $I(2/3) = \frac{1}{3} - \frac{9}{10} + \frac{9}{11} - \frac{1}{4} = \frac{1}{660}$ and $p^4/(1-p)^3 = 16/3$, so $V_{\mathrm{mat}}H^4 = \frac{4\pi}{3}\cdot\frac{16}{3}\cdot\frac{1}{660} = \frac{16\pi}{1485}$. Dividing the two squares gives $(16/1485)/(1/210) = 3360/1485 = 224/99$.
\end{proof}

\begin{proposition}[Monotonicity and scaling of the dimensionless reference volume]
\label{prop:C_monotone}
Let $F$ satisfy~\eqref{eq:admissible_F}, and define $C(a) \coloneqq F(a)\sqrt{\VF(a)}$. Then $C$ is finite, positive, and non-decreasing on $(0,1]$, with
\begin{equation}
\label{eq:C_bounds}
B_r \le C(a) \le B_m \qquad (0 < a \le 1).
\end{equation}
Moreover, for any $0 < a_1 < a_2 \le 1$ and $d = a_2/a_1 > 1$,
\begin{equation}
\label{eq:VF_scaling}
d^6\,\VF(a_1) \le \VF(a_2) \le d^8\,\VF(a_1).
\end{equation}
\end{proposition}

\begin{proof}
For $0 < x \le 1$ and $a \in (0,1]$, define $U_a(x) \coloneqq \sqrt{F(a)/F(ax)}$. Integrating $\dd\ln F(t)/\dd\ln t = -q_F(t)$ over $[ax, a]$ gives
\[
\ln U_a(x) = -\frac{1}{2}\int_{ax}^{a} q_F(t)\,\frac{\dd t}{t}.
\]
Because $3 \le q_F(t) \le 4$, we obtain $x^2 \le U_a(x) \le x^{3/2}$ for every $x \in (0,1]$. Differentiating with respect to $\ln a$ at fixed $x$ yields
\[
\frac{\partial \ln U_a(x)}{\partial \ln a} = \frac{q_F(ax) - q_F(a)}{2} \ge 0,
\]
since $ax \le a$ and $q_F$ is non-increasing. Thus $a \mapsto U_a(x)$ is non-decreasing pointwise on $(0,1]$.

In the double integral~\eqref{eq:V_def} for $\VF(a)$, change variables via $b = ax$ and $u = av$. The outer differential contributes $a^3$, while the inner integral contributes $a^{-1}$, whose cube cancels $a^3$ identically. Multiplying each of the four reciprocal Hubble factors $H_F^{-1}$ by $\sqrt{F(a)}$ yields the exact representation
\begin{equation}
\label{eq:C_exact}
C(a)^2 = \frac{4\pi}{3}\int_0^1 x^2 U_a(x)\left(\int_x^1 v^{-2} U_a(v)\,\dd v\right)^3 \dd x.
\end{equation}
Because $U_a(v) \le v^{3/2}$, the inner integrand is bounded by $v^{-1/2}$ and the inner integral by $2$, so the outer integrand is bounded by $8x^{7/2}$. Hence the integral is finite and strictly positive. Since every factor in~\eqref{eq:C_exact} is nonnegative and non-decreasing in $a$, $C(a)$ is non-decreasing on $(0,1]$. Substituting the pointwise bounds $x^2 \le U_a(x) \le x^{3/2}$ into~\eqref{eq:C_exact} reproduces the pure radiation and pure matter integrals of Proposition~\ref{prop:powerlaw}, giving~\eqref{eq:C_bounds}.

Finally, for $d = a_2/a_1 > 1$ and $b \in (0, a_1]$, the slope bound $q_F \in [3,4]$ implies $d^{-4} F(b) \le F(db) \le d^{-3} F(b)$, so $d^{3/2} H_F(b)^{-1} \le H_F(db)^{-1} \le d^2 H_F(b)^{-1}$. Rescaling both integration variables in $\VF(d a_1)$ by $d$ again leaves the geometric $d^3 (d^{-1})^3$ factor equal to $1$, while the four reciprocal Hubble factors supply between $(d^{3/2})^4 = d^6$ and $(d^2)^4 = d^8$, proving~\eqref{eq:VF_scaling}.
\end{proof}

Table~\ref{tab:notation} summarizes the notation used across Sections~\ref{sec:frozen}--\ref{sec:diagnostics}.

\begin{table}[htb]
\caption{Notation used across sections. All logarithms are natural.}
\label{tab:notation}
\centering\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Symbol & Meaning\\
\midrule
$F(a),\, H_F(a),\, \VF(a)$ & Positive reference contribution to $H^2$, reference Hubble rate $\sqrt{F}$, and reference past four-volume\\
$q_F(a),\, C(a)$ & Background logarithmic slope $-aF'(a)/F(a)\in[3,4]$ and dimensionless product $F(a)\sqrt{\VF(a)}\in[B_r,B_m]$\\
$B_r,\, B_m$ & Exact pure-radiation ($\sqrt{\pi/210}$) and pure-matter ($\sqrt{16\pi/1485}$) invariants\\
$\Om(a)$ & Coupled dark-energy fraction $c(a)/(\sqrt{V(a)}\,H^2(a)) = 1 - F(a)/H^2(a)$\\
$\alpha,\,\tau,\,\xi_s,\,X_t$ & Amplitude and memory time, OU driver in log volume, and standardized unit-time driver. Section~\ref{sec:clock} resets $s=0$ at $V_i$.\\
$\joint,\,J_j$ & Joint event~\eqref{eq:event_J} and centered past-cone moments of orders $j=0,\ldots,3$\\
$q,\,q_2,\,\theta$ & Deceleration parameter, slope $q_F(a_2)$ and geometric ratio in Appendix~\ref{app:adaptive_proof}\\
$s(a),\, s_*$ & Logarithmic clock $\ln(V(a)/\Vref)$ and split for a fixed background $\ln((1{-}f)^2 \VF(a_2)/\Vref)$\\
$\psi(x),\, \lambda(B),\, m(B)$ & OU exit-time function ($\generator\psi=1$), lower bound on the principal decay rate, and initial-mass cap $\min(1,\sqrt{2/\pi}B)$\\
$h_a(x)$ & Even solution of $\generator h_a=a h_a$ normalized by $h_a(0)=1$, used for the exit-time transform\\
$b,\,\Pi,\,\clockD,\,\omega_K$ & $\ln a$, $\sqrt V F$, $\sqrt V H^2=\Pi+\alpha\xi_s$ on the expanding branch, and $1/(4\pi K_2)$\\
$K_j,\,\clockstep,\,\rate$ & Normalized cone moments ($j=0,1,2$), log-volume grid step and frozen-branch ratio $H^2/F$\\
\bottomrule
\end{tabularx}
\end{table}

\section{Expansion with a frozen coefficient}
\label{sec:frozen}

Freezing $c$ leaves the volume factor $V^{-1/2}$ time dependent. In pure radiation the power law in Theorem~\ref{thm:rad_fixed} has constant $H^2\sqrt V$. We first ask whether the transition to matter domination can amplify the fractional contribution beyond its radiation value.

\begin{theorem}[Deterministic radiation fixed point and existence threshold]
\label{thm:rad_fixed}
Let $F(a) = Ra^{-4}$ ($R>0$) and $c(a) \equiv c_\Lambda \in \R$. Equation~\eqref{eq:friedmann} admits a self-similar power-law solution $a(t) \propto t^{1/2}$ if and only if $c_\Lambda < B_r = \sqrt{\pi/210}$. Along this solution, the contribution as a fraction of the coupled $H^2$ is $\Om_{\mathrm{DE}}^{\mathrm{rad}} = c_\Lambda / B_r$.
\end{theorem}

\begin{proof}
For $a(t) = A t^{1/2}$, Proposition~\ref{prop:powerlaw} gives $\sqrt{V(t)}\,H(t)^2 = B_r$ independently of $A$, so $c_\Lambda/\sqrt{V(t)} = (c_\Lambda/B_r) H(t)^2$. Substituting into $H^2 = R a^{-4} + c_\Lambda/\sqrt{V}$ gives $H(t)^2(1 - c_\Lambda/B_r) = R A^{-4} t^{-2}$. Since $H(t)^2 = (4t^2)^{-1}$, this identity holds for all $t > 0$ with $A^4 = 4R/(1 - c_\Lambda/B_r) > 0$ if and only if $c_\Lambda < B_r$, in which case $\Om_{\mathrm{DE}}^{\mathrm{rad}} = c_\Lambda/B_r$.
\end{proof}

\begin{theorem}[Sharp threshold for nonnegative frozen forcing]
\label{thm:frozen_pos}
Let $F(a)=Ra^{-4}+Ma^{-3}$ with $R>0$, $M\ge0$, and take $c\ge0$ constant. Put $k=c/B_r$. A continuous expanding solution of~\eqref{eq:friedmann} with the full past cone exists on $(0,\infty)$ if and only if $k<1$. In fact, for $k\ge1$ no such solution exists even on $(0,A]$ for any $A>0$.

For $k<1$ exactly one global solution satisfies $\limsup_{a\downarrow0}\Om(a)<1$. On this branch
\begin{equation}
 \label{eq:frozen_squeeze}
 \frac{1-k}{R+Ma}\le\frac{1}{a^4H^2(a)}\le\frac{1-k}{R},\qquad
 0\le\Om(a)\le k,\qquad \lim_{a\downarrow0}\Om(a)=k .
\end{equation}
If $k\le f=0.045$, the deceleration parameter obeys $q(a)\ge(1-3f)/2=0.4325$, so the branch never accelerates.
\end{theorem}

\begin{proof}
\emph{Necessity.}
For any candidate on $(0,A]$ put $Y(a)=1/(a^4H^2(a))$ and $Q(a)=\sqrt{V(a)}/a^4$. Since $H^2\ge F$, we have $0<Y\le1/R$. Using $H(b)^{-1}=b^2\sqrt{Y(b)}$ in~\eqref{eq:V_def} and rescaling by $a$ gives
\begin{equation}
\label{eq:frozen_rescale}
 Q(a)^2=\frac{4\pi}{3}\int_0^1 x^4\sqrt{Y(ax)}
 \left(\int_x^1\sqrt{Y(av)}\,\dd v\right)^3\dd x,
 \qquad Y(a)=\frac{Q(a)}{(R+Ma)Q(a)+c}.
\end{equation}
Write $m_A=\inf_{0<b\le A}Y(b)$ and $S_A=\sup_{0<b\le A}Y(b)$. The integral preserves order and for a constant $Y=y$ gives $Q=B_r y$, since $\int_0^1 x^4(1-x)^3\,\dd x=1/280$. Thus $B_r m_A\le Q(a)\le B_r S_A$ for every $a\le A$. The last fraction in~\eqref{eq:frozen_rescale} is non-decreasing in $Q>0$ and non-increasing in $a$. Consequently
\[
 S_A\le\frac{B_r S_A}{R B_r S_A+c},\qquad R S_A\le1-k .
\]
This uses $S_A>0$ but neither attainment of the supremum nor an assumed limit at zero. It excludes $k\ge1$.

\emph{The radiation limit.}
Suppose $\limsup_{a\downarrow0}\Om(a)<1$. Since $Y=(1-\Om)/(R+Ma)$, it is bounded away from zero near zero. Continuity and positivity on the remaining compact interval give $m_A>0$. We may therefore also divide in the lower estimate
\[
 m_A\ge\frac{B_r m_A}{(R+MA)B_r m_A+c},\qquad
 (R+MA)m_A\ge1-k.
\]
Taking $A=a$ gives both bounds on $Y(a)$ in~\eqref{eq:frozen_squeeze}. They imply $Y(0+)=(1-k)/R$ and hence the claimed limit and upper bound for $\Om=1-(R+Ma)Y$. The lower bound $\Om\ge0$ follows from $c\ge0$. In particular, a continuous early cap below one suffices to select this class.

\emph{Construction and uniqueness.}
Now take $0\le k<1$.
We construct the branch without prescribing a finite starting scale. Put $\zeta=\ln(H^2/F)$, $H_\zeta=H_F e^{\zeta/2}$, and let $V_\zeta$ denote~\eqref{eq:V_def} evaluated at $H_\zeta$. Write $C_\zeta=F\sqrt{V_\zeta}$, so $C_0=C$. Proposition~\ref{prop:C_monotone} applies at every finite $a>0$ since the slope conditions hold on the entire positive axis for this $F$.

For bounded continuous $\zeta$ the past integrals converge since $H_\zeta^{-1}=O(a^2)$ at zero. In~\eqref{eq:C_exact} replace each $U_a(x)$ by $U_a(x)e^{-\zeta(ax)/2}$ to obtain $C_\zeta^2$. The inner and outer integrands are dominated by constants times $v^{-1/2}$ and $x^{7/2}$, respectively. For the present mixture one also has $U_a(x)\le x^2\sqrt{1+MA/R}$ uniformly for $0<a\le A<\infty$, directly from the formula below. This proves continuity for $a>0$. If $\zeta(a)\to \zeta_0$ as $a\downarrow0$, then $U_a(x)=x^2\sqrt{(R+Ma)/(R+M a x)}\to x^2$ for every $x>0$. Dominated convergence in both integrals gives $C_\zeta(0+)=B_r e^{-\zeta_0}$. For $d=\|\zeta-w\|_\infty$, each reciprocal rate for $\zeta$ lies between $e^{-d/2}$ and $e^{d/2}$ times the rate for $w$. The volume has four such factors. Taking a square root gives
\begin{equation}
 \label{eq:cone_log}
 e^{-d}C_w\le C_\zeta\le e^d C_w,\qquad
 \|\ln C_\zeta-\ln C_w\|_\infty\le d .
\end{equation}

Set $L=-\ln(1-k)$. In the space of bounded continuous functions on $(0,\infty)$ with the supremum norm, use the closed subset $0\le \zeta\le L$, $\zeta(0+)=L$. It contains the constant $L$ and is complete, since uniform limits preserve the limit at zero. Define
\[
 (\mathcal T_c \zeta)(a)=\ln\!\left(1+\frac{c}{C_\zeta(a)}\right).
\]
Here $C_\zeta\ge e^{-L}C\ge (1-k)B_r$, so $0\le\mathcal T_c \zeta\le \ln(1+k/(1-k))=L$. The limit just proved gives $(\mathcal T_c \zeta)(0+)=L$. On $e^y\ge (1-k)B_r$ the derivative of $y\mapsto\ln(1+ce^{-y})$ has modulus $c/(e^y+c)\le k$. By~\eqref{eq:cone_log},
\[
 \|\mathcal T_c \zeta-\mathcal T_c w\|_\infty\le k\|\zeta-w\|_\infty.
\]
The contraction theorem gives a unique fixed point in this set. Exponentiating its equation recovers~\eqref{eq:friedmann}, and $\Om=1-e^{-\zeta}$ gives the claimed limit and bounds.

Conversely, the bounds already proved in~\eqref{eq:frozen_squeeze} force every solution with $\limsup_{a\downarrow0}\Om(a)<1$ into this same closed set, since $\zeta=-\ln(1-\Om)$. Such a solution is a fixed point and is therefore unique. We make no uniqueness claim for histories with $\limsup_{a\downarrow0}\Om(a)=1$.

Finally, as $a \downarrow 0$ we have $H(a)^{-1} = \sqrt{1-\Om(a)}/H_F(a) = O(a^2)$, so $a^{-2}H(a)^{-1}$ is bounded near $0$ and $\eta(a) < \infty$. Differentiating~\eqref{eq:V_def} via Leibniz's rule---the upper-endpoint term vanishes since $[\eta(a)-\eta(a)]^3 = 0$---shows that $V$ and hence $H^2 = F + c/\sqrt{V}$ are $C^1$ on $(0,\infty)$ with $V'(a) > 0$. Differentiating $H^2(a) = F(a) + c/\sqrt{V(a)}$ with $c \ge 0$ and $a F'(a) \le -3 F(a) = -3(1-\Om(a))H^2(a)$ yields
\[
\frac{\dd\ln H^2}{\dd\ln a} = \frac{a F'(a)}{H^2} - \frac{c\,a V'(a)}{2 V^{3/2} H^2} \le -3(1 - \Om(a)).
\]
For $k\le f$ this gives $q(a) = -1 - \frac{1}{2}\frac{\dd\ln H^2}{\dd\ln a} \ge \frac{1 - 3\Om(a)}{2} \ge \frac{1 - 3f}{2} = 0.4325$.
\end{proof}

\begin{theorem}[Expansion and fixed points for $c<0$]
\label{thm:frozen_neg}
Let $c(a) \equiv c < 0$ in~\eqref{eq:friedmann} with $F(a) = R a^{-4} + M a^{-3}$ ($R>0$, $M\ge 0$; for the second statement also allow $R=0, M>0$).
\begin{enumerate}
  \item On any expanding solution on $(0,a_{\max})$ with finite past conformal time and volume, one has strictly $H^2(a) < F(a)$, $\eta(a) - \eta(b) > \eta_F(a) - \eta_F(b)$ for all $0<b<a<a_{\max}$, $V(a) > \VF(a)$, and $\Om(a) < 0$.
  \item In pure radiation ($F = Ra^{-4}$, $\iota=r$) and pure matter ($F = Ma^{-3}$, $\iota=m$), for every $c < 0$ there exists a unique globally positive self-similar (finite past conformal time) power-law solution
  \[
  H^2(a) = \frac{F(a)}{1 + |c|/B_\iota} < F(a),
  \qquad
  \Om^{(\iota)} = \frac{c}{B_\iota} = -\frac{|c|}{B_\iota} < 0,
  \]
  with constant deceleration $q^{(r)} = 1$ (radiation) and $q^{(m)} = 1/2$ (matter).
\end{enumerate}
\end{theorem}

\begin{proof}
Since $c < 0$ and $V(a) > 0$ on $(0, a_{\max})$, $H^2(a) = F(a) - |c|/\sqrt{V(a)} < F(a)$, so $H(b)^{-1} > H_F(b)^{-1}$ everywhere on $(0,a_{\max})$. Integrating over $[b,a]$ gives $\eta(a)-\eta(b) > \eta_F(a)-\eta_F(b)$, and substituting both strict inequalities into~\eqref{eq:V_def} yields $V(a) > \VF(a)$ and $\Om(a) < 0$.

For pure radiation ($F = R a^{-4}$, $\gamma = 2$) or pure matter ($F = M a^{-3}$, $\gamma = 3/2$), any expanding power law $a(t) = A t^\beta$ with finite past conformal time must have $0<\beta<1$ (since $\beta \ge 1$ makes $\eta(t)$ diverge at $t=0$) and satisfies $\sqrt{V(t)}\,H(t)^2 = B_\beta$ by Proposition~\ref{prop:powerlaw}, so $H^2(1 + |c|/B_\beta) = K_\iota a^{-2\gamma}$, where $K_r=R$ and $K_m=M$. Equating powers of $t$ forces $\beta = 1/\gamma$, i.e., $H(a) = D_\iota a^{-\gamma}$ with $B_\beta = B_\iota$, so $c/\sqrt{V} = (c/B_\iota) H^2$. Substituting into~\eqref{eq:friedmann} gives $D_\iota^2(1 + |c|/B_\iota) = K_\iota$. Because $1 + |c|/B_\iota > 1$ for every $c < 0$, $D_\iota^2 = K_\iota/(1+|c|/B_\iota) > 0$ is uniquely determined, and $A^\gamma=D_\iota/\beta$ fixes the positive normalization of $a(t)$. This gives $\Om^{(\iota)} = c/B_\iota$ and $q = \gamma - 1 \in \{1, 1/2\}$.
\end{proof}

\begin{proposition}[Forward continuation on the frozen negative branch]
\label{prop:neg_cont}
Let $c(a)\equiv-c_0<0$ and $F(a)=Ra^{-4}+Ma^{-3}$ with $R>0$ and $M\ge0$. Prescribe a positive measurable expansion history on $(0,a_i)$ for $a_i>0$ with finite conformal time and finite past-volume moments, $0<H^2\le F$ and $V(a_i)>c_0^2/F(a_i)^2$. At $a_i$ take the positive root of $H^2(a_i)=F(a_i)-c_0/\sqrt{V(a_i)}$. No matching of the left limit of $H$ is needed. The expanding branch extends uniquely to every finite $a>a_i$.
\end{proposition}

\begin{proof}
To establish local existence write $u=\ln a$, $u_i=\ln a_i$ and $I_j=3 M_j/(4\pi)$ with $M_j$ from~\eqref{eq:four_moment}. Take the initial values of $\eta,I_0,\ldots,I_3$ from the prescribed history. For $u\ge u_i$ solve
\[
 \eta_u=(aH)^{-1},\qquad (I_j)_u=a^3\eta^j/H\quad(0\le j\le3),\qquad
 H=\sqrt{F-c_0/\sqrt V},
\]
where $V$ is given by~\eqref{eq:four_moment}. The strict initial inequality places the data in the open set $V>0$, $F-c_0/\sqrt V>0$. The field is smooth there. Local existence and uniqueness follow, and integration recovers the defining moments with the fixed past. No derivative across the initial junction is used.

Set $\rate=H^2/F$ and $W=F^2V$ on this forward solution. Then $0<\rate<1$ and $W=c_0^2/(1-\rate)^2$. Differentiating~\eqref{eq:V_def} from the right at $u_i$ and in the interior eliminates the upper-endpoint term because its conformal separation is zero. Thus
\[
V_u(a) = 4\pi \frac{1}{a H(a)} \int_0^a \frac{b^2\,\dd b}{H(b)} \bigl[\eta(a) - \eta(b)\bigr]^2.
\]
Combining the prehistory and initialization bound $0 < H^2 \le F$ on $(0, a_i]$ with $H^2 = F - c_0/\sqrt{V} < F$ on $(a_i, a]$ gives $H(b)^{-1} \ge H_F(b)^{-1}$ throughout $(0, a]$ and hence $\eta(a) - \eta(b) \ge \eta_F(a) - \eta_F(b)$ for all $0 < b < a$, while the leading endpoint factor satisfies $H(a)^{-1} = \rate^{-1/2} H_F(a)^{-1}$. Thus $V_u \ge (\VF)_u / \sqrt{\rate}$. For $F(a) = Ra^{-4} + Ma^{-3}$, $q_F(a) \in (3,4]$ and $q_F'(a) \le 0$ hold on all of $(0,\infty)$, so the proof of Proposition~\ref{prop:C_monotone} applies for every $a > 0$: in particular $\VF(da) \ge d^6 \VF(a)$ for $d \ge 1$ (giving $(\VF)_u \ge 6\VF$ upon differentiating at $d=1$) and $F^2 \VF = C(a)^2 \ge B_r^2$. Combined with $F_u/F \ge -4$, we obtain
\[
W_u = 2\frac{F_u}{F} W + F^2 V_u \ge -8W + \frac{6 B_r^2}{\sqrt{\rate}}.
\]
Choose $\delta \in (0, \min\{\rate(u_i), 1/2\})$ small enough that $6 B_r^2/\sqrt{\delta} > 32 c_0^2$. Differentiating $W = c_0^2/(1-\rate)^2$ gives $W_u = 2c_0^2 (1-\rate)^{-3} (\rate)_u$. Whenever $\rate = \delta$, we have $W = c_0^2/(1-\delta)^2 \le 4 c_0^2$, so $W_u \ge 6B_r^2/\sqrt{\delta} - 32 c_0^2 > 0$, which forces $(\rate)_u > 0$ since $0 < \rate < 1$. Indeed, at a first contact $u_c>u_i$ with $\delta$ from above, the left difference quotients $[\rate(u_c)-\rate(u_c-\varepsilon)]/\varepsilon$ would be nonpositive. Differentiability gives $(\rate)_u(u_c)\le0$, a contradiction.

Fix any finite $u_1>u_i$ and let $m=\min_{[u_i,u_1]}F(e^u)>0$. Before the earlier of $u_1$ and the maximal endpoint, $H\ge\sqrt{\delta m}$, so $\eta_u\le 1/(a_i\sqrt{\delta m})$. This bounds $\eta$, then all four moment derivatives and all five state variables. Also $V\ge V(a_i)>0$ and $F-c_0/\sqrt V\ge\delta m$. The trajectory thus remains in a compact subset of the open domain on the finite interval. If the maximal endpoint were at or before $u_1$, bounded derivatives would give an interior limiting state there, from which the local theorem extends the solution. This contradiction proves continuation on every finite forward interval.
\end{proof}

\begin{theorem}[Negative forcing from the singular endpoint]
\label{thm:negative_origin}
Let $F(a)=Ra^{-4}+Ma^{-3}$ with $R>0$ and $M\ge0$. For every constant $c=-c_0<0$ there is exactly one continuous expanding solution on $(0,\infty)$ with finite past conformal time and volume at every finite scale factor. With $k=c_0/B_r$ and $\kappa=1/(1+k)$, it satisfies
\[
  \inf_{a>0} H^2(a)/F(a)>0,\qquad
  \lim_{a\downarrow0} H^2(a)/F(a)=\kappa,\qquad
  \lim_{a\downarrow0}\Om(a)=-k .
\]
\end{theorem}

\begin{proof}
\emph{Existence.} Let $a_n=1/n$. Use $H_n^2=\kappa F$ below $a_n$. Each reciprocal rate is multiplied by $\kappa^{-1/2}$ relative to the reference past. Fourfold homogeneity gives $V_n(a_n)=\kappa^{-2}\VF(a_n)$ and hence
\[
 F(a_n)\sqrt{V_n(a_n)}=C(a_n)/\kappa\ge B_r+c_0,\qquad
 H_n^2(a_n)/F(a_n)=1-c_0\kappa/C(a_n)\ge\kappa
\]
on taking the coupled value at the junction. Proposition~\ref{prop:neg_cont} extends each branch to every larger $a$. For its barrier argument take
\[
 \delta=\min\left\{\frac14,\frac{\kappa}{2},\left(\frac{3}{32k^2}\right)^2\right\}.
\]
This choice is independent of $n$ and satisfies $0<\delta<\min\{\kappa,1/2\}$ and $6B_r^2/\sqrt{\delta}\ge64c_0^2>32c_0^2$. Thus $\delta F\le H_n^2\le F$ on the full positive axis, including the prescribed region, for every $n$.

Fix $0<b<A<\infty$ and discard the finitely many indices with $a_n\ge b$. The conformal increments on $(0,A]$ are bounded by $\eta_F(A)/\sqrt\delta$. The formula for $V_u$ in the preceding proof bounds $\dd V_n/\dd a$ uniformly on $[b,A]$, since $a\ge b$, $H_n\ge\sqrt{\delta F}$ and $\int_0^A x^2/H_F(x)\,\dd x<\infty$. Also $V_n\ge\VF(b)>0$ there. Differentiating $H_n^2=F-c_0/\sqrt{V_n}$ now bounds $H_n'$ uniformly on $[b,A]$. By the Arzel\`a--Ascoli theorem and a diagonal subsequence on $[1/j,j]$, $j\ge2$, we obtain local uniform convergence to a continuous $H$ with the same two-sided bounds.

At each fixed $a>0$, the inner integrands in~\eqref{eq:V_def} are dominated by $1/(x^2\sqrt{\delta F(x)})$, integrable at zero. After taking their limits, the outer integrands are bounded by $x^2(\eta_F(a)/\sqrt\delta)^3/\sqrt{\delta F(x)}$. Dominated convergence gives $V_n(a)\to V(a)$. Since $a>a_n$ eventually, the coupled equation passes to the limit at every $a>0$. The constant $\delta$ survives the limit and is independent of the compact interval. Thus the constructed solution satisfies $H^2/F\ge\delta$ on $(0,\infty)$. The bound on the inner integrand gives finite conformal time at every finite $a$.

\medskip
\noindent\emph{The past limit for any solution.}
Consider an arbitrary continuous positive solution with finite past integrals, without assuming a limit for $\rate$ or a lower bound on it. Use conformal time $\eta$ measured from $a=0$ and write $A(\eta)$ for the scale factor. The inverse exists since $\dd\eta/\dd a=1/(a^2H)>0$. It extends continuously to $A(0)=0$ and is differentiable for $\eta>0$. Theorem~\ref{thm:frozen_neg} gives $H<H_F$. Thus a global branch covers all $\eta>0$ because $\int_1^\infty \dd a/\sqrt{R+Ma}=\infty$. Changing variables in~\eqref{eq:V_def} gives
\begin{equation}
\label{eq:negative_conformal}
 V_A(\eta)=\frac{4\pi}{3}\int_0^\eta A(y)^4(\eta-y)^3\,\dd y,
 \qquad
 (A')^2=R+MA-\frac{c_0 A^4}{\sqrt{V_A}},\quad A'>0.
\end{equation}

The cone integral preserves order for $A\ge0$. For $P(y)=p(y-h)$ with $p>0$ and $h<\eta$, the substitution $x=(y-h)/(\eta-h)$ and $\int_0^1 x^4(1-x)^3\,\dd x=1/280$ give
\[
 \frac{4\pi}{3}\int_h^\eta P(y)^4(\eta-y)^3\,\dd y
 =B_r^2 p^4(\eta-h)^8
 =B_r^2 P(\eta)^8/p^4.
\]
We will prove
\begin{equation}
\label{eq:negative_squeeze}
 \sqrt{\kappa R}\le \frac{A(\eta)}{\eta}
 \le \sqrt{\kappa(R+MA(\eta))}\qquad(\eta>0).
\end{equation}

For the lower bound fix $0<p<\sqrt{\kappa R}$ and $h>0$. At $h$ we have $A(h)>P(h)=0$. At a first contact from above at $\eta>h$, the left derivative would give $A'(\eta)\le p$. On $[h,\eta]$ we have $A\ge P\ge0$, and the earlier part of the cone is nonnegative, so $\sqrt{V_A(\eta)}\ge B_r A(\eta)^4/p^2$. Equation~\eqref{eq:negative_conformal} would give $(A')^2\ge R-kp^2>p^2$, a contradiction. Let $h\downarrow0$ and then $p\uparrow\sqrt{\kappa R}$.

For the upper bound fix $T>0$, take $p>\sqrt{\kappa(R+MA(T))}$ and now set $h<0$. At zero $A(0)<P(0)$. At a first contact from below at $0<\eta\le T$ we would have $A'(\eta)\ge p$. The cone is bounded above by the line integral on $[0,\eta]$ and hence by its extension to $[h,\eta]$. The added part is used only to bound the integral. Thus $\sqrt{V_A(\eta)}\le B_r A(\eta)^4/p^2$ and $(A')^2\le R+MA(T)-kp^2<p^2$. Let $h\uparrow0$ and then decrease $p$ to the stated threshold at $T$. This proves~\eqref{eq:negative_squeeze} because $T$ was arbitrary.

Consequently $A(\eta)/\eta\to p_0=\sqrt{\kappa R}$ at zero. Indeed, for $0<y\le\eta$ the upper bound on $A(y)/y$ uses $A(y)\le A(\eta)$. Inserting both linear bounds in the cone integral gives
\[
 B_r^2 p_0^4\le \frac{V_A(\eta)}{\eta^8}
 \le B_r^2\kappa^2(R+MA(\eta))^2 .
\]
As $\eta\downarrow0$ the two bounds coincide. Hence
$A(\eta)^4/\sqrt{V_A(\eta)}\to p_0^2/B_r$.
Substitution into~\eqref{eq:negative_conformal} yields $(A')^2\to R-kp_0^2=p_0^2$. Thus $\rate=(A')^2/(R+MA)\to\kappa$ and $\Om\to1-1/\kappa=-k$. This step uses the equation, without differentiating a limiting asymptotic relation.

\medskip
\noindent\emph{Uniqueness.}
For any two solutions $A_1,A_2$, the ratio $A_1/A_2$ extends continuously to one at zero. If it ever exceeds one, take a maximum $\lambda>1$ on the interval from zero to such a time. At a maximizing time $\eta_*>0$, $A_1(\eta_*)=\lambda A_2(\eta_*)$ and the left derivative gives $A_1'(\eta_*)\ge\lambda A_2'(\eta_*)$. But $A_1\le\lambda A_2$ throughout the past, so $V_{A_1}(\eta_*)\le\lambda^4 V_{A_2}(\eta_*)$. Thus the magnitude of the negative term increases by at least a factor $\lambda^2$. With its sign retained, the comparison reads
\[
 -\frac{c_0 A_1(\eta_*)^4}{\sqrt{V_{A_1}(\eta_*)}}
 \le -\lambda^2\frac{c_0 A_2(\eta_*)^4}{\sqrt{V_{A_2}(\eta_*)}} .
\]
Subtracting $\lambda^2$ times~\eqref{eq:negative_conformal} for $A_2$ from the corresponding differential equation for $A_1$ at $\eta_*$ yields
\[
 (A_1')^2-\lambda^2(A_2')^2
 \le -( \lambda^2-1)R-\lambda(\lambda-1)M A_2<0,
\]
contradicting positivity of the derivatives and the contact inequality. Interchanging the solutions gives equality. Inverting $A$ recovers $H=A'/A^2$ at each scale factor. Finally, every subsequence of the approximants above has a further locally uniformly convergent subsequence by the same bounds. Uniqueness identifies every such limit, proving local uniform convergence of the full sequence.
\end{proof}

\begin{remark}
For a numerical check of the finite-start problem in Proposition~\ref{prop:neg_cont}, set $a_i=1/10001$, use the densities of Section~\ref{sec:diagnostics} with $\omega_m=0.143$ and prescribe $H^2=\kappa F$ before $a_i$, with $\kappa$ as in Theorem~\ref{thm:negative_origin}. The same junction inequality applies. This prescribed past need not satisfy the coupled equation in the presence of matter. On an 800-node grid in $\ln a$, the fractions at $a=1$ for $c\in\{-0.02,-0.05,-0.10,-0.25\}$ differ from the pure-matter values $c/B_m$ by less than $5\times10^{-4}$. Appendix~\ref{app:certs} separates this comparison from discretization effects. The convergence proved above for $a_i=1/n$ concerns exact solutions as the starting scale tends to zero. Refining a grid at fixed $a_i$ tests a different limit.
\end{remark}

\section{Probability bounds for fixed parameters}
\label{sec:fixed}

We now take stochastic forcing $c(a) = \alpha\,\xi_{s(a)}$ with fixed $\alpha > 0$, $\tau > 0$, and deterministic reference scale $\Vref > 0$, where $s(a) = \ln(V(a)/\Vref)$ and $\xi$ is a stationary unit-variance OU process on the entire real line. We use the stationary solution driven by two-sided Brownian increments,
\begin{equation}
\label{eq:ou_sde}
\dd\xi_s = -\frac{1}{\tau}\xi_s\,\dd s + \sqrt{\frac{2}{\tau}}\,\dd W_s,
\qquad
\Cov(\xi_s, \xi_{s'}) = e^{-|s - s'|/\tau}.
\end{equation}

The correlation time $\tau$ is measured in units of $\ln V$. For example, if $\mathcal B$ is Brownian motion in volume, the centered Gaussian process $\mathcal B(V)/\sqrt V$ has covariance $\min(V,V')/\sqrt{VV'}=e^{-|s-s'|/2}$. It realizes precisely $\tau=2$. Varying $\tau$ tests a wider family of temporal correlations at the same marginal variance.

Fix $0 < a_1 < a_2 < a_0 = 1$, an early tolerance $f \in (0,1)$, and a late threshold $r \in (f, 1)$. Prescribe a deterministic positive measurable expansion history on $(0, a_1)$ satisfying $|1-F(a)/H^2(a)|\le f$, and initialize~\eqref{eq:friedmann} at $a_1$ using that past volume (allowing an initial jump in $H$). On this prescribed past, $\Om$ denotes only $1-F/H^2$. The stochastic equation is imposed from $a_1$ onward. Let $\joint$ denote the pathwise event that~\eqref{eq:friedmann} admits a continuous positive expanding branch on $[a_1, 1]$ satisfying
\begin{equation}
\label{eq:event_J}
|\Om(a)| \le f \quad \forall\, a \in [a_1, a_2],
\qquad
\sup_{a \in [a_2, 1]} \Om(a) \ge r.
\end{equation}
No lower bound on negative excursions is imposed after $a_2$. The full expanding branch must exist through today. We use $z$ for the starting redshift $a_1^{-1}-1$. The late inequality in~\eqref{eq:event_J} tests the maximum on a compact interval, so equality at the final endpoint counts. The relaxed test shortens the early interval and lowers the late threshold simultaneously.

\paragraph{Measurability of the expansion test.}
For fixed background and deterministic prehistory, $\joint$ is Borel in the continuous driver with the topology of uniform convergence on compact sets. This remains true for the existence of some positive amplitude and memory time on the common standardized path of Section~\ref{sec:adaptive}. To see this, for each integer $n\ge1$ restrict the witness branch to $1/n\le H\le n$ on $[a_1,1]$, and each selectable parameter to $[1/n,n]$. We show that this restricted set of drivers is closed.

Take a convergent sequence of such drivers and a witness for each. Extract a convergent subsequence of the parameters. The volume at $a_1$ is a common positive constant. All earlier moments are finite because $H^{-1}\le\sqrt{1+f}/H_F$ there and~\eqref{eq:admissible_F} gives $H_F^{-1}=O(a^{3/2})$ near zero. On $[a_1,1]$ the conformal increments and the moment integrals in~\eqref{eq:four_moment} have uniformly bounded derivatives from the right at $a_1$ and throughout the interior. Hence the volumes are uniformly Lipschitz and bounded above and away from zero. Both the absolute clock and the rescaled clock $\ln[V(a)/V(a_1)]/\tau$ are therefore equicontinuous with ranges in a common compact interval.

The converging drivers are equicontinuous on that interval. Equation~\eqref{eq:friedmann} now gives equicontinuity of the squared Hubble rates and, by the lower bound, of the rates themselves. Arzel\`a--Ascoli gives a uniformly converging subsequence. The fixed past and uniform convergence of the reciprocals imply convergence of the cone integrals, so the limit satisfies the equation and both closed fraction inequalities. This proves closedness. Taking the countable union over $n$ recovers all positive continuous witnesses. When the background and prehistory also vary, Appendix~\ref{app:scan_meas} establishes measurability in the completed path law.

The existential formulation does not introduce a choice between competing positive branches. To see this, take $a_i=a_1$ and write the clock as $s=\ln(V/V_i)$ with $V_i=V(a_1)$. Each positive continuous witness has $\dd V/\dd t=4\pi J_2/a>0$ by the cone identity in Section~\ref{sec:clock}. It therefore yields a solution of~\eqref{eq:raw_clock_ode} with fixed initial moments and a prescribed continuous input, shifted by $\ln(V_i/\Vref)$ on the absolute clock. While $\clockD>0$ and $J_2>0$, that field is locally Lipschitz in the state, even if the input is only continuous in time. The argument uses only $F\in C^1$ on $[a_1,1]$. Two witnesses thus agree up to the earlier arrival at $a=1$. Strict increase of $a$ forces the same arrival time, and changing back to $a$ gives the same $H$. This is a deterministic statement for each path and candidate. It requires no common exceptional set for a continuum of parameter values.

\paragraph{What a fractional excursion measures.}
On a positive stochastic branch the expansion rate is continuous, but almost surely it has no finite derivative at any interior scale factor. Here is a pathwise justification. On a bounded time interval, a finite derivative of Brownian motion at some $t$ would imply $|W_u-W_t|\le m|u-t|$ near $t$ for some positive integer $m$. On every sufficiently fine dyadic mesh of size $h=2^{-n}$, take the grid point immediately to the left of $t$ (or $t$ itself at a node). Each of the next three successive increments then has modulus at most $6mh$. For a fixed starting node these increments are independent $N(0,h)$ variables. The probability that all three satisfy the bound is at most $(12m\sqrt{h}/\sqrt{2\pi})^3$, by the maximum of the normal density. There are $O(h^{-1})$ possible starting nodes. The resulting $O_m(\sqrt h)$ bound is summable in $n$. Borel--Cantelli and a countable union over $m$ and integer horizons exclude every such interior point. The same reasoning covers bounded intervals on either side of zero for the two-sided process.

The OU equation~\eqref{eq:ou_sde} adds a continuously differentiable drift integral to a nonzero multiple of Brownian motion. It therefore preserves this lack of differentiability. By the cone identity, $V$ is $C^1$ on the branch with $\dd V/\dd a=4\pi J_2/(a^2 H)>0$. The map to log-volume, including any fixed shift and positive rescaling along a given history, has a $C^1$ local inverse. If $H$ were differentiable at one interior point, then so would be
\[
 \xi_{s(a)}=\frac{\sqrt{V(a)}}{\alpha}\bigl[H^2(a)-F(a)\bigr],
\]
contradicting the OU path property after this inverse change of variable. For the coupling in Section~\ref{sec:adaptive}, fix a realization of $X$ that is nowhere differentiable on $(0,\infty)$. This single event of probability one is defined without reference to any candidate. For every positive branch the map $a\mapsto\ln[V(a)/V(a_1)]/\tau$ has strictly positive continuous derivative and hence a local $C^1$ inverse at each interior point. Differentiability of the composition at any such point would imply differentiability of that same $X$ at the corresponding time. This pathwise argument covers all candidates without a union of exceptional sets. Since $\dot a=aH>0$, a finite $\ddot a$ would also give a finite derivative of $H$ with respect to $a$. The threshold in~\eqref{eq:event_J} instead concerns the instantaneous share of $H^2$, which is defined without differentiating the path.

\paragraph{Why the negative exit counts.}

The auxiliary level $-g$ in the next lemma records the first large negative excursion. A path that reaches it before $r$ is counted in the upper bound even if it never recovers. This allows us to control the clock up to the first exit without assuming how negative the fraction may become later.

\begin{lemma}[Deterministic-clock splitting and common-slope ratio]
\label{lem:clock_split}
Let $F$ satisfy~\eqref{eq:admissible_F}, and fix an auxiliary barrier $g > f$. Define
\begin{equation}
\label{eq:B_prime_def}
B' \coloneqq \frac{f(1+f)\,C(a_2)}{\alpha(1-f)},
\qquad
m_h \coloneqq \min\!\left\{r,\, \frac{g(1-r)}{1+g}\right\},
\qquad
s_* \coloneqq \ln\!\left(\frac{(1-f)^2 \VF(a_2)}{\Vref}\right).
\end{equation}
Set $q_2 \coloneqq q_F(a_2) \in [3,4]$, $U \coloneqq \ln(a_2/a_1)$, $W_0 \coloneqq \ln(1/a_2)$, and
\[
e_0 \coloneqq 2\ln\!\left(\frac{1+f}{1-f}\right),
\qquad
e_1 \coloneqq \ln\!\left(\frac{3360}{1485}\right) + 2\ln\!\left(\frac{1+g}{1-f}\right).
\]
Suppose $T_0, D_0, L' > 0$ satisfy $6U - e_0 \ge T_0$, $6W_0 + e_1 \le D_0$, and $m_h(1-f)/[f(1+f)] \ge 1 + L'$. Put $T' \coloneqq (q_2/3)T_0$ and $D' \coloneqq (q_2/3)D_0$. Then on the event $\joint$, $s_* - s(a_1) \ge T'$ and there exists a first hitting scale $a_h \in (a_2, 1]$ of $\Om \in \{r, -g\}$ such that
\begin{equation}
\label{eq:necessary_fixed}
\max_{s \in [s(a_1),\, s_*]} |\xi_s| \le B',
\qquad
s(a_h) \in [s_*,\, s_* + D'],
\qquad
|\xi_{s(a_h)}| \ge (1 + L') B',
\end{equation}
and in particular $\max_{s \in [s_* - T',\, s_*]} |\xi_s| \le B'$.
\end{lemma}

\begin{proof}
On $\joint$, $|\Om(a)| \le f$ holds on $(0, a_2]$, so $H(a)^{-1} = \sqrt{1-\Om(a)}/H_F(a)$ lies between $\sqrt{1-f}/H_F(a)$ and $\sqrt{1+f}/H_F(a)$. The integrand in the cone formula contains one reciprocal rate and the cube of an integral of reciprocal rates, all with nonnegative weights. Thus pointwise order is preserved. By the fourth-power homogeneity of~\eqref{eq:V_def}, $(1-f)^2\VF(a) \le V(a) \le (1+f)^2\VF(a)$ on $(0,a_2]$. Since $C(a) = F(a)\sqrt{\VF(a)}$ is non-decreasing (Proposition~\ref{prop:C_monotone}), every $a \in [a_1, a_2]$ satisfies
\[
|\xi_{s(a)}| = \frac{|\Om(a)|\,H^2(a)\sqrt{V(a)}}{\alpha}
\le \frac{f}{\alpha}\cdot\frac{F(a)}{1-f}\cdot(1+f)\sqrt{\VF(a)}
= \frac{f(1+f)\,C(a)}{\alpha(1-f)} \le B'.
\]
By monotonicity of $q_F$, $q_F(a) \ge q_2$ on $[a_1, a_2]$ and $q_F(a) \le q_2$ on $[a_2, 1]$. Integrating $\dd\ln F/\dd\ln a = -q_F$ and using $\VF = C^2/F^2$ together with $C(a_2)/C(a_1) \ge 1$ and $(C(1)/C(a_2))^2 \le B_m^2/B_r^2 = 3360/1485$ yields
\[
\ln\frac{\VF(a_2)}{\VF(a_1)} \ge 2q_2 U,
\qquad
\ln\frac{\VF(1)}{\VF(a_2)} \le 2q_2 W_0 + \ln\!\left(\frac{3360}{1485}\right).
\]
Consequently $s(a_2) \ge s_*$, while $s_* - s(a_1) \ge \ln(\VF(a_2)/\VF(a_1)) - e_0 \ge 2q_2 U - e_0$. Since $q_2/3 \ge 1$ and $e_0 > 0$, $2q_2 U - e_0 \ge (q_2/3)(6U - e_0) \ge (q_2/3)T_0 = T'$. Continuity and strict monotonicity of $a \mapsto s(a)$ ensure that $[s_* - T', s_*] \subseteq [s(a_1), s_*] \subseteq [s(a_1), s(a_2)]$, giving the first inequality in~\eqref{eq:necessary_fixed} and its restriction to $[s_* - T', s_*]$.

For the late excursion, define $a_h \coloneqq \inf\{a \in [a_2, 1] : \Om(a) \ge r \text{ or } \Om(a) \le -g\}$. Because $\Om(a_2) \in [-f, f] \subset (-g, r)$ and $\sup_{[a_2,1]} \Om \ge r$, continuity ensures $a_h \in (a_2, 1]$ exists and $-g \le \Om(b) \le r$ on $[a_2,a_h]$. The same bounds hold on $(0,a_2]$ by the prescribed past and the early cut, even at a jump at $a_1$. Thus $(1-r)^2\VF(a_h) \le V(a_h) \le (1+g)^2\VF(a_h) \le (1+g)^2\VF(1)$. Hence $s(a_h) \ge s(a_2) \ge s_*$ and
\[
s(a_h) - s_* \le \ln\frac{\VF(1)}{\VF(a_2)} + 2\ln\!\left(\frac{1+g}{1-f}\right) \le 2q_2 W_0 + e_1 \le \frac{q_2}{3}(6W_0 + e_1) \le \frac{q_2}{3}D_0 = D',
\]
using $q_2/3 \ge 1$ and $e_1 > 0$. Finally, at $a_h$, if $\Om(a_h) = r$ then $H^2(a_h) = F(a_h)/(1-r)$ cancels the factor $1-r$ in $\sqrt{V(a_h)} \ge (1-r)\sqrt{\VF(a_h)}$, giving $|\xi_{s(a_h)}| \ge r C(a_h)/\alpha$; if $\Om(a_h) = -g$ then $H^2(a_h) = F(a_h)/(1+g)$, giving $|\xi_{s(a_h)}| \ge g(1-r) C(a_h)/[(1+g)\alpha]$. Since $C(a_h) \ge C(a_2)$, in both cases $|\xi_{s(a_h)}|/B' \ge m_h(1-f)/[f(1+f)] \ge 1 + L'$.
\end{proof}

\begin{lemma}[Dirichlet eigenvalue and OU survival bound]
\label{lem:ou_survival}
Let $X_t$ be the unit-time stationary OU process ($\dd X_t = -X_t\,\dd t + \sqrt{2}\,\dd W_t$) with generator $\generator = \partial_x^2 - x\partial_x$. Define
\begin{equation}
\label{eq:psi_lambda_def}
\begin{aligned}
\psi(x) &\coloneqq \int_0^{|x|} e^{y^2/2}\!\left(\int_0^y e^{-z^2/2}\,\dd z\right)\dd y,\\
\lambda(B) &\coloneqq \max\!\left\{\frac{\pi^2}{4B^2} - \frac{1}{2},\, \frac{1}{\psi(B)}\right\},
\qquad
m(B) \coloneqq \min\!\left\{1,\, \sqrt{\frac{2}{\pi}}\,B\right\}.
\end{aligned}
\end{equation}
Then for every $B > 0$ and deterministic duration $T > 0$,
\begin{equation}
\label{eq:ou_survival}
\Prob\!\left(\max_{0 \le t \le T} |X_t| \le B\right) \le m(B)\, e^{-\lambda(B) T}.
\end{equation}
\end{lemma}

\noindent\textit{Proof strategy.} The Dirichlet ground-state eigenvalue controls survival. Conjugation by the square root of the Gaussian density gives the first bound in~\eqref{eq:psi_lambda_def} by the interval Poincar\'e inequality. Comparison of the original OU ground state with the mean exit time gives the second. Appendix~\ref{app:spectral} proves both estimates and treats contact with the boundary.

For background on OU first passage to a constant boundary see Ricciardi and Sato~\cite{Ricciardi1988}. The next lemma derives the two-sided exit transform in our normalization.

\begin{lemma}[Innovation hitting-time Laplace transform and Dynkin bound]
\label{lem:laplace_hitting}
Let $Y_t = \sqrt{2}\int_0^t e^{-(t-u)}\,\dd\widetilde{W}_u$ be a unit-time OU process started at $Y_0 = 0$, and let $\sigma_y \coloneqq \inf\{t \ge 0 : |Y_t| \ge y\}$ for $y > 0$. For any $a > 0$, define the entire even function
\begin{equation}
\label{eq:ha_series}
h_a(x) \coloneqq \sum_{n=0}^{\infty} \beta_n x^{2n} = {}_1F_1\!\left(\frac{a}{2};\,\frac{1}{2};\,\frac{x^2}{2}\right),
\qquad
\beta_0 = 1,\quad \beta_{n+1} = \frac{a + 2n}{(2n+2)(2n+1)}\,\beta_n.
\end{equation}
Then $\generator h_a = a h_a$, $\E[e^{-a\sigma_y}\mathbf{1}_{\{\sigma_y < \infty\}}] = 1/h_a(y)$, and for every $d > 0$,
\begin{equation}
\label{eq:innovation_bounds}
\Prob(\sigma_y \le d) \le \frac{e^{a d}}{h_a(y)},
\qquad
\Prob(\sigma_y \le d) \le \frac{d}{\psi(y)}.
\end{equation}
\end{lemma}

\begin{proof}
Since $\beta_{n+1}/\beta_n \to 0$, the series~\eqref{eq:ha_series} and its termwise derivatives converge uniformly on compact sets, and the $x^{2n}$ coefficient of $h_a'' - x h_a'$ is $(2n+2)(2n+1)\beta_{n+1} - 2n \beta_n = a \beta_n$, so $\generator h_a = a h_a$. Applying It\^o's formula to $e^{-at} h_a(Y_t)$ up to $\sigma_y\wedge d$ gives a bounded stopped martingale and hence
\[
1 = h_a(0) = h_a(y)\,\E\!\left[e^{-a\sigma_y}\mathbf{1}_{\{\sigma_y \le d\}}\right] + e^{-ad}\,\E\!\left[h_a(Y_d)\mathbf{1}_{\{\sigma_y > d\}}\right].
\]
Because $h_a > 0$ is even and increasing on $[0,\infty)$, the second term lies in $[0, e^{-ad}h_a(y)]$. Dropping it gives $\Prob(\sigma_y \le d) \le e^{ad}/h_a(y)$, while letting $d \to \infty$ gives $\E[e^{-a\sigma_y}\mathbf{1}_{\{\sigma_y < \infty\}}] = 1/h_a(y)$ by monotone convergence. Similarly, applying It\^o's formula to $\psi(Y_t)$ (with $\generator\psi = 1$ and $\psi(0)=0$) up to $\sigma_y \wedge d$ yields $\psi(y)\Prob(\sigma_y \le d) \le \E[\psi(Y_{\sigma_y \wedge d})] = \E[\sigma_y \wedge d] \le d$.
\end{proof}

\begin{theorem}[Uniform bound for preselected parameters]
\label{thm:fixed_uniform}
Fix $f = 0.045$, $a_2 = 1/1001$, $a_1 = 1/(1+z)$, and any admissible background $F$ satisfying~\eqref{eq:admissible_F}. Then uniformly over all fixed $\alpha > 0$ and $\tau > 0$,
\begin{equation}
\label{eq:fixed_uniform_result}
\sup_{\alpha > 0,\,\tau > 0} \Prob(\joint) \le
\begin{cases}
3.1 \times 10^{-9} & (z = 10^9,\; r = 0.5),\\
5.11 \times 10^{-6} & (z = 10^6,\; r = 0.4).
\end{cases}
\end{equation}
\end{theorem}

\begin{proof}
Let $\mathcal F_{s_*}=\sigma(\xi_u:u\le s_*)$. Decompose $\xi_{s_* + \tau t} = e^{-t}\xi_{s_*} + Y_t$ for $t \ge 0$, where $Y_t = \sqrt{2}\int_0^t e^{-(t-u)}\,\dd\widetilde{W}_u$ is independent of $\mathcal{F}_{s_*}$. Use $(g,T_0,D_0,L')=(100,82,52,9.05)$ for the baseline and $(2,41,45,7.12)$ for the relaxed test. The inequalities in Lemma~\ref{lem:clock_split} are verified as in Appendix~\ref{app:certs}. On the necessary event~\eqref{eq:necessary_fixed} of Lemma~\ref{lem:clock_split}, $|\xi_{s_*}| \le B'$ and $|\xi_{s(a_h)}| \ge (1+L')B'$ at some $t_h = (s(a_h)-s_*)/\tau \in [0, D'/\tau]$, so $|Y_{t_h}| \ge L' B'$. Consequently success requires both
\[
 \max_{s_*-T'\le s\le s_*}|\xi_s|\le B'
 \quad\text{and}\quad
 \max_{0\le t\le D'/\tau}|Y_t|\ge L' B'.
\]
The first event belongs to $\mathcal F_{s_*}$ and the second depends only on $Y$. Both intervals are deterministic. Independence therefore gives a product bound for success without any stopping-time assumption on $t_h$. With $a=\lambda(B')T'/D'=\lambda(B')T_0/D_0$, the exponentials in~\eqref{eq:ou_survival} and~\eqref{eq:innovation_bounds} cancel, giving
\begin{equation}
\label{eq:tau_cancel}
\Prob(\joint) \le m(B')\,e^{-\lambda(B')T'/\tau}\,\frac{e^{a D'/\tau}}{h_a(L' B')} = \frac{m(B')}{h_{\lambda(B')T_0/D_0}(L' B')}.
\end{equation}
For the complementary large-$B'$ regime, using $m(B') \le 1$, $\lambda(B') \ge 1/\psi(B')$, and $D'/T' = D_0/T_0$, pairing $\Prob(\max_{s\in[s_*-T',s_*]} |\xi_s| \le B') \le \exp[-T'/(\tau\psi(B'))]$ with $\Prob(\sigma_{L'B'} \le D'/\tau) \le D'/[\tau\psi(L'B')]$ and maximizing $x e^{-x} \le e^{-1}$ over $x = T'/(\tau\psi(B'))$ gives
\begin{equation}
\label{eq:large_B_psi}
\Prob(\joint) \le \frac{D_0}{e T_0}\frac{\psi(B')}{\psi(L' B')}.
\end{equation}
From $\psi'' = 1 + x\psi'$ with $\psi(0)=\psi'(0)=0$, $\psi(x) = \sum_{j\ge 1} a_j x^{2j}$ with $a_1 = 1/2$ and $a_{j+1} = 2j a_j / [(2j+2)(2j+1)] > 0$. Setting $v = (B')^2$, the derivative with respect to $v$ of $\psi(L' B')/\psi(B')$ has numerator $\sum_{i > j} (i-j)((L')^{2i} - (L')^{2j}) a_i a_j v^{i+j-1} > 0$ for $L' > 1$. Hence $\psi(B')/\psi(L'B')$ is decreasing on $B' \ge 1$ and attains its maximum at $B' = 1$. Bounding the inner integral of $\psi(1)$ by $y$ gives $\psi(1) \le e^{1/2} - 1$; for $x \ge 2$, restricting the outer integral to $[1, x]$ and using $\int_0^1 e^{-z^2/2}\,\dd z \ge \int_0^1 (1-z^2/2)\,\dd z = 5/6$ and $1 \ge y/x$ yields $\psi(x) \ge \frac{5}{6}(e^{x^2/2} - e^{1/2})/x \ge e^{x^2/2}/(2x)$ (since $e^{3/2} > 5/2$).

For $0 < B' \le 1$, cover $(0,1]$ by $100$ intervals $[l, u] = [i/100, (i+1)/100]$ ($0 \le i \le 99$). Using the Machin lower bound $\pi > 281476/89625 > 3.14$ (verified in Appendix~\ref{app:certs}), on each cell we have $(a+2n)(B')^2 \ge (3.14^2/4 - u^2/2)(T_0/D_0) + 2n l^2 \eqqcolon A_{i,n} > 0$, so the recursion $v_0 = 1$, $v_{n+1} = v_n (L')^2 A_{i,n}/[(2n+2)(2n+1)]$ satisfies $\beta_n (L'B')^{2n} \ge v_n$. Since $\pi > 3.14 > 25/8$ gives $m(B') \le \sqrt{2/\pi}\,u < \frac{4}{5}u$, the cell maximum of~\eqref{eq:tau_cancel} is at most $(4u/5)/\sum_{n=0}^{24} v_n$.
For $B'\ge1$, the preceding bounds on $\psi$ and $e>2.71$ give
\[
 \Prob(\joint)\le \frac{2D_0 L'}{2.71 T_0}
       (e^{1/2}-1)e^{-(L')^2/2}.
\]
In units of $10^{-10}$, rounding upward gives $1$ for this tail in either regime and $31$ and $51069$ for the respective grid maxima. The radius is fixed in advance, so we take the larger of the two bounds in each regime. This gives $31/10^{10} = 3.1\times 10^{-9}$ and $51069/10^{10} < 5.11\times 10^{-6}$, respectively.
\end{proof}

\begin{remark}
For fixed $F$, the necessary conditions in Lemma~\ref{lem:clock_split} also accommodate a random prehistory on $(0, a_1)$, provided $|\Om| \le f$ holds on the prehistory and the unconditional law of $\xi$ on the deterministic interval $[s_* - T', s_* + D']$ remains stationary OU. This is an unconditional statement on the absolute clock. It uses only the strip and the subsequent excursion inside that deterministic interval, without conditioning on the realized past geometry. Randomly recentering at a noise-dependent starting time would require a separate check of the driver law. For the deterministic prehistory of Theorem~\ref{thm:fixed_uniform} and given $\tau$, a separate estimate keeps the survival exponential and starts the late process at its actual value at $s_*$. Table~\ref{tab:fixed_tau} is particularly useful for short memory, including Brownian noise in volume. At long memory one can take the smaller of this estimate and the uniform bounds. Appendix~\ref{app:certs} derives this estimate. The software~\cite{YanSoftware} checks the rounded bounds by two independent calculations.
\end{remark}

\begin{table}[htb]
\caption{Upper bounds on $\sup_{\alpha>0}\Prob(\joint)$ at fixed $\tau$, verified independently by interval arithmetic and integer enclosures. The respective $(g,K,T,D)$ are $(100,6.68,82,65)$ and $(2,5.4,41,58)$.}
\label{tab:fixed_tau}
\setlength{\tabcolsep}{2.8pt}
\renewcommand{\arraystretch}{1.17}
\centering\small
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}rccccccc@{}}
\toprule
Memory $\tau$ & $1$ & $2$ & $4$ & $8$ & $16$ & $32$ & $64$\\
\midrule
Baseline ($z=10^9, r=0.5$) & $3.25\times 10^{-38}$ & $2.06\times 10^{-30}$ & $3.63\times 10^{-23}$ & $2.68\times 10^{-17}$ & $8.15\times 10^{-13}$ & $1.54\times 10^{-9}$ & $3.17\times 10^{-7}$\\
Relaxed ($z=10^6, r=0.4$) & $2.53\times 10^{-22}$ & $2.19\times 10^{-17}$ & $4.08\times 10^{-13}$ & $8.63\times 10^{-10}$ & $2.47\times 10^{-7}$ & $1.33\times 10^{-5}$ & $1.95\times 10^{-4}$\\
\bottomrule
\end{tabular}
}
\end{table}

\section{Parameter selection on a common noise path}
\label{sec:adaptive}

The fixed-parameter bound controls the probability of success for any one preselected model. A scan asks whether \emph{some} model succeeds on the same realization. This depends on how the models share noise. We give two couplings and use $\Prob^*$, the infimum of the probabilities of measurable supersets. For Borel events it equals ordinary probability.

\begin{theorem}[Fixed-$\tau$, path-adaptive amplitude on the absolute clock]
\label{thm:adaptive_alpha}
Fix $f = 0.045$, $a_2 = 1/1001$, $a_1 = 1/(1+z)$, an admissible background $F$ satisfying~\eqref{eq:admissible_F}, $\Vref > 0$, and a qualifying prehistory on $(0,a_1)$. For each fixed $\tau > 0$, couple all amplitudes $\alpha > 0$ to the same continuous stationary OU trajectory $\xi$ on the absolute log-volume axis. Let $\joint_\alpha$ denote the event~\eqref{eq:event_J} at amplitude $\alpha$. Then
\begin{equation}
\label{eq:adaptive_alpha_bound}
\sup_{\tau > 0} \Prob_\tau^*\!\left(\bigcup_{\alpha > 0} \joint_\alpha\right) \le
\begin{cases}
3.00 \times 10^{-7} & (z = 10^9,\; r = 0.5),\\
3.01 \times 10^{-4} & (z = 10^6,\; r = 0.4).
\end{cases}
\end{equation}
\end{theorem}

\noindent\textit{Proof strategy.} At the deterministic split the maximum $A$ of the past noise magnitude is independent of the maximum $S$ of the subsequent innovation magnitude. Eliminating the amplitude gives the necessary condition $S\ge LA$ for a deterministic $L>1$. Appendix~\ref{app:adaptive_proof} bounds its probability by partitioning the range of $A$.

We next allow the memory time $\tau > 0$---and simultaneously the amplitude $\alpha > 0$, admissible background $F$, and qualifying prehistory---to be chosen after inspecting a single standardized OU trajectory. Let $X_0 \sim \mathcal{N}(0,1)$ be independent of a standard Brownian motion $W$, and define the continuous unit-time OU process
\begin{equation}
\label{eq:std_ou}
X_t = e^{-t} X_0 + \sqrt{2}\int_0^t e^{-(t-v)}\,\dd W_v \qquad (t \ge 0).
\end{equation}
Each candidate reads the same path at $t=\ln[V(a)/V(a_1)]/\tau$. For any fixed candidate the driver as a function of log-volume increment has the stationary OU law. Composing it with the history-dependent clock need not preserve Gaussian marginals at a fixed scale factor. The coupling shares the entire standardized path, including its future innovations.

\begin{theorem}[Joint selection of amplitude and memory time]
\label{thm:simultaneous}
Use the coupling~\eqref{eq:std_ou}, $f=0.045$, $a_2=1/1001$ and $a_1=1/(1+z)$. For each candidate let $B=f(1+f)C(a_2)/[\alpha(1-f)]$. Table~\ref{tab:simultaneous} bounds the outer probability that at least one candidate succeeds. In the first numerical column the band radius $B>0$ is fixed before the path is observed. The memory time, background and qualifying prehistory may vary subject to this fixed radius, with $\alpha$ determined by $B$ and $C(a_2)$. In the second numerical column $B$ may also depend on the path. In both columns the background satisfies~\eqref{eq:admissible_F}. All candidates share the same realization of $X$. In each column the success event is measurable under the completed OU law, so the outer probability equals its probability in that completion.
\end{theorem}

\noindent\textit{Proof strategy.} With adjustable memory time the split on the standardized clock can depend on the path. We instead use the first exit from a slightly wider deterministic band. The strong Markov property at that stopping time controls the subsequent excursion. Appendix~\ref{app:adaptive_proof} gives the covering argument. The measurability assertion is proved in Appendix~\ref{app:scan_meas}.

\begin{table}[htb]
\caption{Upper bounds under the common coupling~\eqref{eq:std_ou}. Each fraction is a rational upper bound. The accompanying decimal is rounded upward.}
\label{tab:simultaneous}
\centering\small
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}lcc@{}}
\toprule
Regime & Fixed $B$, selectable $\tau$ & Selectable $B,\tau,F$ and prehistory\\
\midrule
Baseline ($z=10^9,\, r=0.5$) & $1.13\times 10^{-9}$ ($11291876/10^{16}$) & $1.25\times 10^{-7}$ ($1241347694/10^{16}$)\\
Relaxed ($z=10^6,\, r=0.4$) & $2.08\times 10^{-6}$ ($20711602531/10^{16}$) & $1.44\times 10^{-4}$ ($1430619719144/10^{16}$)\\
\bottomrule
\end{tabular}
}
\end{table}

\paragraph{Which bound applies?}
With fixed $F$ and deterministic prehistory, $s_1=s(a_1)$ is common to all amplitudes. For each fixed $\tau$, the process $X_t=\xi_{s_1+\tau t}$ has the law in~\eqref{eq:std_ou}. Thus the fixed-$B$ column also improves the fixed-parameter baseline bound to $1.13\times10^{-9}$, and the joint scan improves the fixed-$\tau$ amplitude scan to $1.25\times10^{-7}$. For the relaxed test the corresponding bounds are $2.08\times10^{-6}$ and $1.44\times10^{-4}$. Indeed, for fixed background and history the map $\alpha\mapsto B$ is a deterministic bijection of $(0,\infty)$. A preselected amplitude fixes $B$, whereas the union over amplitudes allows all radii on that same path. This argument embeds each fixed-$\tau$ experiment separately. Thus~\eqref{eq:fixed_uniform_result} and~\eqref{eq:adaptive_alpha_bound} also admit the sharper bounds just stated under these hypotheses. A simultaneous scan uses the common $X$ specified above. At a fixed redshift, changing $\tau$ changes which part of the path is read, both through the time rescaling and through the evolving volume. This is a choice of coupling. The individual OU laws do not specify the joint law of a scan. In particular, this construction excludes separate noise draws for different candidates. For example, if one fixed candidate has success probability $p_{\rm hit}$, then $N$ independent trials with that same candidate succeed at least once with probability $1-(1-p_{\rm hit})^N$. No such multiplication of trials occurs here.

\section{Stopping and survival on the volume clock}
\label{sec:clock}

Can the model keep expanding if we drop both fraction cuts? Use $s=\ln(V/V_i)$ measured from a prescribed past cone at $a_i>0$ with $V_i>0$ and finite positive moments. Fix $a_*>a_i$, $F(a)=Ra^{-4}+Ma^{-3}$ with $R>0$ and $M\ge0$, and $b=\ln a$. We reset the clock origin at $V_i$. Here $\xi_s$ denotes the process with memory $\tau$ in physical log-volume units. Its law is that of $X_{s/\tau}$ in~\eqref{eq:std_ou}. Thus
\begin{equation}
\label{eq:D_clock}
\dd \xi_s = -\frac{1}{\tau} \xi_s\,\dd s + \sqrt{\frac{2}{\tau}}\,\dd W_s,
\qquad
\clockD(s) \coloneqq \sqrt{V(s)}\,F(a(s)) + \alpha \xi_s.
\end{equation}
with $\xi_0 \sim \mathcal{N}(0,1)$ independent of $W$. The physical expansion rate is $H=\sqrt{\clockD}/V^{1/4}$ only on the positive branch. If $\clockD(0)\le0$, we record failure at time zero without assigning a positive rate. Otherwise we stop at the first zero of $\clockD$ or the first arrival at $a_*$, whichever comes first. At a first zero the rate tends to zero from above.

Defining the past-lightcone moments $J_j(t) \coloneqq \int_{\mathrm{past}}^t a(t')^3[\eta(t)-\eta(t')]^j\,\dd t'$ ($j=0,1,2,3$), we have $V = \frac{4\pi}{3} J_3$, $\dot{J}_0 = a^3$, $\dot{J}_j = j J_{j-1}/a$, and $\dot{V} = 4\pi J_2 / a > 0$. Changing the independent variable from $t$ to $s = \ln(V/V_i)$ via $\dd t/\dd s = a V / (4\pi J_2)$ gives the auxiliary extended system (using $\clockD_+ = \max(0, \clockD)$ solely to detect first crossing)
\begin{equation}
\label{eq:raw_clock_ode}
V = V_i e^s,
\qquad
b' = \frac{a V^{3/4}}{4\pi J_2}\sqrt{\clockD_+},
\qquad
J_0' = \frac{a^4 V}{4\pi J_2},
\qquad
J_j' = \frac{j V J_{j-1}}{4\pi J_2} \quad (j=1,2).
\end{equation}
To avoid subtracting large moment terms in the volume formula, define the normalized variables $K_j \coloneqq J_j / (a^{3-j} V^{(j+1)/4})$, $v \coloneqq V^{1/4}$, $\omega_K \coloneqq 1/(4\pi K_2)$, and $\Pi \coloneqq (R + Ma)(v/a^2)^2 = \sqrt{V} F$. Direct logarithmic differentiation of $K_j$ transforms~\eqref{eq:raw_clock_ode} into the exact system
\begin{equation}
\label{eq:norm_clock_ode}
\begin{aligned}
b' &= \omega_K\sqrt{(\Pi + \alpha \xi)_+},
&\qquad
K_0' &= \omega_K - \left(\frac{1}{4} + 3 b'\right)K_0,\\
K_1' &= \omega_K K_0 - \left(\frac{1}{2} + 2 b'\right)K_1,
&\qquad
K_2' &= 2 \omega_K K_1 - \left(\frac{3}{4} + b'\right)K_2.
\end{aligned}
\end{equation}
For $\clockD>0$ the transformation is reversible. Indeed $b'>0$ and $\dd t/\dd s=aV/(4\pi J_2)>0$ give $\dd b/\dd t=\sqrt \clockD/V^{1/4}$. With the prescribed initial moments the time derivatives of $J_0,J_1,J_2$ recover their cone integrals successively. The identity $\dot V=4\pi J_2/a$ then recovers $V=(4\pi/3)J_3$ by the same initial value. Thus a successful trajectory describes the original expanding geometry.

Write $Y=(b,K_0,K_1,K_2)$ and let $\mathcal R_s(Y)$ denote the right-hand side of~\eqref{eq:norm_clock_ode} evaluated with the exact $\xi_s$. On $s_n=n \clockstep$ use
\[
 \widehat Y=Y_n+\clockstep \mathcal R_{s_n}(Y_n),\qquad
 Y_{n+1}=Y_n+\tfrac{\clockstep}{2}\big[\mathcal R_{s_n}(Y_n)+\mathcal R_{s_{n+1}}(\widehat Y)\big].
\]

For the discrete scheme, test the boundaries at corrected nodes, including the initial node. Record a simultaneous flag if both tests fire and a numerical failure if a stage leaves the positive-moment domain. If a numerical failure occurs during step $n$, use its right endpoint $(n+1)\clockstep$ as the reported time and a separate failure class. Assign time $+\infty$ and a separate class if no test ever fires. For the error analysis continue the auxiliary system with $\clockD_+$ through the first boundary. This continuation carries no assumption about the physical evolution after expansion ceases.

\begin{theorem}[Well-posedness, absence of ties and pathwise convergence]
\label{thm:clock_sde}

For every $R>0$, $M\ge 0$, $\alpha>0$, $\tau>0$, and deterministic initial moments supplied by a common positive expansion history as above:
\begin{enumerate}
  \item The auxiliary equations~\eqref{eq:D_clock} and~\eqref{eq:raw_clock_ode}, equivalently~\eqref{eq:D_clock} and~\eqref{eq:norm_clock_ode}, admit a unique adapted continuous strong solution up to the stopping time $\tau_{\mathrm{stop}} = \inf\{s \ge 0 : \clockD(s) \le 0 \text{ or } a(s) \ge a_*\}$, and $\Prob(\tau_{\mathrm{stop}} < \infty) = 1$.
  \item On $\{\clockD(0) > 0\}$, the probability of first hitting $\clockD = 0$ and $a = a_*$ simultaneously is zero.
  \item For the explicit-trapezoidal discretization (linearly interpolated) $Y^\clockstep$ of~\eqref{eq:norm_clock_ode} driven by the exact OU sample path on a uniform $s$-grid of step $\clockstep$, on each compact time interval $[0,S]$ inside the lifetime of the auxiliary solution and for every $\gamma \in (0, 1/2)$, the unstopped numerical continuation using $\clockD_+$ is defined on $[0,S]$ for all sufficiently small $\clockstep$, and its uniform state error obeys $\sup_{s \le S} |Y^\clockstep(s) - Y(s)| = O_\omega(\clockstep^\gamma)$ almost surely. Moreover, the detected time and class of the first stop on the untruncated grid converge almost surely to their continuous counterparts, and the success indicator converges in $L^1$.
\end{enumerate}
\end{theorem}

\noindent\textit{Proof strategy.} The square root in the expansion equation loses Lipschitz continuity at $\clockD=0$. Its monotonicity in $b$ still gives uniqueness. A localized change of measure~\cite{Lawler} makes $\clockD$ a scaled Brownian motion with a random starting value. Perturbing this input shortly before its first zero changes the accumulated expansion while preserving the zero. This rules out ties. Integrability of $|\clockD|^{-1/2}$ then controls the state error. The stopping time converges without a claimed rate. See Appendix~\ref{app:clock_proof}.

\begin{theorem}[Arcsin survival lower bound and amplitude limits]
\label{thm:clock_limits}
Let $P(\alpha,\tau)$ denote the probability that the continuous volume-clock solution starts with $\clockD(0)>0$ and reaches $a_*$ before $\clockD = 0$ (with no finite horizon). Let $V_0(a_*)$ be the past four-volume at $a_*$ evolved from the same initial cone under $H_F = \sqrt{F}$, set $S_0 \coloneqq \ln[V_0(a_*)/V_i]$, and let $\Pi_i \coloneqq \sqrt{V_i}\,F(a_i)$. Then
\begin{equation}
\label{eq:arcsin_bound}
0 < \frac{\arcsin(e^{-S_0/\tau})}{\pi} \le P(\alpha,\tau) \le \Phi\!\left(\frac{\Pi_i}{\alpha}\right) < 1,
\end{equation}
where $\Phi$ is the standard normal cumulative distribution function. Furthermore, for every fixed $\tau > 0$, $\alpha \mapsto P(\alpha,\tau)$ is continuous on $(0,\infty)$ with exact limits
\begin{equation}
\label{eq:alpha_limits}
\lim_{\alpha \downarrow 0} P(\alpha,\tau) = 1,
\qquad
\lim_{\alpha \to \infty} P(\alpha,\tau) = \frac{1}{2}.
\end{equation}
\end{theorem}

\begin{proof}
The upper bound $P(\alpha,\tau) \le \Prob(\clockD(0) > 0) = \Prob(\xi_0 > -\Pi_i/\alpha) = \Phi(\Pi_i/\alpha)$ is immediate. For the lower bound, whenever $\xi_s \ge 0$ throughout $[0, S_0]$, we have $\clockD(s) \ge \sqrt{V(s)}F(a(s)) > 0$ (avoiding $\clockD=0$) and $H \ge H_F$ prior to reaching $a_*$. Comparing at identical scale factor, $\dd t/\dd a = (aH)^{-1}$ and $\dd\eta/\dd a = (a^2 H)^{-1}$ are both at most their reference values; since the pre-initial cone is shared and subsequent conformal-time increments do not exceed the reference increments, $V(a) \le V_0(a)$. If the trajectory had not reached $a_*$ by clock time $S_0$, we would have $V_i e^{S_0} = V(a(S_0)) \le V_0(a(S_0)) < V_0(a_*)$, contradicting the definition of $S_0$. Thus $\{\xi_s \ge 0 \;\forall s\in[0,S_0]\}$ implies reaching $a_*$ by time $S_0$.

By the OU SDE~\eqref{eq:D_clock}, the continuous Gaussian martingale $e^{s/\tau} \xi_s = \xi_0 + \sqrt{2/\tau}\int_0^s e^{u/\tau}\,\dd W_u$ has deterministic quadratic variation $\frac{2}{\tau}\int_0^s e^{2u/\tau}\,\dd u = e^{2s/\tau} - 1$ and Gaussian increments mutually independent and independent of $\xi_0$. Thus it has the law of $B_{e^{2s/\tau}}$ for a standard Brownian motion $B$ (with $\xi_0 = B_1$). Setting $T = e^{2S_0/\tau}$, conditioning on $B_1 = x > 0$, and applying the reflection principle gives $\Prob(\min_{1\le u\le T} B_u > 0 \mid B_1 = x) = 2\Phi(x/\sqrt{T-1}) - 1 = \Prob(|Y| < x/\sqrt{T-1})$ for $Y \sim \mathcal{N}(0,1)$ independent of $\xi_0$. The strict positivity event suffices for the lower bound, since it is contained in the nonnegative event just considered. Integrating over $x > 0$ gives the probability that $(\xi_0, Y)$ lies in the polar wedge $\{\xi_0 > 0,\; |Y| < \xi_0/\sqrt{T-1}\}$, whose half-angle is $\arctan(1/\sqrt{T-1}) = \arcsin(T^{-1/2}) = \arcsin(e^{-S_0/\tau})$; by rotational invariance of $(\xi_0, Y)$, dividing the total wedge angle $2\arcsin(e^{-S_0/\tau})$ by $2\pi$ yields~\eqref{eq:arcsin_bound}.

Fix $\alpha_0>0$ and use the same path $\xi$ for every amplitude. Initial equality has probability zero. If $\clockD(0)<0$ at $\alpha_0$, the initial sign persists locally. Otherwise, almost surely the first stop $T$ is finite and there is no tie. On a compact interval extending slightly beyond $T$, the inputs $\alpha\xi$ converge uniformly to $\alpha_0\xi$ as $\alpha\to\alpha_0$. The continuous-dependence estimate in Appendix~\ref{app:clock_proof} gives uniform convergence of the auxiliary states, hence of $\clockD$ as well.

On target-first paths choose $t>T$ close enough that $b(t)>\ln a_*$ and $\min_{[0,t]}\clockD>0$. This is possible because $b'(T)>0$. On zero-first paths the immediate negative excursions proved in Appendix~\ref{app:clock_proof} allow a choice of $t>T$ with $\clockD(t)<0$ and $\max_{[0,t]}b<\ln a_*$. In either case both strict inequalities persist for nearby amplitudes, fixing the outcome. The exceptional set may depend on $\alpha_0$, which is sufficient for dominated convergence at that point. At $\alpha_0=0$ the reference path has a transverse arrival at $S_0$ with $\Pi$ bounded away from zero through arrival. The target-first argument applies directly, giving the limit one.

For large $\alpha$, paths starting at $\xi_0<0$ eventually fail immediately. If $\xi_0>0$, continuity supplies $\delta>0$ independent of $\alpha$ with $\xi_s\ge \xi_0/2$ on $[0,\delta]$. Until the earlier of arrival and $\delta$, $\clockD\ge\alpha \xi_0/2>0$. On this interval $a\le a_*$, $V\le V_i e^\delta$ and $J_2\ge J_2(0)>0$. Successive integration in~\eqref{eq:raw_clock_ode} bounds $J_0,J_1,J_2$ above independently of $\alpha$, say $J_2\le M_2$. Consequently
\[
 b'\ge \frac{a_i V_i^{3/4}}{4\pi M_2}\sqrt{\alpha \xi_0/2}.
\]
For sufficiently large $\alpha$ this lower bound times $\delta$ exceeds $\ln(a_*/a_i)$, forcing arrival by $\delta$. The success indicator thus converges almost surely to $\mathbf1_{\{\xi_0>0\}}$. Its expectation tends to $1/2$.
\end{proof}

The large-amplitude limit reflects the sign of the initial draw. With positive initial noise a sufficiently large amplitude carries the solution to the target before the noise can reverse sign. Such a rapid expansion can violate the early bound almost immediately. Survival therefore measures a different property from the event $\joint$.

\section{Acoustic distances and numerical diagnostics}
\label{sec:diagnostics}

To connect background expansion bounds to early-universe acoustic scales without assuming a specific perturbation completion, we record an exact comparison bracket for the comoving sound horizon.

\begin{theorem}[Sound horizon at a common endpoint]
\label{thm:rs_bracket}
Let $H(a) > 0$ be a measurable flat FLRW expansion history on $(0, a_*]$ satisfying $(1 - f_-) F(a) \le H^2(a) \le (1 + f_+) F(a)$ with $0 \le f_- < 1$ and $f_+ \ge 0$. At a common endpoint $a_*$ and with the same baryon--photon sound speed $c_s(a) = [3(1+R_b(a))]^{-1/2} > 0$ in both histories, where $R_b$ is measurable and nonnegative, the comoving sound horizon $r_s(a_*) = \int_0^{a_*} c_s(a)/(a^2 H(a))\,\dd a$ satisfies
\begin{equation}
\label{eq:rs_bracket}
\frac{1}{\sqrt{1 + f_+}}\,r_{s,F}(a_*) \le r_s(a_*) \le \frac{1}{\sqrt{1 - f_-}}\,r_{s,F}(a_*).
\end{equation}
\end{theorem}

\begin{proof}
The integrals are finite. For $a\le a_*$ the slope bound $q_F\ge3$ gives $F(a)\ge F(a_*)(a_*/a)^3$, so $c_s/(a^2H_F)=O(a^{-1/2})$ at zero since $c_s\le1/\sqrt3$. The lower bound on $H^2/F$ gives the same integrable majorant up to a constant. Taking reciprocal square roots of $(1-f_-)F(a) \le H^2(a) \le (1+f_+)F(a)$ yields $(1+f_+)^{-1/2} H_F(a)^{-1} \le H(a)^{-1} \le (1-f_-)^{-1/2} H_F(a)^{-1}$ pointwise on $(0, a_*]$. Multiplying by $c_s(a)/a^2 > 0$ (which is independent of $H$) and integrating over $(0, a_*]$ gives~\eqref{eq:rs_bracket}.
\end{proof}

The tolerance in~\eqref{eq:event_J} is relative to $H^2$, whereas $f_\pm$ measure deviations relative to $F$. If $|\Om|\le f<1$ throughout $(0,a_*]$, then
\[
 \frac{1}{1+f}\le\frac{H^2}{F}=\frac{1}{1-\Om}\le\frac{1}{1-f}.
\]
Thus $f_-=f/(1+f)$ and $f_+=f/(1-f)$ give
$\sqrt{1-f}\,r_{s,F}\le r_s\le\sqrt{1+f}\,r_{s,F}$. The larger relative deviation is $1-\sqrt{1-f}$ because $\sqrt{1-f}+\sqrt{1+f}\le2$. For $f=0.045$ it is below $2.3\%$ since $0.977^2<0.955$. This comparison holds at any common endpoint up to $a_2$. A shift of the drag or recombination epoch would require a separate calculation.

\paragraph{Distance scores on a finite grid.}
The distance calculation in Ref.~\cite{YanSoftware} uses three sets of compressed observables. For the cosmic microwave background (CMB) we take the first three entries of the flat-universe vector in Zhai and Wang~\cite[Eq.~(31)]{Zhai2019} and the corresponding covariance submatrix. We omit the spectral index by marginalization in the Gaussian approximation, taking the submatrix before inversion. For baryon acoustic oscillations (BAO) we use the DESI measurements~\cite[Table~1]{DESI2024}, retaining correlations within the five distance pairs and treating the seven redshift blocks as independent. For Type Ia supernovae (SN) we use the six correlated inverse expansion rates from Riess et al.~\cite[Table~6]{Riess2018}.

Write $E(z)=H(z)/H_0$. Restoring the speed of light $c_{\rm light}$, define
\[
 D_H(z)=\frac{c_{\rm light}}{H(z)},\qquad
 D_M(z)=\int_0^z D_H(y)\,\dd y,\qquad
 D_V(z)=[zD_M(z)^2D_H(z)]^{1/3}.
\]
For the recombination and drag redshifts $z_*$ and $z_d$, write $r_*=r_s((1+z_*)^{-1})$ and $r_d=r_s((1+z_d)^{-1})$, with the same conversion to physical distance units. The CMB vector is $(\sqrt{\Omega_m}H_0 D_M(z_*)/c_{\rm light},\pi D_M(z_*)/r_*,\omega_b)$. The BAO observables are $(D_M/r_d,D_H/r_d)$ or $D_V/r_d$, and the SN observable is $1/E$. We define $h=H_0/(100\,{\rm km\,s^{-1}\,Mpc^{-1}})$ and $\omega_j=\Omega_jh^2$. The fiducial densities and redshifts below follow the base-$\Lambda$CDM TT,TE,EE+lowE+lensing column of Planck 2018~\cite[Table~2]{Planck2018}, with $h$ rounded to $0.674$. They set the calibration of the screen. We shift the fits of Hu and Sugiyama~\cite{Hu1996} and Eisenstein and Hu~\cite{Eisenstein1998} by constants chosen to give $z_*=1089.92$ and $z_d=1059.94$ at $(\omega_b,\omega_m)=(0.02237,0.143)$.

For each data block $i$, let $\Delta_i$ be the predicted vector minus its observed mean and $\Sigma_i$ its covariance. The score is $\sum_i\Delta_i^\top\Sigma_i^{-1}\Delta_i$, assuming independence across data sets. We use the expansion rate of each completed history at $a=1$ for its own $H_0$ in $E(z)$. We fit flat $\Lambda$CDM separately to each data combination by the Nelder--Mead method in $(h,\omega_m,\omega_b)$. The 400-node reference scores are $17.5218$ for CMB+BAO and $23.1868$ after adding SN. A diagnostic pass requires a score at most $9.21$ above the corresponding unrounded fit value. We assign no confidence level to this threshold. The additional one-sided probabilities in the data files impose a late lower barrier and do not enter the distance score or the bounds on $\joint$ (Appendix~\ref{app:certs}).

We use $R_b(a)=3\omega_b a/(4\omega_\gamma)$ with $\omega_\gamma=2.469\times10^{-5}$ throughout, excluding neutrinos from the photon density. The expansion includes radiation with $\omega_r=\omega_\gamma(1+0.22710731766\,N_{\rm eff})$, $N_{\rm eff}=3.044$. For the distance screen we start at $z=10^4$ with a matter--radiation prehistory for the cone moments and sound horizon. A 16-point Gauss--Legendre rule initializes the moments and the acoustic integral. For the subsequent distance integrals we integrate the linear interpolant of each integrand in $\ln a$, including the fractional end cell. Pointwise expansion rates use linear interpolation of $H$ itself.

Each scheme uses 400 points in $\ln a$ and 20,000 draws for each of the twelve combinations of $\alpha\in\{0.04,0.06,0.08,0.10\}$ and $\tau\in\{1,2,4\}$. The $\tau=2$ case uses Brownian increments in volume. We vary $\omega_m$ uniformly over $[0.138,0.148]$ and use a normal draw for $\omega_b$ with mean $0.02237$ and standard deviation $0.00015$, clipped to $[0.0215,0.0232]$.

Only trajectories with positive finite rates at all nodes enter the score. A failed step leaves the subsequent history undefined. Both schemes in Table~\ref{tab:screen} determine the next volume increment \emph{before} drawing the new innovation. The scaled endpoint extrapolates the current expansion rate using the reference background. The mean endpoint uses a preliminary clock increment to estimate the conditional mean of the fluctuating term under the original noise law, then recomputes the volume with this estimate. If the mean would give nonpositive $H^2$, we retain the first predictor. The pilot rate enters the moment quadrature even when the new random draw gives a different expansion rate. We carry the resulting moments forward without a further correction using that draw. Appendix~\ref{app:feedback} explains why reusing the same random draw to set the clock and update the noise can introduce an artificial negative drift.

To gauge the numerical scale of the scores, hold the smooth reference model fixed at $(h,\omega_m,\omega_b)=(0.674,0.143,0.02237)$. Refining from 400 to 1,600 nodes shifts its joint score from $28.2245$ to $28.3642$ and its drag horizon from $146.9841$ to $146.9832$ Mpc. This check gives no error bound for a rough stochastic trajectory. The digits in Table~\ref{tab:screen} identify the particular runs.

\begin{table}[htb]
\caption{Distance screening on the same random seeds. The two minima are taken separately over completed untilted draws with no bare term and can occur on different paths. Tilted counts are completions. The last column counts joint passes in a separate control. A failed grid step does not establish a physical recollapse.}
\label{tab:screen}
\centering\small
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Scheme & Completed / 240,000 & Best CMB+BAO & Best joint & Tilted / 60,000 & Control / 2,000\\
\midrule
Scaled endpoint & $163{,}996$ & $49.824$ & $131.438$ & $56{,}222$ & $75$ passed\\
Mean endpoint & $157{,}233$ & $144.510$ & $228.133$ & $55{,}752$ & $75$ passed\\
\bottomrule
\end{tabular}
}
\end{table}

No completed untilted draw passes either cut. To favor positive late excursions we also shift the mean of the standard normal innovations on steps whose right endpoint has $z\le10$, using $\tau=4$ and $(\alpha,\text{shift})=(0.04,0.12),(0.06,0.10),(0.08,0.08)$. Neither cut is met by any completed draw under these proposals. These counts are unweighted. The shifts change the sampling distribution. Appendix~\ref{app:feedback} gives the discrete likelihood ratio. In contrast, a separate control with a bare contribution $0.685\,H_{\rm ref}^2$ for $H_{\rm ref}=67.4\,{\rm km\,s^{-1}\,Mpc^{-1}}$, $\alpha=0.002$ and $\tau=4$ produces passes. This changes both the constant contribution and the noise amplitude, so it does not isolate the effect of the constant. Both minima depend on the finite set of draws and the grid. Neither is a likelihood optimum for the continuous model.

A matched-density resolution check illustrates why completion counts require care. With $(\tau,\alpha)=(4,0.10)$, $\omega_m=0.143$, $\omega_b=0.02237$ and 4,096 draws per resolution, the scaled and mean endpoints give 2,017 and 1,804 completions on 400 nodes, falling to 1,381 and 1,300 on 3,200 nodes. The two rules share Gaussian draws within a resolution. Different resolutions use separate streams. Of the 3,200-node draws, 1,280 complete under both rules. Thus $1{,}381-1{,}280=101$ complete only under the scaled rule and $1{,}300-1{,}280=20$ only under the mean rule. Even among the common completions, the median absolute difference in joint scores is about $2{,}958$. This discrepancy compares two numerical predictions for the same draws. It does not measure the error of either rule relative to the continuum. The finite-grid minima in Table~\ref{tab:screen} therefore cannot establish a resolution-independent exclusion.

\paragraph{Nested grids in logarithmic volume.}
Write $\clockstep$ for the step in log volume. For each $\tau$ the volume-clock simulation~\cite{YanSoftware} couples ten grids by sampling the same OU path at nested nodes. We subsample a $2^{-8}$ grid for the coarser levels. At each subsequent refinement a coarse standard normal $Z$ and an independent $E$ give two independent innovations $(\rho Z+E,Z-\rho E)/\sqrt{1+\rho^2}$, where $\rho=e^{-\clockstep/\tau}$ at the finer step. Their OU update reproduces the coarse innovation exactly in real arithmetic. The two amplitudes share each path. We also reuse the underlying Gaussian draws across memory times, so the four rows are statistically dependent. This numerical coupling at fixed physical clock nodes differs from the path rescaling in Theorem~\ref{thm:simultaneous}. We take $z_i=10^4$, $a_*=1$, $\omega_m=0.143$ and a finite clock horizon of 96. Here the prehistory is the matter--radiation reference solution. The volume-clock integrator uses 64-point Gauss--Legendre quadrature for its initial centered moments. The convergence argument takes exact initial moments. It does not remove a fixed quadrature error. Appendix~\ref{app:clock_proof} shows that truncating the continuous clock at 96 changes the arrival probability by less than $10^{-250}$ for these parameters. The finite step size remains a separate source of error. Reference quadrature, checked by a finite sum in Appendix~\ref{app:certs}, gives $S_0\simeq58.65892$ and $\Pi_i\simeq0.1319473$. The lower bounds in~\eqref{eq:arcsin_bound} are approximately $1.066\times10^{-26}$ for $\tau=1$ and $1.362\times10^{-7}$ for $\tau=4$.

Table~\ref{tab:clock_grid} counts node outcomes. To gauge missed crossings we also weight each successful path by the product of $1-\exp[-\tau \clockD_n \clockD_{n+1}/(\alpha^2 \clockstep)]$ over its steps, assigning zero to all other paths. For a driftless Brownian motion of variance rate $\sigma^2=2\alpha^2/\tau$, write $g_\clockstep$ for the centered normal density of variance $\sigma^2 \clockstep$. Given positive endpoints $x,y$, reflection at the first zero gives crossing density $g_\clockstep(y+x)$. Dividing by the unrestricted density $g_\clockstep(y-x)$ gives the conditional crossing probability $\exp[-2xy/(\sigma^2 \clockstep)]$. Conditional on the grid values the Brownian bridges on disjoint steps are independent, which gives the stated product for this surrogate. This diagnostic ignores the coupled drift and uses the whole final step. The node indicator and bridge weight converge almost surely and in $L^1$ to the same fixed-horizon indicator as the mesh shrinks (Appendix~\ref{app:clock_proof}). At a finite step the bridge product need not be an unbiased crossing correction. Its standard error measures sampling variation only. The two estimates at the reference step in Table~\ref{tab:clock_grid} differ most at $(\tau,\alpha)=(1,0.06)$. Figure~\ref{fig:bounds_clock} shows the dependence of the node counts on resolution.

For the rows of Table~\ref{tab:clock_grid} in order, refining the same paths from $\clockstep=2^{-10}$ to $2^{-11}$ gives arrival counts of 3,914, 829, 2,090 and 0. At $2^{-12}$ the counts are 3,911, 819, 2,070 and 0. At the shared $2^{-10}$ grid we checked the two computations path by path. The recorded class, stop or cutoff time, and the three sampled floor tests agreed in all four rows. In the third row, 36 and 20 paths respectively lose arrival status on the two refinements. None gains it. The net change is $56/4096$, or about 1.37 percentage points. Finer sampling can detect short visits to $\clockD<0$ between coarse nodes. The computed state also changes with the step, so monotonicity of arrival counts is not guaranteed. The convergence theorem supplies no finite-grid confidence interval for the continuous survival probability.

The last column of Table~\ref{tab:clock_grid} asks how often expansion stays clear of the zero boundary. Since $\clockD/\Pi=H^2/F$, its cut requires $H>0.1H_F$ at every node through arrival. It permits arbitrarily rapid expansion. In the third row the count falls from 2,003 to 1,969 and then 1,944 on the two refinements. The net decrease of 59 concerns a stricter event than the net decrease of 56 above. The individual paths need not coincide. Appendix~\ref{app:clock_proof} proves convergence for the strict cut separately.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/bounds_and_survival.pdf}
\caption{(a) Upper bounds on the joint event for fixed memory time (Table~\ref{tab:fixed_tau}) and uniform bounds from Theorem~\ref{thm:fixed_uniform}. The fixed-time certificates apply only at the markers. Connecting segments guide the eye. (b) Fractions reaching $a=1$ on ten nested grids from $2^{-3}$ to $2^{-12}$ and the population bounds from initial positivity $\Phi(\Pi_i/\alpha)$. The bounds apply to probabilities. Sample fractions can fluctuate above them. Panel (b) imposes neither fraction cut from panel (a).}
\label{fig:bounds_clock}
\end{figure}

\begin{table}[htb]
\caption{Reference grid ($\clockstep=2^{-10}$), 4,096 draws per row. The last column requires $\clockD/\Pi>0.01$ at every sampled node through arrival. A zero sample standard error with no arrivals describes the sample only. No row had a double flag, a numerical failure or a path left at the horizon.}
\label{tab:clock_grid}
\centering\small
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$(\tau, \alpha)$ & Initial failure & Later $\clockD_n\le0$ & Reached $a=1$ & Bridge mean $\pm$ SE & Reached with $\clockD/\Pi > 0.01$\\
\midrule
$(4,\, 0.06)$ & $64$ & $117$ & $3{,}915$ ($0.95581$) & $0.95328 \pm 0.00327$ & $3{,}897$\\
$(4,\, 0.10)$ & $415$ & $2{,}838$ & $843$ ($0.20581$) & $0.19164 \pm 0.00608$ & $772$\\
$(1,\, 0.06)$ & $64$ & $1{,}906$ & $2{,}126$ ($0.51904$) & $0.48897 \pm 0.00770$ & $2{,}003$\\
$(1,\, 0.10)$ & $415$ & $3{,}681$ & $0$ ($0.00000$) & $0\pm 0$ & $0$\\
\bottomrule
\end{tabular}
}
\end{table}

\FloatBarrier
\section{Discussion and conclusions}
Nonnegative frozen forcing admits a history extending to arbitrarily small scale factors precisely for $c<B_r$. An early fraction bounded away from one selects a unique such branch. The radiation limit $c/B_r$ then follows from the dynamics and bounds the fraction at all later times (Theorem~\ref{thm:frozen_pos}). For a radiation limit at most $4.5\%$, the deceleration parameter remains at least $0.4325$. For every negative coefficient the expanding solution approaches the fraction $c/B_r$ at the radiation end without an imposed limiting fraction (Theorem~\ref{thm:negative_origin}). It stays below the reference rate throughout. With stochastic forcing the obstruction changes. The factor $V^{-1/2}$ varies enormously, yet the reference product $F\sqrt{V_F}$ stays between its radiation and matter values in~\eqref{eq:Br_Bm}. As long as the early fraction is small, the coupled geometry remains close enough to that reference to force the noise into a restricted band. Even a single late excursion then requires a large change in the noise relative to the early band. For the baseline, the necessary noise level after the clock split is at least $9.955$ times the early band radius (Appendix~\ref{app:adaptive_proof}). The large fluctuation can have either sign because a deep negative exit is also counted in the upper bound. This ratio explains why rescaling the noise alone cannot remove the tension.

The late criterion concerns the contribution to $H^2$. It specifies neither its duration nor its value today. In particular, a threshold crossing does not establish accelerated expansion. The classical deceleration parameter used for the frozen branch is almost surely undefined in the interior of a positive OU-driven branch, as shown in Section~\ref{sec:fixed}. Conversely, the positive survival bound and the amplitude limits~\eqref{eq:alpha_limits} show why zero recorded arrivals in one row of Table~\ref{tab:clock_grid} cannot imply zero probability of expansion to the target.

The probability in Theorem~\ref{thm:simultaneous} counts early confinement and late growth together. For a fixed candidate let $E$ require a positive branch through $a_2$ satisfying the early cap. If $\Prob(E)>0$, then $\Prob(\joint\mid E)=\Prob(\joint)/\Prob(E)$ since $\joint\subset E$. An upper bound on $\Prob(\joint)$ alone gives no comparably small conditional bound when $\Prob(E)$ is small. This distinction matters if one first discards histories that fail the early test and then examines only the survivors.

The benchmark imposes a continuous early cap and the same fractional bound on the prescribed earlier history. The sound-horizon comparison in Theorem~\ref{thm:rs_bracket} holds at a common endpoint. Observations constrain combinations of distances and expansion rates over selected redshifts. The resolution dependence in Section~\ref{sec:diagnostics} also limits what we can infer from the absence of passes. The distance screen begins much later than the benchmark, and the calibration of its compressed observables for rapidly fluctuating histories remains untested. The probability bounds therefore quantify a restriction on this stationary stochastic model. To test this restriction against the CMB one would need a perturbation model, its radiation transfer functions and a calibrated likelihood. A bare cosmological constant, evolving noise amplitude or a different noise law would also change the question.

\section*{Data and code availability}
The compressed observations come from Refs.~\cite{Zhai2019,DESI2024,Riess2018}. The input arrays, reference data, simulation code and arithmetic certificates are archived in version 1.4.0 of \emph{Causal-set dynamics}~\cite{YanSoftware} at \url{https://doi.org/10.5281/zenodo.25896777}. The study directory bears the title of this article. Appendix~\ref{app:certs} gives the reproduction commands. The exploratory background calculations use a separate score and do not enter the probability bounds or Tables~\ref{tab:screen} and~\ref{tab:clock_grid}.

\section*{Use of artificial intelligence}
The author used OpenAI's Codex to assist with mathematical derivations and proof checking, code development, numerical checks and manuscript editing. The author personally reviewed the full manuscript, the mathematical derivations and the results of the reproducibility checks, and takes full responsibility for the content.

\appendix

\section{Survival of the killed Ornstein--Uhlenbeck process}
\label{app:spectral}

We prove Lemma~\ref{lem:ou_survival}. The relevant rate is the lowest Dirichlet eigenvalue $\mu_1(c)$ of $-\generator$. The spacing $\mu_2(c)-\mu_1(c)$ plays no role. Fix $c > B$ and let $\rho(x) = (2\pi)^{-1/2} e^{-x^2/2}$ be the stationary Gaussian density on $\R$. Define the unitary map $U: L^2((-c,c), \rho) \to L^2(-c,c)$ by $(U\varphi)(x) = \sqrt{\rho(x)}\,\varphi(x)$. Direct differentiation of $\varphi = \rho^{-1/2} u = (2\pi)^{1/4} e^{x^2/4} u$ yields
\[
\varphi' = \rho^{-1/2}\!\left(u' + \frac{x}{2} u\right),
\qquad
\varphi'' = \rho^{-1/2}\!\left(u'' + x u' + \left(\frac{x^2}{4} + \frac{1}{2}\right) u\right),
\]
so $(-\generator \varphi) = -\varphi'' + x \varphi' = \rho^{-1/2}[-u'' + (x^2/4 - 1/2)u]$. Thus $U(-\generator)U^{-1} = \mathcal{H} \coloneqq -\partial_x^2 + (x^2/4 - 1/2)$ on the domain $\mathcal{D}(\mathcal{H}) = H^2(-c,c)\cap H_0^1(-c,c)$. Because $x^2/4 - 1/2$ is a bounded real multiplication operator on $(-c,c)$, $\mathcal{H}$ is self-adjoint as a bounded symmetric perturbation of the Dirichlet Laplacian $-\Delta_D$. By the resolvent identity and the fact that the eigenvalues of $-\Delta_D$ in the Dirichlet sine basis diverge as $n^2\pi^2/(4c^2)$, $\mathcal{H}$ has compact resolvent and purely discrete spectrum $\mu_1(c) \le \mu_2(c) \le \cdots \to \infty$.

Introducing $A = \partial_x + x/2$ and its formal adjoint $A^\dagger = -\partial_x + x/2$, direct expansion gives $\mathcal{H} = A^\dagger A$. Integrating by parts on $u \in H^2(-c,c)\cap H_0^1(-c,c)$ (with zero boundary terms) gives
\[
\langle u, \mathcal{H} u \rangle_{L^2(-c,c)} = \int_{-c}^{c} \left|u'(x) + \frac{x}{2} u(x)\right|^2 \dd x = \int_{-c}^{c} |\varphi'(x)|^2 \rho(x)\,\dd x \ge 0.
\]
The form extends by density to $H_0^1(-c,c)$. Its infimum over unit vectors is attained, as can also be seen directly. Write $W(x)=x^2/4-1/2$. For any real unit vector in the form domain,
\[
 \int_{-c}^c |u'|^2\,\dd x
 \le \int_{-c}^c (|u'|^2+W|u|^2)\,\dd x+\tfrac12.
\]
It suffices to minimize over real functions since the norm squared and the energy both split into real and imaginary parts. The displayed estimate bounds a minimizing sequence in $H_0^1$. A subsequence converges weakly there and strongly in $L^2$ by compactness. The limit has norm one. The derivative term is weakly lower semicontinuous and the potential term converges because $W$ is bounded. Hence the limit minimizes the form. Zero energy would imply $u'+xu/2=0$ almost everywhere, giving $u(x)=C e^{-x^2/4}$ and then $C=0$ by the boundary trace. Thus $\mu_1(c)>0$.

Taking the absolute value preserves both terms of the real energy. The nonnegative minimizer $u_1$ satisfies $-u_1''=(\mu_1(c)-W)u_1$ weakly by first variation. The right side belongs to $L^2$, so $u_1\in H^2$ and the equation then gives smoothness up to both endpoints. At an interior zero its derivative would vanish, forcing $u_1\equiv0$ by uniqueness of the initial-value problem. Hence $u_1>0$ inside. The eigenspace is one-dimensional since $u_1(-c)=0$ leaves only its initial derivative free.

As a normalization check, on $(-1,1)$ the function $1-x^2$ vanishes at both ends and satisfies $\generator(1-x^2)=-2(1-x^2)$. It is positive inside and thus cannot be orthogonal in $L^2(\rho)$ to the positive ground state. Consequently $\mu_1(1)=2$.

By the spectral theorem for the compact resolvent, we can take the $u_n$ to form a complete orthonormal basis of $L^2(-c,c)$. For each smooth eigenfunction $\phi_n = u_n/\sqrt{\rho}$, let $\tau_c^{\mathrm{exit}} = \inf\{t \ge 0 : |X_t| \ge c\}$. Applying It\^o's formula to $e^{\mu_n(c) t}\phi_n(X_t)$ on $[0, T \wedge \tau_c^{\mathrm{exit}}]$ (where the drift vanishes by $\generator\phi_n = -\mu_n(c)\phi_n$ and the stochastic integrand is bounded) and using $\phi_n(\pm c) = 0$ gives $(P_T^c \phi_n)(x) \coloneqq \E_x[\phi_n(X_T)\mathbf{1}_{\{\tau_c^{\mathrm{exit}} > T\}}] = e^{-\mu_n(c) T}\phi_n(x)$. Extending $g$ by zero outside the interval, Jensen's inequality gives $|P_T^c g(x)|^2\le\E_x[|g(X_T)|^2]$ for $|x|<c$. Integrating against $\rho$ and using stationarity gives $\|P_T^c g\|_{L^2(\rho)} \le \|g\|_{L^2(\rho)}$, so $P_T^c$ extends uniquely by spectral expansion to all of $L^2((-c,c), \rho)$. Applying this to $g = \mathbf{1}_{(-c,c)}$, whose squared norm is $\Prob(|X_0| < c) = \int_{-c}^{c} \rho(x)\,\dd x \le \min(1, \sqrt{2/\pi}\,c) = m(c)$, gives
\[
\Prob\!\left(\max_{0 \le t \le T} |X_t| < c\right) = \langle \mathbf{1}_{(-c,c)},\, P_T^c \mathbf{1}_{(-c,c)}\rangle_{L^2(\rho)} = \sum_{n=1}^{\infty} e^{-\mu_n(c) T}\bigl|\langle \mathbf{1}_{(-c,c)},\,\phi_n\rangle_{L^2(\rho)}\bigr|^2 \le m(c)\,e^{-\mu_1(c) T}.
\]
To lower-bound $\mu_1(c)$, first note that $\int_{-c}^{c} (u')^2 \dd x \ge \frac{\pi^2}{4c^2}\int_{-c}^{c} u^2 \dd x$ (the Dirichlet Poincar\'e inequality in the sine basis), whence $\langle u_1, \mathcal{H} u_1\rangle \ge (\pi^2/(4c^2) - 1/2)\|u_1\|_{L^2}^2$, giving $\mu_1(c) \ge \pi^2/(4c^2) - 1/2$. Second, direct differentiation of $\psi$ in~\eqref{eq:psi_lambda_def} shows $\psi'(0)=0$, $\psi''(x) = 1 + x\psi'(x)$, and $\generator\psi = 1$ on $\R$. In particular $\psi(c)-\psi(x)$ is the expected time to exit $(-c,c)$ from $x$. Indeed, stopping at exit or time $t$ gives $\E_x[t\wedge\tau_c^{\mathrm{exit}}]\le\psi(c)-\psi(x)$, so exit is almost surely finite. Bounded convergence for the stopped value of $\psi$ and monotone convergence for the time give equality in the limit. For this comparison only, rescale the positive eigenfunction $\phi_1$ so that $\max_{[-c,c]} \phi_1 = 1$, and set $v(x) = \mu_1(c)[\psi(c) - \psi(x)] - \phi_1(x)$. Then $v(\pm c) = 0$ and
\[
(\rho v')' = \rho \generator v = -\rho\,\mu_1(c)(1 - \phi_1) \le 0.
\]
Hence $\rho v'$ is non-increasing on $[-c,c]$. If $v$ attained a strictly negative minimum at some interior point $x_1 \in (-c,c)$, then $v$ would decrease on a subinterval to the left of $x_1$ and increase on a subinterval to the right of $x_1$, requiring $\rho v'$ to change from negative to positive, a contradiction. Therefore $v \ge 0$ on $[-c,c]$. Evaluating at a point $x_* \in (-c,c)$ where $\phi_1(x_*) = 1$ and using $\psi(x_*) \ge 0$ yields $\mu_1(c)\psi(c) \ge \mu_1(c)[\psi(c)-\psi(x_*)] \ge 1$, so $\mu_1(c) \ge \lambda(c)$. Finally, take $c_n=B+1/n$. On continuous paths the events $\{\max_{[0,T]}|X|<c_n\}$ decrease to $\{\max_{[0,T]}|X|\le B\}$. Probability is continuous from above, and $m(c_n)e^{-\lambda(c_n)T}\to m(B)e^{-\lambda(B)T}$. This gives~\eqref{eq:ou_survival} including contact with the boundary, without a regularity assumption on the distribution of the maximum.\qed

\section{Probability bounds for path-dependent choices}
\label{app:adaptive_proof}

\subsection{Proof of Theorem~\ref{thm:adaptive_alpha}}

Take $g=100$ or $g=2$ as in the baseline or relaxed case of Theorem~\ref{thm:fixed_uniform}, respectively. With $T'=(q_2/3)T_0$, $D'=(q_2/3)D_0$, $L = L'$, and $s_*$ from Lemma~\ref{lem:clock_split} (all independent of $\alpha$), define
\[
A \coloneqq \max_{s_* - T' \le s \le s_*} |\xi_s|,
\qquad
Y_t \coloneqq \xi_{s_* + \tau t} - e^{-t}\xi_{s_*},
\qquad
S \coloneqq \max_{0 \le t \le D'/\tau} |Y_t|.
\]
By path continuity, $A$ and $S$ equal suprema over countable dense subsets of rational times and are therefore measurable and finite. Since $\Cov(\xi_u, \xi_v) = e^{-|u-v|/\tau}$, for every $s \le s_*$ and $t \ge 0$,
\[
\E[Y_t \xi_s] = e^{-t - (s_* - s)/\tau} - e^{-t}\,e^{-(s_* - s)/\tau} = 0.
\]
Every finite collection of coordinates from $\{Y_t : t \ge 0\}$ and $\{\xi_s : s \le s_*\}$ is jointly Gaussian with identically zero cross-covariance, so its characteristic function factors; passing to countable rational time sets implies independence of $A$ and $S$. Moreover, $Y$ is a unit-time OU process started at $Y_0 = 0$.

If $\joint_\alpha$ occurs for some $\alpha > 0$, Lemma~\ref{lem:clock_split} gives $A \le B'_\alpha$ and $|\xi_{s(a_h)}| \ge (1+L)B'_\alpha$ at some $t_h = (s(a_h)-s_*)/\tau \in [0, D'/\tau]$. Since $|e^{-t_h}\xi_{s_*}| \le B'_\alpha$, the triangle inequality gives $S \ge |Y_{t_h}| \ge L B'_\alpha \ge L A$. Thus $\bigcup_{\alpha>0} \joint_\alpha \subseteq \{S \ge L A\}$, which is a measurable outer envelope. Because $\{A=0\} \subseteq \{\xi_{s_*}=0\}$ has probability zero, it suffices to bound $\Prob(0 < A \le 1,\, S \ge LA) + \Prob(A > 1,\, S \ge LA)$.

For $0 < A \le 1$, fix $\theta \in (0,1)$ and set $u_j = \theta^j$ ($j \ge 0$). On $\{\theta u_j < A \le u_j\} \cap \{S \ge LA\}$ we have $A \le u_j$ and $S \ge L \theta u_j$. By independence of $A$ and $S$, Lemmas~\ref{lem:ou_survival} and~\ref{lem:laplace_hitting} with $a = \lambda(u_j) T'/D' = \lambda(u_j) T_0/D_0$ cancel $\tau$ identically:
\[
\Prob(A \le u_j,\, S \ge L \theta u_j) \le m(u_j) e^{-\lambda(u_j) T'/\tau}\,\frac{e^{a D'/\tau}}{h_a(L \theta u_j)} \le \frac{4 u_j}{5\,h_a(L \theta u_j)},
\]
using $\sqrt{2/\pi} < 4/5$. For any $0\le w\le u\le v\le1$ with $u>0$, take $a=\lambda(u)T_0/D_0$ and define $P(v) \coloneqq (3.14^2/4 - v^2/2)T_0/D_0 > 0$. Since $\lambda(u) \ge \pi^2/(4u^2) - 1/2$, we have $(a+2n)u^2 \ge P(v) + 2n w^2 > 0$. Setting $\tilde{\beta}_0 = 1$, $\tilde{\beta}_{n+1} = \tilde{\beta}_n (L\theta)^2 [P(v)+2nw^2]/[(2n+1)(2n+2)]$, and $H_{\mathrm{ad}}(v,w) = \sum_{n=0}^{24} \tilde{\beta}_n$, termwise comparison with~\eqref{eq:ha_series} yields $h_a(L\theta u) \ge H_{\mathrm{ad}}(v,w)$. Summing $j=0,\dots,99$ with $v=w=u_j$ and bounding all $j \ge 100$ simultaneously via $v=u_{100}, w=0$ yields
\[
\Prob(0 < A \le 1,\, S \ge LA) \le \sum_{j=0}^{99} \frac{4 u_j}{5 H_{\mathrm{ad}}(u_j, u_j)} + \frac{4 u_{100}}{5(1-\theta)H_{\mathrm{ad}}(u_{100}, 0)}.
\]

For $A > 1$, partition by $l = 2^j$ ($j \ge 0$). On $\{l < A \le 2l\} \cap \{S \ge LA\}$, we have $A \le 2l$ and $S \ge Ll$. Applying Lemmas~\ref{lem:ou_survival} and~\ref{lem:laplace_hitting} with $\lambda(2l) \ge 1/\psi(2l)$ and $\max_{x>0} x e^{-x} = e^{-1}$ yields
\[
\Prob(A \le 2l,\, S \ge Ll) \le \exp\!\left(-\frac{T'}{\tau\psi(2l)}\right)\frac{D'}{\tau\psi(Ll)} \le \frac{D_0}{e T_0}\frac{\psi(2l)}{\psi(Ll)}.
\]
Using $\psi(2l) \le e^{2l^2} - 1$ and $\psi(Ll) \ge e^{L^2 l^2/2}/(2Ll)$ (for $Ll > 2$) with $c \coloneqq (L^2 - 4)/2 > 2$, each term is at most $\frac{2 L D_0}{e T_0}\, l e^{-c l^2}$. Passing from $l$ to $2l$ multiplies this bound by $2 e^{-3 c l^2} < 1/2$ (as $e^{3 c l^2} \ge 1 + 3 c l^2 > 7 > 4$), so the geometric sum over $j \ge 0$ is bounded by $\frac{4 L D_0}{2.71 T_0}(\sum_{n=0}^{120} c^n/n!)^{-1}$ using $e > 2.71$. Exact rational summation (rounding each summand upward to a multiple of $10^{-16}$) for $(T_0,D_0,L,\theta) = (82,52,9.05,0.95)$ and $(41,45,7.12,0.92)$ yields $2943641688/10^{16} < 3.00\times 10^{-7}$ and $2997360911031/10^{16} < 3.01\times 10^{-4}$.\qed

\subsection{Proof of Theorem~\ref{thm:simultaneous}}

Set $(g, T, D, K) = (50, 82.7, 50.23, 9.955)$ in the baseline regime and $(2, 41.26, 44.56, 8.123)$ in the relaxed regime. Relative to Theorem~\ref{thm:fixed_uniform}, lowering the baseline barrier from $g=100$ to $50$ reduces the late allowance $e_1$ by $2\ln(101/51)$ while still allowing $K=9.955$. Together with tighter rounding this permits $D=50.23$ in place of $52$. We need feasible constants, without assuming this choice is optimal. In both cases, exact rational verification confirms $K \le \frac{1-f}{f(1+f)}\min\{r, g(1-r)/(1+g)\}$, $T < 6U - e_0$, and $D > 6W_0 + e_1$. Define $d \coloneqq D/T$. By Lemma~\ref{lem:clock_split}, whenever a trajectory succeeds at any $(\alpha, \tau)$ and admissible $(F, \text{prehistory})$, we have $s_* - s(a_1) \ge (q_2/3)T$ and $s(a_h) - s_* \le (q_2/3)D$, so the standardized times $t \coloneqq (s_* - s(a_1))/\tau > 0$ and $v \coloneqq (s(a_h) - s(a_1))/\tau$ satisfy
\begin{equation}
\label{eq:app_tv}
t \le v \le (1 + d) t,
\qquad
\max_{0 \le w \le t} |X_w| \le B,
\qquad
|X_v| \ge K B.
\end{equation}

This reduction uses only the path from $s(a_1)$ onward, since $s_*-s(a_1)\ge(q_2/3)T>0$. The same factor $q_2/(3\tau)$ enters both duration estimates and cancels in their ratio. The bound $d$ is common to all candidates even though $t$ can vary. In particular $t$ need not be a stopping time when a candidate is selected after observing $X$. We never restart the process at this random split. Instead, for each deterministic pair of levels below, we construct one measurable event covering all candidates in its band.

For deterministic $0 < u < y$, define the stopping time $\sigma \coloneqq \inf\{w \ge 0 : |X_w| \ge u\}$ and the measurable event
\[
E(u, y) \coloneqq \left\{|X_0| < u,\; \sigma < \infty,\; \max_{\sigma \le w \le (1+d)\sigma} |X_w| \ge y\right\}.
\]
(Measurability follows by taking the supremum over $w = (1 + q' d)\sigma$ for rational $q' \in [0,1]$.) If~\eqref{eq:app_tv} holds with $B < u$ and $K B \ge y$, path continuity gives $t < \sigma \le v \le (1+d)t < (1+d)\sigma$, so $E(u,y)$ occurs.

Lemma~\ref{lem:ou_survival} implies $\Prob(\sigma>w)\le m(u)e^{-\lambda(u)w}$ for every $w>0$, so $\sigma<\infty$ almost surely. Write $A_0=\{|X_0|<u\}$ and $R_y=\inf\{r'\ge0: |X_{\sigma+r'}|\ge y\}$. On $A_0$, continuity gives $X_\sigma=\pm u$. By the strong Markov property and reflection symmetry, for any bounded Borel function $k$ on $[0,\infty]$,
\[
 \mathbf1_{A_0}\E[k(R_y)\mid\mathcal F_\sigma]
 =\mathbf1_{A_0}\E_u[k(R_y)].
\]
Here and below $R_y$ under $\Prob_u$ denotes the first passage to modulus $y$ starting from $u$ at time zero. The restriction to $A_0$ matters because an initial value outside the band can give $\sigma=0$ with $|X_\sigma|>u$.

On $A_0$ the waiting time is strictly positive. Since $E(u,y)=A_0\cap\{R_y\le d\sigma\}$ up to a null set, the conditional law on $A_0$ gives the expression below. Indeed the conditional identity first applies to products of indicators in $(\sigma,R_y)$, since $\sigma$ is $\mathcal F_\sigma$-measurable. The monotone class theorem extends it to the indicator of $0<v\le d\sigma$ with $v$ the waiting-time coordinate. Integrating first over $\sigma$ then gives
\[
 \Prob(E(u,y))=\int_{(0,\infty)}\Prob(A_0,\sigma\ge v/d)\,\Prob_u(R_y\in\dd v).
\]
For $v>0$ the event in the integrand forces $|X|\le u$ throughout $[0,v/d]$, so its probability is bounded by $m(u)e^{-\lambda(u)v/d}$. Set $a=\lambda(u)/d$. Under $\Prob_u$, stopping $e^{-aw}h_a(X_w)$ at $R_y\wedge l$ gives a bounded martingale, whence
\[
h_a(u) = h_a(y)\,\E_u\!\left[e^{-a R_y}\mathbf{1}_{\{R_y \le l\}}\right] + e^{-a l}\,\E_u\!\left[h_a(X_l)\mathbf{1}_{\{R_y > l\}}\right].
\]
Since the second term is at most $e^{-a l} h_a(y) \to 0$ as $l \to \infty$, we obtain without assuming $\E_u[R_y] < \infty$ that
\begin{equation}
\label{eq:app_E_h}
\Prob(E(u, y)) \le m(u)\,\E_u\!\left[e^{-\lambda(u) R_y / d}\mathbf{1}_{\{R_y < \infty\}}\right] = m(u)\,\frac{h_{\lambda(u)/d}(u)}{h_{\lambda(u)/d}(y)}.
\end{equation}
Alternatively, on $A_0$, writing $X_{\sigma + r'} = e^{-r'} X_\sigma + \widetilde{Y}_{r'}$ after $\sigma$, the zero-started OU innovation $\widetilde{Y}$ is independent of $\mathcal{F}_\sigma$. Let $\widetilde\sigma_{y-u}$ denote its first hit of modulus $y-u$. To see the direction of the comparison, set $e^{-a\infty}=0$. Under $\Prob_u$ the triangle inequality gives $|\widetilde Y_{R_y}|\ge y-u$ whenever $R_y<\infty$, hence
\[
 \E_u[e^{-aR_y}]\le \E[e^{-a\widetilde\sigma_{y-u}}]
 = 1/h_a(y-u)
\]
by Lemma~\ref{lem:laplace_hitting}. Combining this with~\eqref{eq:app_E_h} and $m(u)\le1$ gives
\begin{equation}
\label{eq:app_E_psi}
\Prob(E(u, y)) \le \frac{1}{h_{\lambda(u)/d}(y - u)} \le d\,\frac{\psi(u)}{\psi(y - u)}.
\end{equation}
Indeed, the $x^2$ coefficient in $h_a-1$ is $a/2$. At each subsequent order the recurrence in~\eqref{eq:ha_series} multiplies by $(a+2n)/[(2n+2)(2n+1)]$, at least the multiplier $2n/[(2n+2)(2n+1)]$ for $\psi$. Hence $h_a(x)\ge 1+a\psi(x)$. Use $a=\lambda(u)/d\ge1/[d\psi(u)]$.

To bound~\eqref{eq:app_E_h} in pure rational arithmetic on $0 \le l \le u \le r_0 \le 1$, $u>0$ and $y = c u$ ($c > 1$), define $A \coloneqq (3.14^2/4 - r_0^2/2)T/D > 0$, $v_0 = 1$, $v_{n+1} = v_n (A + 2n l^2)/[(2n+2)(2n+1)]$, and
\[
H(l, r_0, c) \coloneqq \frac{\sum_{n=0}^{24} v_n}{\sum_{n=0}^{24} c^{2n} v_n}.
\]
Setting $w_n = \beta_n u^{2n}$ for $a = \lambda(u)/d$, the inequality $\lambda(u) u^2 \ge \pi^2/4 - u^2/2$ implies $w_{n+1}/w_n \ge v_{n+1}/v_n > 0$, so $w_n/v_n$ is non-decreasing. Cross-multiplying the first $25$ terms yields
\[
\left(\sum_{i=0}^{24} v_i\right)\!\left(\sum_{j=0}^{24} c^{2j} w_j\right) - \left(\sum_{i=0}^{24} w_i\right)\!\left(\sum_{j=0}^{24} c^{2j} v_j\right) = \sum_{0 \le j < i \le 24} (c^{2i} - c^{2j})(w_i v_j - v_i w_j) \ge 0.
\]
Adding the remaining positive terms $n \ge 25$ to the $w$-sums strictly increases the weighted mean of the increasing sequence $c^{2n}$, further decreasing the reciprocal ratio $\sum_{n\ge 0} w_n / \sum_{n\ge 0} c^{2n} w_n$. Thus $\Prob(E(u, c u)) \le (4u/5) H(l, r_0, c)$.

For fixed $B > 0$ and arbitrary path-dependent $\tau > 0$,~\eqref{eq:app_tv} implies $E(u, KB)$ for every $u \in (B, KB)$. If $B < 1$, pick the half-open bin $[i/200, (i+1)/200)$ containing $B$ and take $u \downarrow B$ inside the bin; continuity of $c \mapsto H(l, r_0, c)$ as $KB/u \to K$ gives the upper bound $(4r_0/5) H(l, r_0, K)$. If $B \ge 1$, letting $u \downarrow B$ in~\eqref{eq:app_E_psi} yields $d\psi(B)/\psi((K-1)B)$, which decreases in $B\ge1$. This is the positive-series comparison following~\eqref{eq:large_B_psi} with $L'=K-1>1$. The probability is therefore bounded by $d\psi(1)/\psi(K-1) \le 2d(K-1)(e^{1/2}-1)e^{-(K-1)^2/2}$.

In this limiting argument the success set is contained in each event for any deterministic sequence $u_n\downarrow B$ with $B<u_n<KB$. Its outer probability is bounded by the infimum of their probability bounds and hence by their limit whenever the bounds converge. No nesting of the events or assertion about a hit at exactly $u=B$ is needed.

When $B > 0$ is also chosen path-dependently, cover $(0,1)$ by $[\theta^{j+1}, \theta^j)$ ($j \ge 0$, $\theta=0.95$ baseline and $\theta=0.92$ relaxed), so $\theta u \le B < u$ ($u = \theta^j$) implies $E(u, K\theta u)$. Indeed, $K\theta>1$ and $KB\ge K\theta u$. Use $l=r_0=u$ for the first $100$ bins and $l=0$, $r_0=\theta^{100}$ thereafter. In the latter range the factor $H$ is uniform and the prefactors sum geometrically. The contribution for $B<1$ is at most
\[
 \sum_{j=0}^{99}\frac{4\theta^j}{5}H(\theta^j,\theta^j,K\theta)
 +\frac{4\theta^{100}}{5(1-\theta)}H(0,\theta^{100},K\theta).
\]

For $B\ge1$ take $l=2^j$, $j\ge0$. The bin $l\le B<2l$ requires $E(2l,Kl)$. Put $x=K-2>2$ and $c_*=(x^2-4)/2>2$. Bounding the inner integral by its length gives $\psi(2l)\le e^{2l^2}-1$, while the estimate following~\eqref{eq:large_B_psi} gives $\psi(xl)\ge e^{x^2l^2/2}/(2xl)$. Thus~\eqref{eq:app_E_psi} bounds the probability for this bin by $2d x l e^{-c_*l^2}$. Doubling $l$ multiplies this bound by $2e^{-3c_*l^2}<1/2$, so the sum is at most $4d x e^{-c_*}$.

Countable subadditivity now gives the second column of bounds in Table~\ref{tab:simultaneous}. In units of $10^{-16}$, the first $100$ bins (each rounded upward), the remaining small radii and the large radii (each tail rounded upward as a whole) contribute, respectively,
\[
\begin{aligned}
 \text{Baseline:}\quad &1\,202\,864\,945+38\,456\,853+25\,896=1\,241\,347\,694,\\
 \text{Relaxed:}\quad &1\,415\,076\,298\,831+1\,420\,192\,952+14\,123\,227\,361=1\,430\,619\,719\,144.
\end{aligned}
\]
This completes the probability estimates.\qed

\subsection{Measurability of the full scan}\label{app:scan_meas}

The covering argument bounds outer probability directly. We now verify that both success sets in Theorem~\ref{thm:simultaneous} are measurable in the completion of every Borel probability law on $\mathcal X=C([0,\infty),\mathbb R)$ with locally uniform convergence. This step concerns existence of a successful candidate. It requires no measurable rule for choosing one.

\paragraph{Parameters and histories.}
Let $\mathcal W$ consist of three real coordinates $(\ln\alpha,\ln\tau,\beta_0)$ and three functions $(q_{\rm bg},w,\ell_H)$. Take $q_{\rm bg}$ continuous and non-increasing on $(0,1]$ with values in $[3,4]$. Set
\[
 F(a)=\exp\!\left(\beta_0+\int_a^1 q_{\rm bg}(u)\,\frac{\dd u}{u}\right).
\]
This parametrizes exactly~\eqref{eq:admissible_F}, since $\beta_0=\ln F(1)$ and $q_{\rm bg}=q_F$. On $(0,a_1)$ let $w\in L^1(0,a_1)$ satisfy $\sqrt{1-f}\le w\le\sqrt{1+f}$ almost everywhere and put $H^{-1}=w/\sqrt F$. Clipping a measurable representative to this interval enforces the past constraint everywhere without changing any cone integral. Conversely every qualifying past gives such a class $w$. On $[a_1,1]$ put $H=e^{\ell_H}$ with $\ell_H$ continuous, without requiring a left limit at $a_1$.

Equip $q_{\rm bg}$ with locally uniform convergence, $w$ with the $L^1$ norm topology and $\ell_H$ with uniform convergence. The product admits a complete separable metric. Indeed, the restrictions of $q_{\rm bg}$ to $[1/n,1]$ form a closed compatibility set in a countable product of separable complete spaces of continuous functions. The range and monotonicity conditions are closed under uniform limits on each interval. For $w$, the integral of the distance to the allowed interval is Lipschitz in $L^1$, and its zero set gives the constraint. One can use the sum of the component metrics truncated at one with weights $2^{-n}$ for a countable product.

\paragraph{Closedness before projection.}
Suppose drivers and witnesses converge in $\mathcal X\times\mathcal W$. Then $F_n\to F$ locally uniformly and $F_n(a)\ge e^{\beta_{0,n}}a^{-3}$ with $\inf_n e^{\beta_{0,n}}>0$. Thus $a^{-2}H_n^{-1}$ on the past is bounded almost everywhere by a common multiple of $a^{-1/2}$. On $(\delta,a_1)$ for any $0<\delta<a_1$, the multipliers $a^{-2}/\sqrt{F_n(a)}$ converge uniformly and $w_n\to w$ in $L^1$. The integral over $(0,\delta)$ is uniformly $O(\sqrt\delta)$. On $[a_1,1]$ the reciprocal rates converge uniformly. Together these facts give $L^1(0,1)$ convergence of $a^{-2}H_n^{-1}$ and, by multiplication by $a^4$, of $a^2H_n^{-1}$.

Consequently the conformal times converge uniformly. Their powers through degree three also converge uniformly and are uniformly bounded. The integrands of the four moments in~\eqref{eq:four_moment} therefore converge in $L^1$, so the cumulative moments and volumes converge uniformly. The same argument for $H_n=\sqrt{F_n}$ gives convergence of the reference volumes and of $C_n(a_2)$. This makes the optional equality fixing $B$ a closed condition.

Since $V(a_1)>0$ and the volumes are increasing, the clocks $\ln[V_n(a)/V_n(a_1)]/\tau_n$ converge uniformly on $[a_1,1]$ and lie in a common compact time interval. Uniform convergence of the drivers there and uniform continuity of the limit driver give uniform convergence after composition. Hence~\eqref{eq:friedmann} passes to the limit, including at initialization. The fractions $1-F_n/H_n^2$ converge uniformly on $[a_1,1]$, so both closed tests in~\eqref{eq:event_J} pass to the limit. In either column the relation $\mathcal E$ of drivers and successful witnesses is closed.

\paragraph{Projection under a probability law.}
Fix a Borel probability $\mu$ on $\mathcal X$. Start with $D_{\emptyset}=\mathcal W$. Recursively cover each closed $D_{\mathbf j}$, indexed by a finite sequence $\mathbf j$ of positive integers, by countably many closed subsets $D_{\mathbf j i}$ of diameter at most $2^{-|\mathbf j|-1}$. Intersecting $D_{\mathbf j}$ with closed balls of half this diameter around a countable dense set suffices. Put
\[
 A_{\mathbf j}=\{x:\exists\,w'\in D_{\mathbf j},\ (x,w')\in\mathcal E\},
 \qquad A_{\mathbf j}=\bigcup_{i\ge1}A_{\mathbf j i}.
\]
Choose a Borel envelope $A_{\mathbf j}\subseteq B_{\mathbf j}\subseteq\overline{A_{\mathbf j}}$ with $\mu(B_{\mathbf j})=\mu^*(A_{\mathbf j})$ by intersecting the closure with a sequence of Borel supersets whose measures tend to the infimum. Since $B_{\mathbf j}\cap\bigcup_i B_{\mathbf j i}$ is a Borel superset of $A_{\mathbf j}$ contained in $B_{\mathbf j}$, the difference $B_{\mathbf j}\setminus\bigcup_i B_{\mathbf j i}$ is null. Their union $N$ over all finite $\mathbf j$ is Borel and null.

For $x\in B_{\emptyset}\setminus N$, choose successively a child whose envelope contains $x$. Along the resulting branch $\mathbf j_n$ of depth $n\ge1$, we have $x\in\overline{A_{\mathbf j_n}}$. Choose $(x_n,w'_n)\in\mathcal E$ with $x_n$ within $1/n$ of $x$ and $w'_n\in D_{\mathbf j_n}$. The sets are nested with diameters tending to zero, so the witnesses are Cauchy and converge in $\mathcal W$. Closedness gives a witness for $x$. Thus
\[
 B_{\emptyset}\setminus N\subseteq A_{\emptyset}\subseteq B_{\emptyset}.
\]
The scan event $A_{\emptyset}$ belongs to the completion and has probability $\mu^*(A_{\emptyset})$. This argument makes no claim of Borel measurability for the full scan.\qed

\section{Well-posedness and convergence on the volume clock}
\label{app:clock_proof}
This appendix proves Theorem~\ref{thm:clock_sde}.

\paragraph{Existence, uniqueness, adaptedness, and finite stopping.}
Use $Y=(b,J_0,J_1,J_2)$ in the raw coordinates until we return to the numerical scheme. For any continuous input path $\xi$, system~\eqref{eq:raw_clock_ode} has a continuous right-hand side and therefore local solutions. On any compact region of $(s, b, J_0, J_1, J_2)$ with $J_2 \ge J_2(0) > 0$, write $b' = \mathcal A(Y,s) g(b,s)$ where $\mathcal A = a V^{3/4}/(4\pi J_2)$ is locally Lipschitz and $b \mapsto g(b,s) = \sqrt{(\sqrt{V} F(e^b) + \alpha \xi_s)_+}$ is non-increasing. For two solutions $Y^{(1)}, Y^{(2)}$ driven by the same $\xi$, decompose
\[
b_1' - b_2' = (\mathcal A_1 - \mathcal A_2) g(b_1) + \mathcal A_2\bigl(g(b_1) - g(b_2)\bigr).
\]
Whenever $b_1 \ne b_2$, multiplying by $\operatorname{sgn}(b_1 - b_2)$ makes the second term non-positive; when $b_1 = b_2$, the second term vanishes and the upper Dini derivative of $|b_1 - b_2|$ is $|(\mathcal A_1 - \mathcal A_2) g(b_1)|$. Combining this with local Lipschitz continuity of the three moment equations and applying Gr\"onwall's inequality gives uniqueness. For clarity, let $E$ be the sum of the absolute differences of the four raw coordinates. For different inputs, first compare at the same input, then change the input at fixed state. The bound $|\sqrt{x_+}-\sqrt{y_+}|\le\sqrt{|x-y|}$ gives the upper right derivative estimate
\[
 D^+E(s)\le C_* E(s)+ C_*\sqrt{\alpha}\,|\xi^{(1)}_s-\xi^{(2)}_s|^{1/2}.
\]
Here $C_*$ is uniform on a common compact neighborhood of the reference path with bounded inputs and $J_2$ bounded away from zero. Integrating up to first exit gives uniform convergence for convergent inputs and initial states. For sufficiently close inputs the error stays below the distance to the boundary of the neighborhood, so no earlier exit occurs. The solution at $s$ is a measurable function of the input restricted to $[0,s]$, which gives adaptedness. Because $b' \ge 0$ and $J_j' > 0$ in~\eqref{eq:raw_clock_ode}, prior to reaching $a_*$ one has $a \in [a_i, a_*]$ and $J_2 \ge J_2(0) > 0$, ensuring by successive integration of $J_0', J_1', J_2'$ that no finite-$s$ explosion can occur; by the smooth bijection $K_j = J_j/(a^{3-j}V^{(j+1)/4})$, the same well-posedness and adaptedness hold for~\eqref{eq:norm_clock_ode}.

To prove almost sure stopping, first control the driver independently of the stopping rule. For $0\le v\le1$ write
\[
 \xi_{n+v}=e^{-v/\tau}(\xi_n+N_v),\qquad
 N_v=\sqrt{2/\tau}\int_n^{n+v} e^{(w-n)/\tau}\,\dd W_w .
\]
Stationarity gives $\E \xi_n^2=1$ and the It\^o isometry gives $\E N_1^2=e^{2/\tau}-1$. By Doob's $L^2$ inequality, $\E[\sup_{0\le v\le1}\xi_{n+v}^2]\le2+8(e^{2/\tau}-1)$ uniformly in $n$. For every rational $\varepsilon > 0$, Markov's inequality gives $\Prob(\sup_{s\in[n,n+1]} |\xi_s| > \varepsilon e^{n/2}) \le C_*\varepsilon^{-2} e^{-n}$, which is summable in $n$, so Borel--Cantelli yields $\xi_s = o(e^{s/2})$ almost surely. On this full-probability set suppose there were no finite stop. Because $\sqrt{V} F(a) \ge \sqrt{V_i} e^{s/2} F(a_*)$, eventually $H^2 \ge F(a_*)/2$. Meanwhile $s \to \infty$ forces cosmic time $t \to \infty$: writing $t_i$ for the initial cosmic time, if $t$ remained bounded, $a \in [a_i, a_*]$ would bound the added conformal time by $(t-t_i)/a_i$. Expanding each old radius plus this increment to the third power bounds the old contribution by a finite linear combination of initial moments. The newly added volume is bounded by $(4\pi/3)a_*^3(t-t_i)^4/a_i^3$. The total volume would stay bounded, contradicting $V = V_i e^s \to \infty$. Integrating $\dot{b} = H \ge \sqrt{F(a_*)/2}$ then yields $b(t) \to \infty$, contradicting $a \le a_*$. Hence $\Prob(\tau_{\mathrm{stop}} < \infty) = 1$.

\paragraph{Girsanov change of measure and zero tie probability.}
Fix an integer horizon $S_{\max} \in \mathbb{N}$ and a bounded open set $\mathcal{U}$ with compact closure $\mathcal{K} = \overline{\mathcal{U}}$ inside the extended positive-moment phase space $(b, J_0, J_1, J_2, \xi)$ satisfying $\inf_{\mathcal{K}} J_2 > 0$, and let $S$ be the minimum of $S_{\max}$ and the first exit time of $(Y_s, \xi_s)$ from $\mathcal{U}$. For $s < S$, It\^o's formula gives
\[
\dd \clockD = \beta_s\,\dd s + \sigma\,\dd W_s,
\qquad
\beta_s \coloneqq \frac{1}{2} \Pi + \sqrt{V}\,a F'(a)\,b' - \frac{\alpha}{\tau} \xi_s,
\qquad
\sigma \coloneqq \alpha\sqrt{\frac{2}{\tau}} > 0.
\]
Extend $\beta_s = 0$ for $s \ge S$. On $\mathcal K\times[0,S_{\max}]$ the quantities $a,V,\xi,F(a),aF'(a)$ are bounded and $J_2$ is bounded away from zero. Hence $\clockD_+$ is bounded and so is $b'=aV^{3/4}\sqrt{\clockD_+}/(4\pi J_2)$, including at $\clockD=0$. Thus the extended $\beta_s$ has a deterministic bound $M_\beta$. Since $\sigma>0$,
\[
 \E\exp\!\left(\frac12\int_0^{S_{\max}}\frac{\beta_s^2}{\sigma^2}\,\dd s\right)
 \le \exp\!\left(\frac{S_{\max}M_\beta^2}{2\sigma^2}\right)<\infty.
\]
Consequently Novikov's condition holds for the exponential martingale
\[
Z_t = \exp\!\left(-\int_0^t \frac{\beta_s}{\sigma}\,\dd W_s - \frac{1}{2}\int_0^t \frac{\beta_s^2}{\sigma^2}\,\dd s\right),
\]
which satisfies $\E[Z_t \mid \xi_0] = 1$. By Girsanov's theorem~\cite{Lawler}, under the equivalent measure $\mathbb{Q}$ defined by $\dd\mathbb{Q}/\dd\Prob = Z_{S_{\max}}$, $\widehat{W}_t = W_t + \int_0^t (\beta_s/\sigma)\,\dd s$ is a standard Brownian motion independent of $\xi_0$. The additive extension $\bar \clockD_s=\clockD(0)+\sigma\widehat W_s$ agrees with $\clockD$ through $S$. On $\{\clockD(0)>0\}$ set $T=\inf\{0\le s\le S_{\max}:\bar \clockD_s=0\}$ with $\inf\varnothing=\infty$. By strong Markov and reflection, on $T<S$ the extension takes strictly negative values arbitrarily soon after $T$. Since $S-T>0$, the same is true of $\clockD$ there.

Under $\mathbb{Q}$, up to the localized exit use $\bar \clockD$ as the external Brownian input in $Y' = \mathcal{M}(Y, s) + e_b \mathcal A(Y, s)\sqrt{\clockD_+}$, where $\mathcal{M}$ collects the three $\clockD$-independent moment equations of~\eqref{eq:raw_clock_ode} and $e_b = (1,0,0,0)^\top$. With the input held fixed, the state derivative of this field is uniformly bounded by some $C_0$ up to $S$ since the moments remain in $\mathcal K$ and $\bar \clockD$ is bounded there. By its variational equation the linearized flow matrix $\Phi(t, r)$ obeys $\|\Phi(t,r) - I\| \le e^{C_0(t-r)} - 1$, so there exists $\eta_0 > 0$ with $\Phi_{bb}(t, s) > 1/2$ whenever $0 \le t - s \le \eta_0$. Assign one fixed nonnegative smooth nonzero bump supported strictly inside each rational pair of endpoints. On $\{\clockD(0)>0,\;0<T<S,\; b(T)=\ln a_*\}$ (so $(Y_s, \xi_s) \in \mathcal{U}$ on $[0,T]$), choose rational endpoints $0 < l < r < T$ with $T - l \le \eta_0$ (so $\clockD > 0$ on $[l, r] \subset [0, T)$ by definition of the first zero $T$), and use its assigned bump $\chi \in C_c^\infty((l,r))$. For sufficiently small $|z|$, the perturbed input $\clockD_z = \clockD + z \chi$ stays strictly positive on $[l,r]$ and unchanged outside $(l,r)$, so its first zero $T$ is locally independent of $z$ and the perturbed trajectory $(Y_z, \xi_z)$ remains inside $\mathcal{U} \subset \mathcal{K}$ on $[0, T]$ by continuous dependence. Here $\xi_z=(\clockD_z-\sqrt{V}F(e^{b_z}))/\alpha$ reconstructs the state used to test localization. On $[l,r]$, $\clockD$ is bounded strictly away from zero so the vector field is smooth in $(Y,z)$; on $[r,T]$, $\clockD_z \equiv \clockD$ is independent of $(Y,z)$ so $\sqrt{\clockD_+}$ is a fixed bounded continuous coefficient of $s$ and the flow map $Y(r)\mapsto Y(T)$ is smooth in $Y(r)$ with Jacobian $\Phi(T,r)$ even though $\clockD(T)=0$. Differentiating the integral equation with respect to $z$ therefore yields
\[
\left.\frac{\partial b_z(T)}{\partial z}\right|_{z=0} = \int_l^r \Phi_{bb}(T, s)\,\mathcal A(Y(s), s)\,\frac{\chi(s)}{2\sqrt{\clockD(s)}}\,\dd s > 0.
\]
Decompose $\widehat{W}_t = \zeta\,\chi(t)/\|\chi'\|_2 + \widetilde{W}_t$, where $\zeta \coloneqq \int_0^{S_{\max}} \chi'(u)\,\dd\widehat{W}_u / \|\chi'\|_2 \sim \mathcal{N}(0,1)$. By It\^o isometry and $\chi(0)=\chi(S_{\max})=0$, $\Cov(\widehat{W}_t, \zeta) = \chi(t)/\|\chi'\|_2$, so all finite-dimensional cross-covariances between $\widetilde{W}$ and $\zeta$ vanish, implying that $\widetilde{W}$ is independent of $\zeta$. The pair $(\zeta,\widetilde W)$ is independent of $\xi_0$, so conditional on $(\xi_0,\widetilde W)$ the coordinate $\zeta$ still has its standard normal law. On each such line use the external input $\bar \clockD$, solve the moment system and reconstruct $\xi$ up to exit. This defines the tests as functions of the line coordinate even away from the original sample. Up to the first exit this construction agrees almost surely with the original localized solution by uniqueness of the ordinary differential equation with prescribed $\bar \clockD$. For a given rational pair consider only coordinates $\zeta$ with $\clockD(0)>0$, $l<r<T<S$, $T-l\le\eta_0$ and $b(T)=\ln a_*$. All these tests are measurable by continuous dependence and measurability of first passage. At each such coordinate a small change in $\zeta$ adds a multiple of $\chi$ to $\clockD$, with coefficient $\sigma/\|\chi'\|_2$ per unit change. The first zero stays fixed locally and the derivative above is positive. Each such coordinate is isolated, so the set is countable (choose a rational interval containing just that point of the set). Its conditional Gaussian probability is zero. Integrating and taking the countable union over rational pairs proves the localized assertion. Transfer this null event back to $\Prob$ for each localization separately. A countable exhaustion by bounded open boxes with closure inside the phase space and integer horizons covers every finite tie because the extended solution exists locally beyond the stop.

\paragraph{Pathwise $O_\omega(\clockstep^\gamma)$ trapezoidal convergence.}
Return to $Y=(b,K_0,K_1,K_2)$. Fix $\gamma \in (0, 1/2)$ so that $\xi$ is almost surely $\gamma$-H\"older on $[0, S]$, and let $Y^\clockstep$ denote the piecewise-linear interpolation of the explicit-trapezoidal solution of~\eqref{eq:norm_clock_ode} on the uniform $s$-grid of step $\clockstep$. Put $e(s) = |Y^\clockstep(s) - Y(s)|$. We first verify the elementary inequality
\[
\bigl|\sqrt{x_+} - \sqrt{y_+}\bigr| \le \frac{|x - y|}{\sqrt{|x|}} \qquad (x \ne 0)
\]
across all sign quadrants: if $x > 0, y \ge 0$, rationalize to $|x-y|/(\sqrt{x}+\sqrt{y}) \le |x-y|/\sqrt{x}$; if $x > 0, y < 0$, then $\sqrt{x} = |x|/\sqrt{|x|} < (x-y)/\sqrt{|x|}$; if $x < 0, y > 0$, then $|x| + y \ge 2\sqrt{|x|y} \ge \sqrt{|x|y}$, so $\sqrt{y} \le (|x|+y)/\sqrt{|x|}$; if $x < 0, y \le 0$, the left-hand side is zero.

Conditional on $\xi_0$, the additive extension $\bar \clockD_s=\clockD(0)+\sigma\widehat W_s$ under $\mathbb Q$ is normal with mean $\clockD(0)$ and variance $\sigma^2s$. With $w=\sigma\sqrt{s}$ the density of $\bar \clockD_s/w$ is bounded by $1/\sqrt{2\pi}$ for $s>0$, independently of its mean. Thus
\[
 \E_{\mathbb Q}\big[|\bar \clockD_s|^{-1/2}\mid \xi_0\big]
 \le w^{-1/2}\left(1+\frac{1}{\sqrt{2\pi}}\int_{-1}^1|v|^{-1/2}\,\dd v\right)
 =\frac{1+4/\sqrt{2\pi}}{\sqrt{\sigma}\,s^{1/4}}.
\]
Integrate to $S_{\max}$ and apply Tonelli's theorem. Since the extension agrees with $\clockD$ through $S$, $\int_0^S |\clockD_s|^{-1/2}\,\dd s<\infty$ almost surely, and the zero set there has Lebesgue measure zero. Equivalence transfers both statements to $\Prob$. Take a countable exhaustion as above and intersect the resulting full-measure events with those of local H\"older continuity of $\xi$ for rational exponents in $(0,1/2)$. Each compact interval inside the lifetime lies strictly before some localized exit. Taking a slightly larger rational exponent gives the estimate below for every $\gamma<1/2$ with $\gamma>0$ on the same event.

Choose a slightly longer interval $[0,S+\epsilon]$ inside the lifetime so that both endpoints of the last cell are covered, even if $S$ is not a grid point. Enclose the exact state path in a closed tube of radius $2\varrho>0$ inside the positive-moment domain. Let $M_*$ bound the field on this tube over the longer interval. Until the interpolation first reaches distance $\varrho$ from the exact path, each new step starts at a node with error below $\varrho$. If $M_*\clockstep<\varrho/2$, the predictor stays inside the larger tube since the exact state moves by at most $M_*\clockstep$ over a step. The second field evaluation is therefore defined and has the same bound. The corrected node and the entire segment also stay within $2\varrho$ of the exact path, including on a possible first exit step. In a cell containing $s$ both evaluation states $Y_n,\widehat Y$ are within $2M_*\clockstep$ of the interpolation at $s$. The input at either endpoint differs from $\xi_s$ by at most $C_\omega \clockstep^\gamma$. Thus for either stage $i$, its argument $\clockD_i$ satisfies $|\clockD_i-\clockD_s|\le C_\omega(e(s)+\clockstep^\gamma)$. In~\eqref{eq:norm_clock_ode} all other factors are smooth on the tube. Applying the square-root inequality with the \emph{exact} $\clockD_s$ in the denominator bounds the difference of each stage field from $Y'(s)$ by $C_\omega(1+|\clockD_s|^{-1/2})(e(s)+\clockstep^\gamma)$ almost everywhere. The derivative of the interpolation is the average of the two fields. Integration therefore gives
\[
e(t) \le C_\omega \int_0^t \bigl(1 + |\clockD_s|^{-1/2}\bigr)\bigl(e(s) + \clockstep^\gamma\bigr)\,\dd s.
\]
Since $\int_0^S (1 + |\clockD_s|^{-1/2})\,\dd s < \infty$ almost surely, the integral Gr\"onwall inequality yields $\sup_{t\le S} e(t) \le \tilde{C}_\omega \clockstep^\gamma \exp(C_\omega \int_0^S (1 + |\clockD_s|^{-1/2})\,\dd s) = O_\omega(\clockstep^\gamma)$. Applied up to the proposed first exit, the bound is strictly below $\varrho$ for sufficiently small steps, ruling out that exit. This also shows that no stage failure can precede $S$ on those grids.

If $\clockD(0)\le0$, the exact and discrete systems stop immediately. Otherwise work on a compact interval extending a little beyond the finite first stop. Before any strictly earlier time both boundary distances have positive minima. Finally, because ties have probability zero, on target-first paths $a(s)$ crosses $a_*$ transversely with $b' > 0$ while $\clockD$ stays strictly bounded above zero, and on zero-first paths $\clockD$ enters $(-\infty, 0)$ on arbitrarily short intervals after $T$ while $a$ stays strictly below $a_*$. For each sufficiently small $\varepsilon>0$, choose a closed subinterval of positive length strictly between the stop and the stop plus $\varepsilon$ on which the crossed boundary is violated by a positive margin. By continuity the competing boundary remains strictly separated from the trajectory up to the end of this subinterval. Uniform convergence preserves both margins, and every fine enough grid places a node in the subinterval. Together with the earlier positive margins this places the detected stop within $\varepsilon$ of the true stop and fixes its class. Bounded convergence then gives $L^1$ convergence of the success indicator.\qed

\paragraph{A fixed observation horizon.}
Theorem~\ref{thm:clock_sde} treats the first stop on an untruncated grid. For Table~\ref{tab:clock_grid} one must also decide whether a target arrival is recorded by a deterministic time $S_c>0$. Write $I(S_c)$ for the indicator of target-first arrival by $S_c$, and $I_\clockstep(S_c)$ for its corrected-node counterpart using nodes $n \clockstep\le S_c$. We first show that a target-first arrival at exactly $S_c$ has probability zero.

Use the localization above with $S_{\max}>S_c$ and restrict to trajectories with $S>S_c$. On a target-first arrival at $S_c$ without a tie, $\clockD$ has a strictly positive minimum on $[0,S_c]$. Under $\mathbb Q$, fix a rational pair $0<l<r<S_c$ with $S_c-l<\eta_0$ and the corresponding bump $\chi$. With the same notation as in the tie argument, the perturbed trajectory stays inside the localization and maintains $\clockD_z>0$ on the interval for all sufficiently small $|z|$. The terminal time is now fixed from the outset. Differentiating at $z=0$ gives
\[
 \left.\frac{\partial b_z(S_c)}{\partial z}\right|_{z=0}
 =\int_l^r\Phi_{bb}(S_c,s)\mathcal A(Y(s),s)
       \frac{\chi(s)}{2\sqrt{\clockD(s)}}\,\dd s>0.
\]
On conditioning on $\xi_0$ and $\widetilde W$, each Gaussian coordinate producing $b(S_c)=\ln a_*$ under these restrictions is therefore isolated. As before, the set of such coordinates is countable. Equivalence of measures and countable exhaustion remove the localization. The tie event is already null. Convergence of the stopping class and time now implies $I_\clockstep(S_c)\to I(S_c)$ almost surely. In particular, if the continuous arrival is strictly before the cutoff, every sufficiently accurate discrete arrival is also before it.

Let $W_\clockstep(S_c)$ denote the product of bridge factors in Section~\ref{sec:diagnostics} on a recorded success and zero otherwise. It has the same limit. When the continuous indicator is zero this follows from $0\le W_\clockstep(S_c)\le I_\clockstep(S_c)$. On success strictly before $S_c$, the auxiliary path extends a little past arrival with $\clockD$ still strictly positive. Uniform state convergence and convergence of the stopping time give a path-dependent $\delta>0$ such that all corrected values $\clockD_n$ through the discrete arrival exceed $\delta$ for small enough $\clockstep$. Using $1-\prod_j(1-x_j)\le\sum_j x_j$ for $0\le x_j\le1$ gives
\[
 0\le I_\clockstep(S_c)-W_\clockstep(S_c)
 \le (S_c/\clockstep)\exp[-\tau\delta^2/(\alpha^2 \clockstep)]\longrightarrow0.
\]
Both convergences hold in $L^1$ by bounded convergence. The random margin $\delta$ can be arbitrarily small across paths. This argument gives neither a deterministic finite-step error estimate nor an ordering of the two biases.

\paragraph{A positive lower cut on the expansion rate.}
Fix $0<\epsilon<1$. On a successful path write $T_*$ for the target time. Define $I^\epsilon(S_c)$ to require success by $S_c$ and $\clockD/\Pi>\epsilon$ on $[0,T_*]$. Its discrete counterpart imposes the same strict cut at every corrected node, including the initial and arrival nodes. We show that these indicators converge almost surely and in $L^1$. Uniform convergence of the state alone would leave open the case where the minimum equals $\epsilon$.

Put $L_s=\clockD_s-\epsilon\Pi_s=(1-\epsilon)\Pi_s+\alpha\xi_s$. The initial equality $L_0=0$ has probability zero. For $L_0>0$, let $T_\epsilon$ be its first zero. On the same compact localizations as above,
\[
 \dd L_s=\left[(1-\epsilon)
 \left(\tfrac12\Pi_s+\sqrt{V_s}\,a F'(a)b'\right)
 -\frac{\alpha}{\tau}\xi_s\right]\dd s+\sigma\,\dd W_s .
\]
The bracket is bounded before exit. Using it in place of $\beta_s$ in the preceding change of measure makes $L$ a scaled Brownian motion with its initial offset up to exit. It therefore takes negative values arbitrarily soon after any first zero strictly before exit. If $T_\epsilon<T_*$ this rules out a minimum equal to $\epsilon$.

It remains to exclude $T_\epsilon=T_*$. With $L$ now the external input, the raw expansion equation is
\[
 b'=\mathcal A(Y,s)\sqrt{\bigl(L_s+\epsilon\Pi(Y,s)\bigr)_+}.
\]
Unlike the earlier tie calculation, the radicand depends on the state even at fixed input. Through $T_\epsilon$ it is bounded below by $\epsilon\min\Pi>0$ on the localized interval, since $L\ge0$. In particular the state Jacobian includes the term $\mathcal A\epsilon\,\partial_b\Pi/(2\sqrt{L+\epsilon\Pi})$ in the $b$ equation. Its norm has a deterministic bound on each localization. Thus the corresponding flow matrix $\Phi^\epsilon$ again satisfies $\Phi^\epsilon_{bb}>1/2$ over sufficiently short intervals.

On a putative tie strictly before exit, perturb $L$ by $z\chi$ on one of the rational intervals $(l,r)$ shortly before $T_\epsilon$. Small perturbations preserve this first zero and the localization, with $\xi_z=(L+z\chi-(1-\epsilon)\Pi(Y_z,s))/\alpha$. Differentiation at fixed terminal time gives
\[
 \left.\partial_z b_z(T_\epsilon)\right|_{z=0}
 =\int_l^r \Phi^\epsilon_{bb}(T_\epsilon,s)
 \frac{\mathcal A(Y(s),s)\chi(s)}{2\sqrt{L_s+\epsilon\Pi_s}}\,\dd s>0.
\]
Conditioning on the orthogonal Brownian component and the initial draw as above, the Gaussian coordinates yielding such a tie are isolated for each assigned bump. The countable union over bumps and localizations is null after transferring back to the original measure.

Consequently, on success the ratio has either a strict positive margin above the cut through arrival or a strict violation before arrival. In the first case continuity preserves the margin slightly past arrival. In the second there is an interval of positive length with a violation before arrival. Since $\Pi$ stays positive on compact intervals, uniform state convergence and convergence of the arrival time preserve the respective node decisions. On failure the unrestricted indicator already converges to zero. The cutoff equality was excluded above. Bounded convergence completes the proof.

\paragraph{Truncation of the continuous clock in Table~\ref{tab:clock_grid}.}
We now bound the separate effect of stopping observation at $S_c=96$. Use time in units of $(100\,{\rm km\,s^{-1}\,Mpc^{-1}})^{-1}$ and the matter--radiation reference prehistory from $a=0$. Thus $M=0.143$, $R=\omega_r$, $a_i=1/10001$ and $a_*=1$. For the four rows ($0<\alpha\le0.10$, $\tau\ge1$), we claim
\[
 0\le P(\alpha,\tau)-\E I(96)
 \le\Prob(\tau_{\rm stop}>96)\le64e^{-625}<10^{-250}.
\]
Suppose there has been no stop through 96. Write $V_s=V_i e^s$. Since $R<5\times10^{-5}$, $F(a_i)<10^{12}$. The lower bound in~\eqref{eq:C_bounds} yields $V_i\ge B_r^2/F(a_i)^2>10^{-26}$. Hence $V_{80}>10^8$ using $e>2.7$. If $|\xi_s|\le100$ throughout $[80,96]$, then
\[
 H^2\ge F-10/\sqrt{V_{80}}>F/2,
\]
since $F\ge M$ up to the target. Consequently the conformal time added on this interval is bounded by
\[
 \Delta\eta \le \sqrt{2}\int_0^1\frac{\dd a}{\sqrt{R+Ma}}
 \le 2\sqrt{2/M}<8.
\]
This is incompatible with the required growth of the cone. Indeed, write its volume at conformal time $\eta_s$ as
\[
 V_s=\frac{4\pi}{3}\int_0^{\eta_s} a(y)^4(\eta_s-y)^3\,\dd y.
\]
On the portion with $\eta_{80}-y\ge8$, the conformal radius at 96 is at most twice the radius at 80. This portion contributes at most $8V_{80}$. The remaining portion, including the newly added history, has radius below 16 and $a(y)\le1$. It contributes at most $(4\pi/3)\int_0^{16} x^3\,\dd x=\pi\,16^4/3$. Thus $V_{96}<9V_{80}$, contradicting $V_{96}/V_{80}=e^{16}$.

It remains to bound the probability of exceeding 100. The stationary driver is defined even after a stop. For each integer $j=80,\ldots,95$, the Brownian representation in the proof of Theorem~\ref{thm:clock_limits} gives $(e^{u/\tau}\xi_{j+u})_{0\le u\le1}$ the law of $(B_{e^{2u/\tau}})_{0\le u\le1}$. Since $e^{2/\tau}\le e^2<8$, an exceedance in modulus is bounded in probability by a Brownian exceedance before time 8. Reflection in each sign and the Gaussian exponential tail bound give at most $4\exp[-100^2/(2\cdot8)]$ per interval. Sum over the 16 intervals without assuming their independence. The final decimal comparison follows from $e>2.7$. This bound concerns the continuous evolution with the specified initial cone. It does not control crossings missed between grid nodes.

\section{Arithmetic bounds and reproducibility}
\label{app:certs}

\paragraph{Rational bounds.}
The three uniform estimates in Theorems~\ref{thm:fixed_uniform}, \ref{thm:adaptive_alpha} and~\ref{thm:simultaneous} are certified using integer and rational arithmetic~\cite{YanSoftware}. For two-sided exponential enclosures the scripts use $P_{180}(x)=\sum_{k=0}^{180}x^k/k!$ for $0\le x<182$. The omitted tail is bounded above by $x^{181}/[181!(1-x/182)]$ by a geometric comparison. The amplitude-only tail in Appendix~\ref{app:adaptive_proof} needs just the lower polynomial $P_{120}$. Machin's identity $\pi/4=4\arctan(1/5)-\arctan(1/239)$ and the alternating series give
\[
\pi > 4\left[4\left(\frac{1}{5} - \frac{1}{3\cdot 5^3}\right) - \frac{1}{239}\right] = \frac{281476}{89625} > 3.14.
\]

For clarity, put $K=1+L'$ in the fixed-parameter and amplitude-only estimates, and use the printed $K$ for the common-path scan. With $T,D$ denoting the corresponding unscaled durations, the three checks for the common-slope reduction are
\[
 \left(\frac{1+z}{1001}\right)^6
 \left(\frac{1-f}{1+f}\right)^2>e^T,\qquad
 1001^6\,\frac{224}{99}\left(\frac{1+g}{1-f}\right)^2<e^D,
 \qquad Kf(1+f)\le m_h(1-f).
\]
These follow by direct rational comparison, using the upper enclosure for $e^T$ and the lower one for $e^D$. Taking logarithms of the first two gives the required duration inequalities. The fixed-memory calculation below uses a different late duration.
\paragraph{Fixed memory time.}
For Table~\ref{tab:fixed_tau} put $B=B'$ from~\eqref{eq:B_prime_def}. The comparison in Lemma~\ref{lem:clock_split} and the two powers in~\eqref{eq:VF_scaling} give early duration at least $T$ and late duration at most $D$ provided
\[
 T\le6U-e_0,\qquad D\ge8W_0+2\ln[(1+g)/(1-f)].
\]
The late level in noise units is at least $KB$ for $K\le(B_r/B_m)m_h(1-f)/[f(1+f)]$. This weaker ratio uses only~\eqref{eq:C_bounds}. All three inequalities are checked for the constants in the caption. Use the deterministic strip event $A_T=\{\max_{[s_*-T,s_*]}|\xi|\le B\}$, which belongs to $\mathcal F_{s_*}$. Conditional on this past, the unit-time process on $A_T$ starts at some $|x|\le B$. Only the necessary strip condition is used here, since the original cap can extend beyond the split. Stop at modulus $KB$ or time $D/\tau$, whichever comes first. Since $\generator\psi=1$, the expectation of the stopped value is at most $\psi(B)+D/\tau$. The stopped value itself equals $\psi(KB)$ on a hit and is nonnegative otherwise. Thus
\[
 \Prob(\joint)\le m(B)e^{-\lambda(B)T/\tau}
 \min\left\{1,\frac{\psi(B)+D/\tau}{\psi(KB)}\right\}.
\]
For $B\le1/4$ use only survival with rate $4\pi^2-1/2$. For $B\in[l,u]=[i/400,(i+1)/400]$, $100\le i<1600$, put $c=e^{u^2/2}-1$. Then $m(B)\le m(u)$, $\psi(B)\le c$ and $\lambda(B)\ge\max\{\pi^2/(4u^2)-1/2,1/c\}$. Since $Kl>1$, restricting the integral to $[1,Kl]$ gives
\[
 \psi(KB)\ge\psi(Kl)\ge \frac{5}{6Kl}\big(e^{(Kl)^2/2}-e^{1/2}\big).
\]
For $B\ge4$, use $\psi(KB)\ge e^{(KB)^2/2}/(2KB)$ and $\psi(B)\le e^{B^2/2}-1$. The resulting bound $2KB(1+D/\tau)e^{-(K^2-1)B^2/2}$ decreases on this range since $(K^2-1)B^2>1$. The script takes the largest outward upper endpoint over these cases.

\paragraph{Independent integer check of Table~\ref{tab:fixed_tau}.}
The second calculation starts from the scenario constants and computes all bounds before reading the table or the stored values. It uses the first 44 and 15 terms, respectively, of the alternating arctangent series at $1/5$ and $1/239$ in Machin's identity. With the signs in that identity these give a lower bound on $\pi$, sufficient for a lower bound on the gap and an upper bound on $m$. An integer square root rounded up bounds the latter prefactor. For $e^x$ with $x\ge0$ first halve $x$ until $w=x/2^k\le1/4$. Enclose each term through degree 40 by rounding the recurrence $t_j=t_{j-1}w/j$ down and up on the lattice $10^{-78}\mathbb Z$. Twice the first omitted upper term bounds the remainder since successive ratios are below $1/2$. Square the resulting interval $k$ times, rounding each endpoint outwards. Invert positive lower bounds for negative exponents. All remaining comparisons, including the two endpoint regimes and all 1,500 middle cells per scenario, use rational arithmetic.

Let $v_{\rm up}$ be the resulting upper bound, $n$ the integer used for the plotted point and $v_{\rm pr}$ the printed entry. Writing $\Delta$ for one unit in the last printed place, the verifier checks
\[
 v_{\rm up}\le n\,10^{-60}\le v_{\rm pr},\qquad v_{\rm pr}-\Delta<n\,10^{-60}.
\]
Thus the printed value rounds the archived bound upward to three significant digits. The verifier checks the scenario parameters against the stored metadata and compares the seven entries in each row in order of increasing memory time.

\paragraph{Auxiliary estimate in the fixed-memory file.}
The field \texttt{uniform\_tau} uses the same $K,T,D$ as Table~\ref{tab:fixed_tau}. It is a weaker check, separate from the horizontal lines in Figure~\ref{fig:bounds_clock}. Put $L=K-1>4$. Given the early strip, reaching modulus $KB$ requires the independent innovation to reach modulus $LB$. The last bound in Lemma~\ref{lem:laplace_hitting} therefore gives
\[
 \Prob(\joint)\le m(B)e^{-\lambda(B)T/\tau}\frac{D}{\tau\psi(LB)}
 \le\frac{m(B)D}{eT\lambda(B)\psi(LB)},
\]
where the last step maximizes $x e^{-x}$ at $x=1$ for $x=\lambda(B)T/\tau$. We check the entire radius range as follows.
\begin{itemize}
\item For $B\le1/4$, $\lambda(B)B^2\ge\pi^2/4-1/32>2$ and $\psi(LB)\ge (LB)^2/2$. The bound is at most $\sqrt{2/\pi}\,D/(4eTL^2)$.
\item On the same middle cells as above take the upper mass and lower rate already derived. For $w=Ll>1$, monotonicity gives $\psi(LB)\ge\psi(w)$. The positive series and the restricted integral give the respective lower bounds
\[
 \frac{w^2}{2}+\frac{w^4}{12}+\frac{w^6}{90},
 \qquad \frac{5}{6w}\big(e^{w^2/2}-e^{1/2}\big).
\]
Use the larger one.
\item For $B\ge4$, use $1/\lambda(B)\le\psi(B)\le e^{B^2/2}$ and $\psi(LB)\ge e^{(LB)^2/2}/(2LB)$. The remaining factor $B e^{-(L^2-1)B^2/2}$ decreases because $(L^2-1)B^2>1$. Setting $B=4$ gives $8LD e^{-8(L^2-1)}/(eT)$.
\end{itemize}
The integer verifier checks that the stored value bounds all three ranges.

\paragraph{Independent checks of the uniform bounds.}
Each degree-24 sum used in the three uniform estimates has terms $t_0=1$, $t_{j+1}=r_jt_j$. A second implementation evaluates the same sum backwards, starting with $U_{24}=1$ and taking $U_j=1+r_jU_{j+1}$ down to $j=0$. Expanding gives $U_0=\sum_{j=0}^{24}t_j$. All $r_j$ are rational. For $r_j=p/q$ and $U_{j+1}=n/d$ the new numerator and denominator are $qd+pn$ and $qd$. The same construction evaluates the exponential polynomials with $r_j=x/(j+1)$. After the indicated tail bounds and outward rounding, the verifier compares the integers and the decimal caps with the targets recorded in the software release.

\paragraph{Separate one-sided estimate in the data files.}
The auxiliary calculation in the distance files imposes an additional condition. For a fixed candidate, let $\joint_g$ be the subset of $\joint$ on which $\Om\ge-g$ from $a_2$ until the first hit of $r$, with $g>f$. Unlike the first exit used in Lemma~\ref{lem:clock_split}, this hit is required to be positive. A history that dips below $-g$ before recovering can contribute to $\joint$ but never to $\joint_g$. Neither Table~\ref{tab:fixed_tau} nor Table~\ref{tab:simultaneous} relies on this calculation.

Fix a witness amplitude $\alpha_0>0$. For all $\alpha\ge\alpha_0$ the early test implies confinement to the wider band of radius $f(1+f)B_m/[(1-f)\alpha_0]$ for at least $6U-e_0$ units of log-volume, ending at $s_*$. Lemma~\ref{lem:ou_survival} applies with duration $(6U-e_0)/\tau$. For $\alpha\le\alpha_0$, let $a_r$ denote the first positive hit. Up to $a_r$ one has $-g\le\Om\le r$. The volume comparison gives
\[
 \xi_{s(a_r)}\ge u\coloneqq rB_r/\alpha_0,\qquad
 s(a_r)-s(a_1)\le L\coloneqq8\ln(1/a_1)+2\ln[(1+g)/(1-f)].
\]
Indeed $\sqrt{V(a_r)}\ge(1-r)\sqrt{\VF(a_r)}$ cancels the denominator in $H^2(a_r)=F(a_r)/(1-r)$. For the duration, divide $V(a_r)\le(1+g)^2\VF(1)$ by $V(a_1)\ge(1-f)^2\VF(a_1)$ and apply~\eqref{eq:VF_scaling}. The start is deterministic for a fixed prehistory. Taking the larger of the early and late bounds covers all preselected amplitudes. The search for a witness need not find a global optimum.

For the late test put $d=L/\tau$, $Z=X_0$ and $w(x)=\psi(\max(x,0))$. For $u>2$, as at the stored witnesses, the unit-time stationary process satisfies
\[
 \Prob\!\left(\max_{0\le t\le d} X_t\ge u\right)
 \le \frac{e^{-u^2/2}}{\sqrt{2\pi}\,u}
 +\frac{(e^{1/2}-1+\ln u)/2+d}{\psi(u)}.
\]
To prove this, separate $Z\ge u$ and bound its probability by integrating $(x/u)\rho(x)$ over $x\ge u$, where $\rho$ is the standard normal density. For $Z<u$, stop at the first hit of $u$ or time $d$. The derivative of $w$ is continuous at zero since $\psi'(0)=0$, and $\generator w=\mathbf1_{\{x>0\}}$ away from zero. Thus the expected increase in $w$ is at most $d$. More explicitly, apply It\^o's formula to smooth mollifications of $w$ with support radius tending to zero. On $(-\infty,u]$ the first two derivatives of the mollifications are uniformly bounded and vanish below $-1$ for radii below one. The process spends zero Lebesgue time at zero by the Gaussian transition density and Tonelli's theorem. Dominated convergence therefore gives the stated expectation bound without a boundary term. On a hit the stopped value is $\psi(u)$ and elsewhere it is nonnegative.

It remains to bound $\int_0^u\psi(x)\rho(x)\,\dd x$. For $x\ge1$ use $\psi'(x)\le\sqrt{\pi/2}\,e^{x^2/2}$ and $\Prob(Z>x)\le\rho(x)/x$. First bound $\psi(\min(x,1))$ over all $x>0$ by $e^{1/2}-1$, which contributes at most $(e^{1/2}-1)/2$ by symmetry. Then integrate the excess by Tonelli to obtain at most $\int_1^u\dd x/(2x)$. Finally
\[
 \psi(u)\ge\frac{e^{u^2/2}-e^2}{u}\int_0^2 e^{-x^2/2}\,\dd x
\]
by restricting the outer integral to $[2,u]$ and inserting the factor $x/u\le1$ there. The code bounds the last integral from below by integrating the degree-49 Taylor polynomial of $e^{-y}$ at $y=x^2/2$. The remainder is nonnegative. Sampling the one-sided maximum on a grid gives a diagnostic only.

\paragraph{Checking the exported bounds.}
We check both the decimal numbers in the data files and the binary floating-point numbers obtained on reading them. A single step to the next representable float need not suffice when a high-precision endpoint is converted to binary and then printed. The independent check reads each decimal witness $\alpha_0$ as an exact rational. It encloses $\pi$ by successive alternating sums in Machin's identity and brackets each square root by adjacent multiples of $10^{-30}$ using integer square roots. For a logarithm it bisects on this lattice, accepting endpoints $l,h$ only when the exponential enclosures certify $e^l<x<e^h$.

In the early bound use the upper endpoint for the squared band radius and lower endpoints for $\pi$ and the duration. In the late bound let $u_-\le u\le u_+$, with $u_->2$. Use $u_-$ in both $u$-dependent factors of the denominator of the Gaussian tail $1/(\sqrt{2\pi}\,u\,e^{u^2/2})$, and $u_+$ in the logarithm. The lower bound for $\psi(u)$ uses $(e^{u_-^2/2}-e^2)/u_+$ times the lower integral estimate above. If $P_+$ is the larger resulting rational probability bound and $b_{\rm cap}<0$ the reported logarithmic cap, we check $P_+\exp((-b_{\rm cap})\ln 10)\le1$ using upper endpoints for both transcendental functions. This checks the logarithmic cap against the underlying bound, independently of rounding the probability field.

\paragraph{Reference cone without numerical quadrature.}
For a matter--radiation reference history from $a=0$, the conformal coordinate $y$ satisfies $\dd a/\dd y=\sqrt{R+Ma}$. Integrating with $a(0)=0$ gives
\[
 a(y)=\sqrt R\,y+My^2/4,\qquad \eta(a)=\frac{2a}{\sqrt{R+Ma}+\sqrt R}.
\]
These expressions include $M=0$. Since $\dd t=a\,\dd y$, expand $a(y)^4$ in the integral for $J_j$ and substitute $y=\eta u$. For $j=0,1,2,3$ this gives
\[
 J_j=\sum_{k=0}^4 \binom{4}{k}R^{(4-k)/2}(M/4)^k
       \eta^{5+k+j}\frac{(4+k)!\,j!}{(5+k+j)!}.
\]
Indeed, the remaining integral is $\int_0^1 u^{4+k}(1-u)^j\,\dd u$, which gives the factorial ratio by repeated integration by parts. With $V=4\pi J_3/3$ at both endpoints this checks $\Pi_i$ and $S_0$ independently of the quadrature. The formula applies to the reference initializations used in the simulations. The survival theorem allows more general initial cones.

\paragraph{Volume check with a matched expansion history.}
For the deterministic check take $M=0.143$, $R=\omega_r$ and $a_i=1/10001$ in the units of Appendix~\ref{app:clock_proof}. The initial cone contains only matter and radiation. Only for $a\ge a_i$ does it include a constant contribution $\omega_{\rm cst}=0.674^2-M-R$ to $H^2$. Thus for $b\ge a_i$ the conformal distance to the endpoint is
\[
 Q(b)=\int_b^1 \frac{\dd x}{\sqrt{R+Mx+\omega_{\rm cst}x^4}}.
\]
An emission at $y<\eta_i=\eta(a_i)$ has final radius $(\eta_i-y)+Q(a_i)$. Expanding its cube and using $\dd y=-Q'(b)\,\dd b$ on the later interval gives
\[
 \frac{3V(1)}{4\pi}
 =\sum_{j=0}^3\binom{3}{j}Q(a_i)^{3-j}J_j(a_i)
  +\int_{a_i}^1\frac{b^4 Q(b)^3}{\sqrt{R+Mb+\omega_{\rm cst}b^4}}\,\dd b .
\]
For direct quadrature we keep the early cube intact, substituting $b=a_i x$ and using
\[
 \eta_i-\eta(b)=\frac{2(a_i-b)}{\sqrt{R+Ma_i}+\sqrt{R+Mb}} .
\]
This avoids subtracting nearly equal conformal times. We use relative tolerance $10^{-12}$ with zero absolute tolerance. An independent check starts from the finite sums above and integrates $\dd J_0/\dd b=-b^4 Q'(b)$ and $\dd J_j/\dd b=-jJ_{j-1}Q'(b)$ for $1\le j\le3$, obtained by differentiating the moments. Both calculations give $V(a_i)\simeq5.53594704\times10^{-26}$ and $V(1)\simeq0.59637997446$. The relative errors of the volume stepper at $a=1$ against quadrature are $1.116\times10^{-4}$, $2.785\times10^{-5}$ and $6.956\times10^{-6}$ at 400, 800 and 1600 nodes. The near fourfold reductions concern this deterministic test alone. They give no error rate for stochastic first passage.

\paragraph{Frozen branches.}
For a separate integration use the centered moments from Section~\ref{sec:clock} and set $P_j=J_j F^{(j+1)/2}/a^{3-j}$ for $0\le j\le3$. Write $\rate=H^2/F=1+c/\sqrt{4\pi P_3/3}$. Since $\dd u/\dd t=H$ for $u=\ln a$, the moment derivatives in cosmic time give
\[
 \frac{\dd P_j}{\dd u}=\frac{L_j}{\sqrt{\rate}}
 -\left(3-j+\frac{j+1}{2}q_F\right)P_j,\qquad
 L_0=1,\quad L_j=jP_{j-1}\quad(j\ge1).
\]
If $H^2=\kappa F$ on the prescribed past, $\dd t$ and every conformal separation scale by $\kappa^{-1/2}$. Multiply each reference $J_j$ above by $\kappa^{-(j+1)/2}$ to initialize the system. We integrate with the adaptive DOP853 method and evaluate $\Om=1-1/\rate$. For $c=-0.25$ this gives $\Om(1)\simeq-1.35904070$, compared with $c/B_m\simeq-1.35883995$. The absolute discrepancies of the 800-, 1600- and 3200-node trapezoidal results from the adaptive value are about $5.66\times10^{-6}$, $1.41\times10^{-6}$ and $3.52\times10^{-7}$. These are solver comparisons, not rigorous error bounds. The sound-horizon check uses the sampled expansion ratios and the prehistory. It does not certify an inequality between nodes.

For a second check of Theorems~\ref{thm:frozen_pos} and~\ref{thm:negative_origin} take $M>0$, $y=Ma/R$ and $\nu=c/B_r$. At equality ($y=1$) we compare two calculations. First, we iterate $\mathcal T_c$ from $-\ln(1-\nu)$ on $0\le y\le1$ using linear interpolation on 160 and 640 equal cells and 16-point Gauss--Legendre integration for each integral. Second, we integrate the moment equations above in $\ln y$, starting at $-18$ and $-26$ with the limiting radiation values
\[
 P_j=\frac{4!\,j!}{(5+j)!}(1-\nu)^{(j+1)/2}.
\]
Indeed, in radiation dominance $a$ is proportional to conformal time. Dividing that time by its endpoint value reduces the moment integral to $\int_0^1 x^4(1-x)^j\,\dd x$ times the displayed scaling factor. The two calculations use different approximations near the origin. Their difference at equality tests numerical consistency only. 
For clarity, the integral iteration at negative $\nu$ uses the same formula for $\mathcal T_c$ with $c<0$. Write $k=-\nu$. For $0<k<1/2$, work on bounded continuous functions with $\ln(1-k)\le\zeta\le0$ and $\zeta(0+)=-\ln(1+k)$. The interval contains this limit because $1-k\le 1/(1+k)$. Since $C_\zeta\ge C\ge B_r$, the logarithm of $1-kB_r/C_\zeta$ is defined and lies in the same interval. Also $C_\zeta(0+)=(1+k)B_r$, so the endpoint limit is preserved. For $e^w\ge B_r$,
\[
 0<\frac{\dd}{\dd w}\ln(1-kB_r e^{-w})
 =\frac{kB_r}{e^w-kB_r}\le\frac{k}{1-k}<1 .
\]
Together with~\eqref{eq:cone_log} this explains the range used for the continuous contraction. It gives no error bound for interpolation or quadrature. Theorem~\ref{thm:negative_origin} covers all $k>0$ without this restriction.

For an independent check that also includes $k\ge1/2$, we compare the four-moment integration starting at $\ln y=-24$ with a separate integration of~\eqref{eq:negative_conformal} and test~\eqref{eq:negative_squeeze}. Set $R=M=1$, $u=\ln\eta$, $Z=A/\eta$ and $G_j=J_j/\eta^{5+j}$. With derivatives now in $u$, the equations are
\[
 Z'=\sqrt{1+A-c_0 Z^4/\sqrt{4\pi G_3/3}}-Z,\quad
 G_0'=Z^4-5G_0,\quad G_j'=jG_{j-1}-(5+j)G_j\quad(1\le j\le3).
\]
Indeed $J_j=\int_0^\eta A(y)^4(\eta-y)^j\,\dd y$. Scaling $y$ by $\eta$ and using~\eqref{eq:negative_squeeze} gives $G_j\to p_0^4\,4!j!/(5+j)!$ as $\eta\downarrow0$. We use these limits and $Z=p_0$ at two finite starting times, $u=-16,-23$, and stop at $A=1$.

\paragraph{Reproducing the certificates and simulations.}
From the root of the multi-study Zenodo archive~\cite{YanSoftware}, run
\begin{center}
\verb|python reproduce.py --topic everpresent-lambda|
\end{center}
This command creates a working copy, regenerates Figure~\ref{fig:bounds_clock} from the stored data and runs \texttt{verify\_all.py} and the negative controls. The checks use numerical targets and archived table entries, so they can run without the article source.

The standalone companion package has a different layout. From the directory containing \texttt{code/} and \texttt{manuscript/}, run
\begin{verbatim}
python -B code/verify_all.py
python -B code/checks/negative_controls.py
\end{verbatim}
The standalone verifier also checks the manuscript and bibliography. The archive launcher is not needed for these two commands.

For preselected parameters, \texttt{fixed\_parameters.py} evaluates the bound in Theorem~\ref{thm:fixed_uniform}. For path-dependent choices, \texttt{adaptive\_amplitude.py} treats amplitude alone (Theorem~\ref{thm:adaptive_alpha}) and \texttt{joint\_parameter\_scan.py} treats amplitude and memory together (Theorem~\ref{thm:simultaneous}). The independent calculation in \texttt{check\_printed\_bounds.py} checks all eight caps. For Table~\ref{tab:fixed_tau}, \texttt{fixed\_memory\_integer.py} checks the integer enclosures and upward rounding.

Appending \verb|--full| to the command reruns both endpoint rules in \texttt{distance\_screen.py} for Table~\ref{tab:screen}, a deterministic clock test and the exploratory experiments. To regenerate the stochastic grids for Table~\ref{tab:clock_grid} and Figure~\ref{fig:bounds_clock}, run \texttt{volume\_clock.py} followed by \texttt{grid\_refinement.py} in the working copy as described in the study guide. These simulations measure grid dependence. Only the arithmetic enclosures certify the numerical inequalities.

\FloatBarrier

\section{A local drift check for the distance screen}
\label{app:feedback}

Here $u=\ln a$ and $\delta$ denotes one step in $u$. This calculation concerns the two distance algorithms, separate from the uniform log-volume discretization of Theorem~\ref{thm:clock_sde}. Unless a shift is explicitly indicated, expectations use the original, untilted noise law. Work without a bare term and away from loss of expansion. At the current state write
\[
 x=\xi_s,\qquad \clockD=\sqrt V H^2,\qquad
 \ell=\frac{\dd s}{\dd u}=\frac{4\pi J_2}{aHV},\qquad
 \sigma_x=\sqrt{2\ell/\tau}.
\]
Condition on the current state, with $a,V,H,J_2$ positive. The current clock time is either fixed or the first arrival at a prescribed $u$ before loss of expansion. In the latter case it is a stopping time for the adapted continuous solution, so Brownian increments after arrival are fresh by the strong Markov property. Stop at the earlier of the next level $u+\delta$ and exit from a compact neighborhood inside the expanding domain. On this neighborhood $0<\ell_{\min}\le\ell\le\ell_{\max}<\infty$. Since $\dd u/\dd s=1/\ell$, the stopped clock increment satisfies $0\le\Delta s\le\ell_{\max}\delta$. Each continuous path starting in the interior stays there for a positive time. For all sufficiently small $\delta$ on that path the level is reached first, and
\[
 \frac{\Delta s}{\delta}
 =\frac{1}{\delta}\int_u^{u+\delta}\ell(w)\,\dd w
 \longrightarrow \ell(u).
\]
Here $\ell(w)$ is evaluated on the solution at log scale factor $w$. The stopped Brownian increment has mean zero by optional sampling. Dominated convergence gives the OU drift integral mean $-x\ell\delta/\tau+o(\delta)$. Applying the same stopping argument to $W^2-s$ gives $\E[(\Delta W)^2]=\E[\Delta s]=\ell\delta+o(\delta)$, using Brownian increments from the current time. The drift integral is bounded by $C\delta$, so its cross term with $\Delta W$ is $O(\delta^{3/2})$ by Cauchy--Schwarz. Subtracting the squared mean costs $O(\delta^2)$. Thus the conditional variance is $\sigma_x^2\delta+o(\delta)$.

\paragraph{Predictable increments.}
For a clock increment $d$ and a fresh standard normal $Z$, let
\[
 \mathcal Q(x,d,Z)=e^{-d/\tau}x+\sqrt{1-e^{-2d/\tau}}\,Z.
\]
The implementation evaluates the innovation variance as $-\operatorname{expm1}(-2d/\tau)$ to retain the leading term $2d/\tau$ when $d/\tau$ is small. For an endpoint rate $H_e>0$ put $a'=ae^\delta$ and $t=\delta[(aH)^{-1}+(a'H_e)^{-1}]/2$, the trapezoidal increment in conformal time. In terms of the current moments the resulting volume increment is exactly
\[
 \Delta V=\frac{4\pi}{3}\left[3J_2 t+3J_1 t^2+
             \left(J_0+\frac{\delta a^3}{2H}\right)t^3\right].
\]
The first three moment terms follow by adding $t$ to every previous conformal separation and expanding the cube. The new left weight is $\delta a^3/(2H)$ because $\dd t_{\rm cosmic}/\dd u=1/H$. The right weight multiplies zero separation. This identity also avoids subtracting nearly equal volumes in the independent check.

The first predictor is $H_p=H\sqrt{F(ae^\delta)/F(a)}$. It uses the trapezoidal moment update with rates $H,H_p$ to give $V_p$ and $d_p=\ln(V_p/V)$. The second predictor replaces $H_p$ in that update by the positive root of
\[
 H_m^2=F(ae^\delta)+\alpha e^{-d_p/\tau}x/\sqrt{V_p}.
\]
The fallback described in Section~\ref{sec:diagnostics} is inactive locally for small $\delta$. For the bare-term control include the constant in the reference rate squared in both predictors. Each predictor is $H+O(\delta)$ and gives $d=\ell\delta+O(\delta^2)$. In particular, for either rule the update $\mathcal Q(x,d,Z)$ has mean increment $-x\ell\delta/\tau+O(\delta^2)$ and variance $\sigma_x^2\delta+O(\delta^2)$. These are local moment checks only. For Brownian increments in volume, division by $\sqrt{V_{\rm new}}$ gives the same $Q$ with $\tau=2$ because the old normalized value is multiplied by $\sqrt{V/V_{\rm new}}$.

\paragraph{Effect of a noise-dependent endpoint.}
To see why the order matters, suppose instead that the provisional endpoint uses $\mathcal Q(x,d_p,Z)$ in place of $e^{-d_p/\tau}x$. Denote its rate by $H_1$. Recompute the clock with $H,H_1$, obtaining $d_c$, and use the \emph{same} $Z$ in $\mathcal Q(x,d_c,Z)$. On $|Z|\le\delta^{-1/8}$, Taylor expansion gives
\[
 \mathcal Q(x,d_p,Z)=x+\sigma_x\sqrt\delta Z+O(\delta(1+Z^2)),\qquad
 \frac{H_1}{H}=1+\frac{\alpha\sigma_x}{2\clockD}\sqrt\delta Z+O(\delta(1+Z^2)).
\]
Substituting $H_e=H_1$ into the increment above, the leading term $4\pi J_2 t$ retains the fluctuation in $1/H_1$ with half weight. All remaining volume terms are $O(\delta^2)$. Dividing by $V$ and expanding the logarithm gives

\[
 d_c=\ell\delta\left[1-\frac{\alpha\sigma_x}{4\clockD}\sqrt\delta Z
 +O(\delta(1+Z^2))\right].
\]
Taking the square root in the innovation coefficient and retaining terms through order $\delta$ yields
\[
 \mathcal Q(x,d_c,Z)-x
 =\sigma_x\sqrt\delta Z-\frac{x\ell}{\tau}\delta
 -\frac{\alpha\sigma_x^2}{8\clockD}\delta Z^2
 +O\big(\delta^{3/2}(1+|Z|^3)\big).
\]
All expansions are uniform on the truncated set because $\sqrt\delta |Z|\to0$. Localize by returning zero increment if a stage leaves a fixed compact neighborhood of the starting state, including any failed positivity test. For small $\delta$ all stages stay in the interior on the truncated set, since the maximal fluctuation there is $O(\delta^{3/8})$. Off the set the localized increment is bounded. The omitted Gaussian tail and its polynomial moments are smaller than any power of $\delta$, so the additional drift per unit $u$ tends to $-\alpha\ell/(4\tau \clockD)$. Negative innovations tend to reduce the provisional rate, lengthen the clock step and amplify their own effect. This feedback rule is excluded from Table~\ref{tab:screen}. Neither the argument nor its error constants extend uniformly to $\clockD=0$.

As a check, take $a_i=1/10001$, the reference cone of Section~\ref{sec:diagnostics}, $(\tau,\alpha)=(4,0.10)$ and $x=0$. The target drift is zero. At $\delta=2^{-19}$ a 40-node Gauss--Hermite calculation gives $-0.360520$ for the feedback rule, agreeing to six decimal places with the extra term. Both predictable rules give zero to the same precision. Reducing the step to $\delta=2^{-30}$ gives $-0.3605202136$ against the limiting $-0.3605202137$. These are quadrature diagnostics. The expansion above supplies the limit. This test concerns a single interior step, independent of the long-time arrival counts.

\paragraph{Shifted draws in the distance screen.}
For a shifted step the sampled innovation $Z_k$ has law $N(\mu_k,1)$. The pilot still uses the original mean. The proposal therefore adds $\mu_k\sqrt{1-e^{-2d/\tau}}$ to the conditional mean of the update. For fixed nonzero shift this is of order $\sqrt{\delta}$, so the preceding drift limit concerns the original law only. On a completed path the ratio of original to proposal densities is
\[
 W_{\rm LR}=\prod_k\frac{\exp(-Z_k^2/2)}{\exp[-(Z_k-\mu_k)^2/2]}
   =\exp\!\left(\sum_k[-\mu_k Z_k+\mu_k^2/2]\right).
\]
The initial variables have the same distribution under both laws. Conditioning successively on the past gives the product because the step and shift are fixed before each draw. For the event of completion and passage of a cut, multiplying its indicator by $W_{\rm LR}$ and averaging over \emph{all} proposal draws recovers the original grid probability in expectation. Equivalently, extend every draw to the same finite number of innovations, ignoring the unused ones after failure. Each Gaussian density ratio has conditional mean one under the proposal. The extra factors integrate out successively, and incomplete paths have zero event indicator. Normalizing weights only among completed paths would change the estimand. A sample with no passes does not determine this probability or its continuum limit.

\clearpage
{\small
\bibliographystyle{unsrt}
\bibliography{references}

\begin{thebibliography}{10}

\bibitem{Sorkin1997}
Rafael~D. Sorkin.
\newblock Forks in the road, on the way to quantum gravity.
\newblock {\em International Journal of Theoretical Physics}, 36:2759--2781,
  1997.
\newblock \url{https://doi.org/10.1007/BF02435709}.

\bibitem{Ahmed2004}
Maqbool Ahmed, Scott Dodelson, Patrick~B. Greene, and Rafael~D. Sorkin.
\newblock Everpresent {$\Lambda$}.
\newblock {\em Physical Review D}, 69:103523, 2004.
\newblock \url{https://doi.org/10.1103/PhysRevD.69.103523}.

\bibitem{Das2023I}
Santanu Das, Arad Nasiri, and Yasaman~K. Yazdi.
\newblock Aspects of {Everpresent} {$\Lambda$}. {Part I}. {A} fluctuating
  cosmological constant from spacetime discreteness.
\newblock {\em Journal of Cosmology and Astroparticle Physics}, 2023(10):047,
  2023.
\newblock \url{https://doi.org/10.1088/1475-7516/2023/10/047}.

\bibitem{Ahmed2013}
Maqbool Ahmed and Rafael~D. Sorkin.
\newblock Everpresent {$\Lambda$}. {II}. {Structural} stability.
\newblock {\em Physical Review D}, 87:063515, 2013.
\newblock \url{https://doi.org/10.1103/PhysRevD.87.063515}.

\bibitem{Zwane2018}
Nosiphiwo Zwane, Niayesh Afshordi, and Rafael~D. Sorkin.
\newblock Cosmological tests of {Everpresent} {$\Lambda$}.
\newblock {\em Classical and Quantum Gravity}, 35(19):194002, 2018.
\newblock \url{https://doi.org/10.1088/1361-6382/aadc36}.

\bibitem{Das2024}
Santanu Das, Arad Nasiri, and Yasaman~K. Yazdi.
\newblock Aspects of {Everpresent} {$\Lambda$}. {Part II}. {Cosmological} tests
  of current models.
\newblock {\em Journal of Cosmology and Astroparticle Physics}, 2024(10):076,
  2024.
\newblock \url{https://doi.org/10.1088/1475-7516/2024/10/076}.

\bibitem{Hill2020}
J.~Colin Hill, Evan McDonough, Michael~W. Toomey, and Stephon Alexander.
\newblock Early dark energy does not restore cosmological concordance.
\newblock {\em Physical Review D}, 102:043507, 2020.
\newblock \url{https://doi.org/10.1103/PhysRevD.102.043507}.

\bibitem{Ricciardi1988}
Luigi~M. Ricciardi and Shunsuke Sato.
\newblock First-passage-time density and moments of the {Ornstein--Uhlenbeck}
  process.
\newblock {\em Journal of Applied Probability}, 25:43--57, 1988.
\newblock \url{https://doi.org/10.2307/3214232}.

\bibitem{YanSoftware}
S.~Yan.
\newblock {Causal-set dynamics: research software and numerical certificates}.
\newblock Zenodo, software, version 1.4.0, 2027.
\newblock \url{https://doi.org/10.5281/zenodo.25896777}.

\bibitem{Lawler}
Gregory~F. Lawler.
\newblock Stochastic calculus: An introduction with applications.
\newblock University of Chicago lecture notes, 2023.
\newblock Revised 15 February 2023, Section~5.3.
  \url{https://www.math.uchicago.edu/~lawler/finbook.pdf}.

\bibitem{Zhai2019}
Zhongxu Zhai and Yun Wang.
\newblock Robust and model-independent cosmological constraints from distance
  measurements.
\newblock {\em Journal of Cosmology and Astroparticle Physics}, 2019(07):005,
  2019.
\newblock \url{https://doi.org/10.1088/1475-7516/2019/07/005}.

\bibitem{DESI2024}
A.~G. Adame, J.~Aguilar, S.~Ahlen, et~al.
\newblock {DESI} 2024 {VI}: Cosmological constraints from the measurements of
  baryon acoustic oscillations.
\newblock {\em Journal of Cosmology and Astroparticle Physics}, 2025(02):021,
  2025.
\newblock \url{https://doi.org/10.1088/1475-7516/2025/02/021}.

\bibitem{Riess2018}
Adam~G. Riess, Steven~A. Rodney, Daniel~M. Scolnic, et~al.
\newblock Type {Ia} supernova distances at redshift {$> 1.5$} from the {Hubble
  Space Telescope} multi-cycle treasury programs: The early expansion rate.
\newblock {\em The Astrophysical Journal}, 853(2):126, 2018.
\newblock \url{https://doi.org/10.3847/1538-4357/aaa5a9}.

\bibitem{Planck2018}
{Planck Collaboration}.
\newblock {Planck} 2018 results. {VI}. {Cosmological} parameters.
\newblock {\em Astronomy \& Astrophysics}, 641:A6, 2020.
\newblock \url{https://doi.org/10.1051/0004-6361/201833910}.

\bibitem{Hu1996}
Wayne Hu and Naoshi Sugiyama.
\newblock Small-scale cosmological perturbations: An analytic approach.
\newblock {\em The Astrophysical Journal}, 471(2):542--570, 1996.
\newblock \url{https://doi.org/10.1086/177989}.

\bibitem{Eisenstein1998}
Daniel~J. Eisenstein and Wayne Hu.
\newblock Baryonic features in the matter transfer function.
\newblock {\em The Astrophysical Journal}, 496(2):605--614, 1998.
\newblock \url{https://doi.org/10.1086/305424}.

\end{thebibliography}
}

\end{document}